\documentclass[9pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amsfonts,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,hmargin=0.72in,vmargin=0.66in,headheight=14pt]{geometry}
\usepackage[shortlabels]{enumitem}
\setlist{itemsep=1.5pt,topsep=2.5pt}
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{5pt plus 1.5pt minus 1.5pt}%
  \setlength{\belowdisplayskip}{5pt plus 1.5pt minus 1.5pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 1pt minus 1pt}%
  \setlength{\belowdisplayshortskip}{3pt plus 1pt minus 1pt}%
}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black,
  pdfauthor={Jouni Helminen},
  pdftitle={Differential transcendence of depth-one mock modular forms with holomorphic shadow}
}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\Hh}{\mathbb{H}}
\newcommand{\PP}{\mathbb{P}}

\newcommand{\cH}{\mathcal{H}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Mp}{\mathrm{Mp}}
\newcommand{\FADE}{\mathcal{F}_{\mathrm{ADE}}}

\newcommand{\thetaq}{\theta_q}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\spt}{\operatorname{spt}}
\newcommand{\trdeg}{\operatorname{tr.deg}}
\newcommand{\dtrdeg}{\operatorname{diff.tr.deg}}
\newcommand{\Span}{\operatorname{span}}
\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}

\renewcommand{\Re}{\RePart}
\renewcommand{\Im}{\ImPart}

\title[Differential transcendence of depth-one mock modular forms]{Differential transcendence of depth-one mock modular forms with holomorphic shadow}
\author{Jouni Helminen}
\address{Independent researcher}
\email{jouni@helminen.co}
\date{December 24, 2026}

\subjclass[2020]{Primary 11F37, 12H05; Secondary 11F03, 11F11, 11P82, 30E15, 34M30}
\keywords{Mock modular forms; harmonic weak Maass forms; differential transcendence; hypertranscendence; differential transcendence degree; Eichler integrals; Bol's operator; Hurwitz class numbers; smallest parts partition function; Ramanujan mock theta functions; Mathieu moonshine; higher-depth mock modular forms}

\begin{document}

\begin{abstract}
Let $h$ be the holomorphic part of a depth-one harmonic weak Maass form of weight
$k\in\frac12\Z$ on a finite-index metaplectic subgroup with finite-image representation.
Assume its shadow is holomorphic at every cusp and each component of its completion has at most linear-exponential growth $O(e^{Cy})$ in cusp coordinates.
A component satisfies an algebraic differential equation over $\C$ precisely when its shadow vanishes or $k$ is an integer other than one.
For any finite family, the differential transcendence degree over the classical differentially algebraic base field $\FADE$ equals the dimension of the span of the shadows in weight one and in strictly half-integral weights at most $3/2$.
The proof separates the constant Fourier mode of an Eichler integral at height $y=1$, descends via uniform Gevrey-$1$ asymptotics and Watson's uniqueness lemma, and computes the Hankel keyhole jumps of the remaining integral across a Stokes ray.
As applications we obtain exact differential transcendence and joint independence laws for Dyson ranks and cranks across all moduli, Zagier's Hurwitz class number series, Andrews' smallest parts function, Ramanujan's mock theta functions, Mathieu $M_{24}$ moonshine, weight-one mock modular forms, and (in an appendix) an interior mock and false theta pair.
A closing section records elementary integration-by-parts reductions for iterated period integrals and formulates conjectural higher-depth extensions.
\end{abstract}

\maketitle

\section{Introduction, Main Theorem, and Prior Art}
\label{sec:intro}

\subsection{Background and the Classification Problem}

A fundamental feature of classical modular forms is their low-order differential algebraicity with respect to the logarithmic derivation $\thetaq := q\frac{d}{dq} = \frac{1}{2\pi i}\frac{d}{d\tau}$ ($q = e^{2\pi i\tau}$, $\tau \in \Hh$).
Ramanujan's differential system
\begin{equation}\label{eq:ramanujan-odes}
  \thetaq E_2 = \frac{E_2^2 - E_4}{12}, \qquad
  \thetaq E_4 = \frac{E_2 E_4 - E_6}{3}, \qquad
  \thetaq E_6 = \frac{E_2 E_6 - E_4^2}{2}
\end{equation}
shows that the field $\C(E_2, E_4, E_6)$ is closed under $\thetaq$ and has transcendence degree $3$ over $\C$.
Consequently, every weakly holomorphic modular form of integer or half-integer weight on any finite-index subgroup of $\SL_2(\Z)$ (with finite-order multiplier system), as well as every quasimodular form, is algebraic over $\C(E_2, E_4, E_6)$ and satisfies an autonomous polynomial algebraic differential equation (ADE) of order at most $3$ over $\C$; see, for instance, Mahler~\cite{Mahler1969} and Zagier~\cite{Zagier2008}.
In contrast, the theory of mock modular forms initiated by Ramanujan's mock theta functions and conceptualized by Zwegers~\cite{Zwegers2002}, Bruinier--Funke~\cite{BruinierFunke2004}, and Zagier~\cite{Zagier2009} introduces a non-holomorphic Eichler period completion $\widehat{h} = h + h^-$ controlled by a holomorphic shadow $g = \xi_k(\widehat{h}) \in M_{2-k}$.

When $k \in \Z_{\le 0}$, Bol's classical identity~\cite{Bol1949} implies that the $(1-k)$-th derivative $\partial_\tau^{1-k} h$ is (up to an explicit constant shift when $c_g(0) \neq 0$) a weakly holomorphic modular form of weight $2-k$; hence every mock modular form of nonpositive integer weight is still differentially algebraic, satisfying an autonomous ADE of order at most $4-k$ over $\C$~\cite{BruinierOnoRhoades2008,BringmannLovejoy2009}.
Likewise, for $k = 2$, any holomorphic weight-$0$ shadow is constant, forcing $h \in \C E_2 + M_2^!$, while for $k > 2$ no nonzero holomorphic shadow of weight $2-k < 0$ exists.
For weight one and the strictly half-integral weights below two, we use the period of the completion at a parabolic element. Its jump records each positive Fourier coefficient of the shadow.
Costin, Dunne and Saraeb study uniqueness and continuation of mock theta functions via Mordell integrals~\cite{CostinDunneSaraeb2026a,CostinDunneSaraeb2026b}.
Jagadale proves that the prescribed-shadow and resurgent characterizations of dual false theta functions agree~\cite{Jagadale}. We ask which polynomial relations among derivatives hold inside the disk. A natural boundary already excludes D-finiteness where it is known. The nonlinear question requires a further argument.
We adapt H\"older's method of comparing a relation of least degree with its transform. Here the Stokes jump translates the jet, and subtraction lowers the degree unless the relation is invariant.
Sections~\ref{sec:prelim}--\ref{sec:corollaries} establish the complete depth-one classification, exact joint differential transcendence degree, and worked applications (Dyson ranks and cranks, Hurwitz class numbers, $\spt(n)$, Ramanujan's mock theta functions, Mathieu moonshine, and weight-one forms).
Section~\ref{sec:higher-depth} outlines a higher-depth perspective for mock modular forms of depth $r \ge 2$ (in the sense of Bringmann--Kaszian--Milas~\cite{BKMN2019} and Alexandrov--Banerjee--Manschot--Pioline~\cite{ABMP2018}), proving elementary Bol-collapse and negative half-integer integration-by-parts reductions for iterated period integrals (Proposition~\ref{prop:depth-bol-ibp}), stating conjectural Lie-coalgebra hierarchy separation across arbitrary depths (Conjectures~\ref{conj:arbitrary-depth}--\ref{conj:vw-tower}), and identifying the precise analytic obstacles that remain open at depth $r \ge 2$.
Section~\ref{sec:verification-scope} records our numerical controls and the machine-checked Lean~4 cusp-to-Stokes bridge~\cite{Helminen2026SV}.
Appendix~\ref{sec:mock-false-pair} treats an interior mock and false theta pair.

\subsection{Setup and Definitions}

Let $\Hh := \{\tau \in \C : \Im\tau > 0\}$ and write $\tau = x + iy$ ($x \in \R$, $y > 0$), $q := e^{2\pi i\tau}$.
We work inside the differential field $\cM(\Hh)$ of meromorphic functions on $\Hh$ equipped with the derivation $\thetaq := \frac{1}{2\pi i}\frac{d}{d\tau}$ (which acts on $q$-series as $q\frac{d}{dq}$ and on fractional powers $q^\lambda = e^{2\pi i\lambda\tau}$ as $\thetaq(q^\lambda) = \lambda q^\lambda$).
Note that $\cM(\Hh)$ is a field of characteristic $0$ with constant field $\C$, and every single-valued holomorphic function on $\Hh$—in particular all $q^\lambda$ ($\lambda \in \Q$)—belongs to $\cM(\Hh)$.

Recall that the metaplectic double cover $\Mp_2(\Z)$ of $\SL_2(\Z)$ consists of pairs $\widetilde{\gamma} = (\gamma, \phi)$, where $\gamma = \bigl(\begin{smallmatrix} a & b \\ c & d \end{smallmatrix}\bigr) \in \SL_2(\Z)$ and $\phi : \Hh \to \C$ is a holomorphic square root of $c\tau + d$, with group law $(\gamma_1, \phi_1)(\gamma_2, \phi_2) = (\gamma_1\gamma_2,\, \tau \mapsto \phi_1(\gamma_2\tau)\phi_2(\tau))$.
Let $\pi : \Mp_2(\Z) \to \SL_2(\Z)$ denote the canonical projection.
Throughout the paper, fractional powers $z^s = \exp(s \operatorname{Log} z)$ on $\C \setminus (-\infty, 0]$ use the principal branch $\operatorname{Log} z = \ln|z| + i\arg z$ with $\arg z \in (-\pi, \pi)$.

\begin{definition}[Harmonic weak Maass forms and mock modular forms]\label{def:hwmf}
Let $k \in \frac{1}{2}\Z$, let $\widetilde{\Gamma} \subset \Mp_2(\Z)$ be a finite-index subgroup, and let $\rho : \widetilde{\Gamma} \to \GL_d(\C)$ be a finite-image representation ($d \ge 1$).
For a smooth function $F : \Hh \to \C^d$, define the antilinear shadow operator componentwise by
\begin{equation}\label{eq:xi-def}
  \xi_k(F)(\tau) \;:=\; 2i y^k \overline{\partial_{\bar\tau} F(\tau)},
\end{equation}
and the weight-$k$ hyperbolic Laplacian by $\Delta_k := -y^2(\partial_x^2 + \partial_y^2) + i k y(\partial_x + i\partial_y) = -\xi_{2-k}\circ \xi_k$.
A \emph{harmonic weak Maass form of weight $k$ for $(\widetilde{\Gamma}, \rho)$ with holomorphic shadow} is a smooth function $\widehat{H} : \Hh \to \C^d$ satisfying:
\begin{enumerate}[(1)]
  \item $\widehat{H}(\gamma\tau) = \phi(\tau)^{2k}\rho(\widetilde{\gamma})\widehat{H}(\tau)$ for all $\widetilde{\gamma} = (\gamma, \phi) \in \widetilde{\Gamma}$ and $\tau \in \Hh$;
  \item $\Delta_k \widehat{H} = 0$, equivalently $G := \xi_k(\widehat{H})$ is holomorphic on $\Hh$;
  \item $G \in M_{2-k}(\widetilde{\Gamma}, \bar\rho)$ is holomorphic at all cusps of $\widetilde{\Gamma}$ (where $\bar\rho(\widetilde{\gamma}) := \overline{\rho(\widetilde{\gamma})}$), and, for every metaplectic cusp scaling $\widetilde\sigma$, each component of $\widehat{H}|_k\widetilde\sigma$ is $O(e^{Cy})$ as $y \to \infty$, uniformly for $x$ in a cusp period.
\end{enumerate}
Writing $\widehat{H} = H + H^-$ for the canonical decomposition into holomorphic part $H = (h_1, \dots, h_d)^T$ and non-holomorphic Eichler integral $H^- = (h_1^-, \dots, h_d^-)^T$ (Lemma~\ref{lem:eichler-canonical} below), we call $H$ (and each component $h_j$) a \emph{mock modular form} of weight $k$ with shadow $G$ (resp.\ $g_j$).
When $G \equiv 0$, $H \in M_k^!(\widetilde{\Gamma}, \rho)$ is a classical weakly holomorphic modular form.
\end{definition}

Note that this formulation uniformly encompasses all scalar modular and mock modular forms of integer or half-integer weight on congruence or non-congruence finite-index subgroups $\Gamma \subset \SL_2(\Z)$ with finite-order multiplier systems (including Dirichlet characters, the theta multiplier on $\Gamma_0(4)$, Dedekind's $\eta$-multiplier on $\SL_2(\Z)$, and Weil representations of $\Mp_2(\Z)$).

\begin{definition}[The classical differentially algebraic base field $\FADE$]\label{def:fade}
Let $\FADE \subset \cM(\Hh)$ be the differential subfield (with respect to $\thetaq$) generated over $K_q=\bigcup_{L\ge1}\C(q^{1/L})$ by:
\begin{itemize}
  \item all classical weakly holomorphic modular forms $f \in M_w^!(\widetilde{\Gamma}, \nu)$ of all weights $w \in \frac{1}{2}\Z$ on all finite-index subgroups $\widetilde{\Gamma} \subset \Mp_2(\Z)$ with finite-order scalar multipliers $\nu$;
  \item all weakly holomorphic quasimodular forms (in particular $E_2(\tau) = 1 - 24\sum_{n\ge 1}\sigma_1(n)q^n$);
  \item all holomorphic parts $h$ of harmonic weak Maass forms of integer weights $k \in \Z \setminus \{1\}$ with holomorphic shadows on finite-index subgroups $\widetilde{\Gamma} \subset \Mp_2(\Z)$ with finite-image representations.
\end{itemize}
\end{definition}

Recall that a function $f \in \cM(\Hh)$ is \emph{differentially algebraic} (or \emph{ADE}) over a differential subfield $K \subset \cM(\Hh)$ if there exists a nonzero polynomial $P \in K[X_0, \dots, X_r]$ ($r \ge 0$) such that $P(f, \thetaq f, \dots, \thetaq^r f) = 0$; otherwise $f$ is \emph{differentially transcendental} (or \emph{hypertranscendental}) over $K$.
More generally, $h_1, \dots, h_m \in \cM(\Hh)$ are \emph{jointly differentially algebraically independent} over $K$ if the family $\{\thetaq^j h_i : 1 \le i \le m,\, j \ge 0\}$ is algebraically independent over $K$, and the \emph{differential transcendence degree} $\dtrdeg_K K\langle h_1, \dots, h_m \rangle$ is the maximal cardinality of a jointly differentially algebraically independent subset of $K\langle h_1, \dots, h_m \rangle$ over $K$.

\subsection{Main Theorem}

\begin{theorem}\label{thm:main}
The base differential field $\FADE$ satisfies $\dtrdeg_{\C}\FADE = 0$.
Let $k \in \frac{1}{2}\Z$, let $\widetilde{\Gamma} \subset \Mp_2(\Z)$ be a finite-index subgroup, and let $\rho : \widetilde{\Gamma} \to \GL_d(\C)$ be a finite-image representation.
Let $\widehat{H} = H + H^-$ be a harmonic weak Maass form of weight $k$ for $(\widetilde{\Gamma}, \rho)$ with holomorphic shadow $G = \xi_k(\widehat{H}) \in M_{2-k}(\widetilde{\Gamma}, \bar\rho)$, writing $H = (h_1, \dots, h_d)^T$ and $G = (g_1, \dots, g_d)^T$.

\medskip
\noindent\textbf{\textup{(A)} Componentwise classification.}
For each $1 \le j \le d$:
\begin{enumerate}[(i)]
  \item \emph{(ADE Regime)} $h_j$ is differentially algebraic over $\C$ (equivalently, over $\FADE$) if and only if
  \[
    g_j \equiv 0 \qquad \text{or} \qquad k \in \Z \setminus \{1\}.
  \]
  More precisely, $h_j$ satisfies an autonomous ADE over $\C$ of order at most $3$ whenever $g_j \equiv 0$ or $k \ge 2$ (where $k > 2$ forces $g_j \equiv 0$, and $k = 2$ forces $g_j \equiv c_{0,j} \in \C$ and $h_j - \frac{\pi \overline{c_{0,j}}}{3} E_2 \in M_2^!$), and of order at most $4 - k$ whenever $k \in \Z_{\le 0}$ via Bol's identity
  \begin{equation}\label{eq:bol-shift}
    \partial_\tau^{1-k} h_j + \kappa_{0,j} \;\in\; M_{2-k}^!(\ker\rho),
    \qquad
    \kappa_{0,j} := \frac{(-k)!}{(2i)^{1-k}}\,\overline{c_{g_j}(0)}.
  \end{equation}
  \item \emph{(Differentially Transcendental Regime)} $h_j$ is differentially transcendental over $\FADE$ (in particular over $\C(q, E_2, E_4, E_6)$) if and only if
  \[
    g_j \not\equiv 0 \qquad \text{and} \qquad
    k \;\in\; \{1\} \;\cup\; \Bigl(\tfrac{1}{2} + \Z\Bigr)_{\le 3/2}.
  \]
  In particular, $k = 1$ is the unique integer weight exhibiting mock modular differential transcendence.
  If $\rho$ is irreducible and $G \not\equiv 0$, then $g_j \not\equiv 0$ for every $j$, so every component $h_j$ is differentially transcendental over $\FADE$ for all $k \in \{1\} \cup (\frac{1}{2}+\Z)_{\le 3/2}$.
\end{enumerate}

\medskip
\noindent\textbf{\textup{(B)} Exact Joint Differential Transcendence Degree.}
Let $h_1, \dots, h_m$ be arbitrary mock modular forms (scalar or components of finite-image vector-valued forms) of arbitrary weights $k_1, \dots, k_m \in \frac{1}{2}\Z$ on arbitrary finite-index subgroups $\widetilde{\Gamma}_1, \dots, \widetilde{\Gamma}_m \subset \Mp_2(\Z)$ with holomorphic shadows $g_1, \dots, g_m$.
Then
\begin{equation}\label{eq:exact-dtrdeg}
  \dtrdeg_{\FADE}\,\FADE\langle h_1, \dots, h_m \rangle
  \;=\;
  \dim_{\C}\Span_{\C}\!\bigl\{\, g_i \;:\; k_i \in \{1\} \cup (\tfrac{1}{2}+\Z)_{\le 3/2} \,\bigr\}.
\end{equation}
In particular, mock modular forms $h_1, \dots, h_m$ of weights $k_i \in \{1\} \cup (\frac{1}{2}+\Z)_{\le 3/2}$ are jointly differentially algebraically independent over $\FADE$ if and only if their shadows $g_1, \dots, g_m$ are $\C$-linearly independent.
\end{theorem}

\section{Metaplectic Reduction, the ADE Regime, and Field Transfer}
\label{sec:prelim}

\subsection{Metaplectic Reduction and Positive-Branch Parabolic Powers}

Let $\widetilde{\gamma}_1 := \bigl(\bigl(\begin{smallmatrix} 1 & 0 \\ 1 & 1 \end{smallmatrix}\bigr),\, (\tau+1)^{1/2}\bigr) \in \Mp_2(\Z)$ and $\widetilde{T} := \bigl(\bigl(\begin{smallmatrix} 1 & 1 \\ 0 & 1 \end{smallmatrix}\bigr),\, 1\bigr) \in \Mp_2(\Z)$, where $(\tau+1)^{1/2}$ denotes the principal square root ($\arg(\tau+1)^{1/2} \in (0,\pi/2)$ on $\Hh$).

\begin{lemma}[Metaplectic reduction and parabolic powers]\label{lem:metaplectic}
\leavevmode
\begin{enumerate}[(a)]
  \item For every integer $m \ge 1$, the $m$-th power of $\widetilde{\gamma}_1$ in $\Mp_2(\Z)$ carries the principal square root with positive sign:
  \begin{equation}\label{eq:gamma-power}
    \widetilde{\gamma}_1^m \;=\; \left(\begin{pmatrix} 1 & 0 \\ m & 1 \end{pmatrix},\; (m\tau + 1)^{1/2}\right).
  \end{equation}
  \item Given finitely many finite-index subgroups $\widetilde{\Gamma}_1, \dots, \widetilde{\Gamma}_m \subset \Mp_2(\Z)$ and finite-image representations $\rho_i : \widetilde{\Gamma}_i \to \GL_{d_i}(\C)$, the intersection
  \[
    \widetilde{\Gamma}_0 \;:=\; \bigcap_{i=1}^m \bigl(\widetilde{\Gamma}_i \cap \ker \rho_i\bigr)
  \]
  has finite index in $\Mp_2(\Z)$.
  Moreover, there exist positive integers $M, L \ge 1$ such that $\widetilde{\gamma}_1^M \in \widetilde{\Gamma}_0$ and $\widetilde{T}^L \in \widetilde{\Gamma}_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We induct on $m \ge 1$, the case $m = 1$ being the definition of $\widetilde{\gamma}_1$.
Assuming~\eqref{eq:gamma-power} for $m$, the metaplectic group law gives $\widetilde{\gamma}_1 \cdot \widetilde{\gamma}_1^m = \bigl(\bigl(\begin{smallmatrix} 1 & 0 \\ m+1 & 1 \end{smallmatrix}\bigr), \psi\bigr)$ where
\[
  \psi(\tau) \;=\; \left(\frac{\tau}{m\tau+1} + 1\right)^{1/2} (m\tau + 1)^{1/2}
  \;=\; \left(\frac{(m+1)\tau + 1}{m\tau + 1}\right)^{1/2} (m\tau + 1)^{1/2}.
\]
Write $\tau = x + iy \in \Hh$ ($y > 0$) and let $\theta_k := \arg(k\tau + 1) \in (0, \pi)$ for $k \ge 1$.
Since $\cot \theta_k = \frac{kx + 1}{ky} = \frac{x}{y} + \frac{1}{ky}$ is strictly decreasing in $k$ and $\cot : (0, \pi) \to \R$ is strictly decreasing, we have $0 < \theta_m < \theta_{m+1} < \pi$, hence $0 < \theta_{m+1} - \theta_m < \pi$.
Thus $\frac{(m+1)\tau+1}{m\tau+1} \in \Hh$ has principal argument $\theta_{m+1} - \theta_m$, so
\[
  \arg\psi(\tau) \;=\; \frac{\theta_{m+1} - \theta_m}{2} + \frac{\theta_m}{2} \;=\; \frac{\theta_{m+1}}{2} \;=\; \arg\bigl(((m+1)\tau + 1)^{1/2}\bigr) \;\in\; (0, \pi/2).
\]
Hence $\psi(\tau) = ((m+1)\tau + 1)^{1/2}$, completing the induction.

(b) Each $\ker\rho_i$ has finite index $[\widetilde{\Gamma}_i : \ker\rho_i] = |\rho_i(\widetilde{\Gamma}_i)| < \infty$ in $\widetilde{\Gamma}_i$, hence finite index in $\Mp_2(\Z)$.
A finite intersection of finite-index subgroups has finite index in $\Mp_2(\Z)$.
By the pigeonhole principle, among the powers $\{\widetilde{\gamma}_1^n : n \ge 0\}$ there exist $0 \le n_1 < n_2$ in the same left coset of $\widetilde{\Gamma}_0$, giving $M := n_2 - n_1 \ge 1$ with $\widetilde{\gamma}_1^M = \widetilde{\gamma}_1^{-n_1}\widetilde{\gamma}_1^{n_2} \in \widetilde{\Gamma}_0$.
The identical argument on $\{\widetilde{T}^n : n \ge 0\}$ yields $L \ge 1$ with $\widetilde{T}^L \in \widetilde{\Gamma}_0$.
\end{proof}

\subsection{The ADE Regime and \texorpdfstring{$\dtrdeg_{\C}\FADE = 0$}{diff.tr.deg\_C F\_ADE = 0}}

We next prove the ADE direction of Theorem~\ref{thm:main}(A) and establish that the entire field $\FADE$ is differentially algebraic over $\C$.
First we record the canonical non-holomorphic Eichler integral (whose proof is also needed in Section~\ref{sec:split}).

\begin{lemma}[Canonical non-holomorphic part]\label{lem:eichler-canonical}
Let $k \in \frac{1}{2}\Z$ and let $\widehat{h}$ be a scalar harmonic weak Maass form of weight $k$ on a finite-index subgroup $\widetilde{\Gamma}_0 \subset \Mp_2(\Z)$ with trivial multiplier and $\widetilde{T}^L \in \widetilde{\Gamma}_0$, having holomorphic shadow $g(\tau) = \xi_k(\widehat{h})(\tau) = c_g(0) + g_{\mathrm{cusp}}(\tau)$, where $g_{\mathrm{cusp}}(\tau) = \sum_{\lambda \in \frac{1}{L}\Z_{>0}} c_g(\lambda) q^\lambda$.
Define $h^-(\tau) := h_0^-(\tau) + h_{\mathrm{cusp}}^-(\tau)$, where
\begin{equation}\label{eq:h0-minus}
  h_0^-(\tau) \;:=\; \begin{cases}
    \dfrac{\overline{c_g(0)}}{1-k}\, y^{1-k}, & k \neq 1, \\[8pt]
    \overline{c_g(0)}\, \log y, & k = 1,
  \end{cases}
\end{equation}
and
\begin{equation}\label{eq:hcusp-minus}
  h_{\mathrm{cusp}}^-(\tau) \;:=\; i\cdot 2^{k-1}\int_{-\bar\tau}^{i\infty} \frac{\overline{g_{\mathrm{cusp}}(-\bar z)}}{(-i(z+\tau))^k}\,dz
  \;=\; -\sum_{\lambda \in \frac{1}{L}\Z_{>0}} (4\pi\lambda)^{k-1}\overline{c_g(\lambda)}\,\Gamma(1-k,\, 4\pi\lambda y)\, q^{-\lambda},
\end{equation}
where $\Gamma(s, v) := \int_v^\infty t^{s-1} e^{-t}\,dt$ is the upper incomplete Gamma function.
The subscript $\mathrm{cusp}$ here and below means subtraction of the constant at infinity only. Then $\xi_k(h^-) = g$, and $h := \widehat{h} - h^-$ is holomorphic on $\Hh$ with a meromorphic Fourier expansion $h(\tau) = \sum_{n \ge -N_0} a_n q^{n/L}$ converging on $\Hh$.
\end{lemma}

\begin{proof}
Since $y = \frac{\tau-\bar\tau}{2i}$ satisfies $\partial_{\bar\tau} y = \frac{i}{2}$, direct differentiation gives $\partial_{\bar\tau} h_0^-(\tau) = \frac{i}{2} y^{-k}\overline{c_g(0)}$ for both $k \neq 1$ and $k = 1$.
In~\eqref{eq:hcusp-minus}, parametrize the vertical ray from $-\bar\tau$ to $i\infty$ by $z = -\bar\tau + it$ ($t \ge 0$, $dz = i\,dt$).
Then $-i(z+\tau) = 2y + t > 0$ and $-\bar z = \tau + it$, so
\[
  \overline{g_{\mathrm{cusp}}(-\bar z)} \;=\; \sum_{\lambda \in \frac{1}{L}\Z_{>0}} \overline{c_g(\lambda)}\, e^{-2\pi i\lambda\bar\tau}\, e^{-2\pi\lambda t}.
\]
Because $g_{\mathrm{cusp}}$ decays exponentially as $t \to \infty$, term-by-term integration with the substitution $v = 2\pi\lambda(2y+t)$ gives
\[
  i\cdot 2^{k-1}\int_0^\infty \frac{\overline{g_{\mathrm{cusp}}(\tau+it)}}{(2y+t)^k}\,i\,dt
  \;=\; -2^{k-1}\sum_{\lambda > 0}\overline{c_g(\lambda)}\, e^{-2\pi i\lambda\bar\tau} e^{4\pi\lambda y} (2\pi\lambda)^{k-1}\int_{4\pi\lambda y}^\infty v^{-k} e^{-v}\,dv,
\]
which equals the right-hand side of~\eqref{eq:hcusp-minus} because $e^{-2\pi i\lambda\bar\tau + 4\pi\lambda y} = e^{-2\pi i\lambda(\bar\tau + 2iy)} = q^{-\lambda}$.
Differentiating the integral representation~\eqref{eq:hcusp-minus} with respect to $\bar\tau$ (using $\partial_{\bar\tau}(-\bar\tau) = -1$ and $-i(-\bar\tau+\tau) = 2y$) yields
\[
  \partial_{\bar\tau} h_{\mathrm{cusp}}^-(\tau) \;=\; i\cdot 2^{k-1} \cdot (-(-1)) \cdot \frac{\overline{g_{\mathrm{cusp}}(\tau)}}{(2y)^k} \;=\; \frac{i}{2}\,y^{-k}\overline{g_{\mathrm{cusp}}(\tau)}.
\]
Thus $\xi_k(h^-) = 2i y^k \overline{\frac{i}{2} y^{-k}\overline{g}} = g = \xi_k(\widehat{h})$, so $\partial_{\bar\tau} h = 0$ and $h$ is holomorphic on $\Hh$.
Since $\widetilde{T}^L \in \widetilde{\Gamma}_0$, both $\widehat{h}$ and $h^-$ are $L$-periodic in $\tau$, so $h(\tau + L) = h(\tau)$.
By the growth bound $\widehat{h}(\tau) = O(e^{Cy})$, the polynomial/logarithmic bound $h_0^-(\tau) = O(y^{1-k} + |\log y|)$, and the decay $h_{\mathrm{cusp}}^-(\tau) = O(y^{-k} e^{-2\pi y/L})$ as $y \to \infty$, $h$ grows at most linearly exponentially as $y \to \infty$, hence its Fourier expansion in $q^{1/L}$ has at most finitely many negative powers.
\end{proof}

\begin{proposition}[The ADE regime and closure of $\FADE$]\label{prop:ade}
Let $\widehat{h} = h + h^-$ be a scalar harmonic weak Maass form of weight $k \in \frac{1}{2}\Z$ with trivial multiplier on a finite-index subgroup $\widetilde{\Gamma}_0 \subset \Mp_2(\Z)$ and holomorphic shadow $g = \xi_k(\widehat{h}) \in M_{2-k}(\widetilde{\Gamma}_0)$.
\begin{enumerate}[(a)]
  \item If $g \equiv 0$, then $h \in M_k^!(\widetilde{\Gamma}_0)$ is algebraic over $\C(E_4, E_6)$ and satisfies an autonomous ADE of order at most $3$ over $\C$.
  \item If $k > 2$, then $g \equiv 0$ automatically and $h$ satisfies an autonomous ADE of order at most $3$ over $\C$.
  \item If $k = 2$, then $g \equiv c_0 \in \C$ is constant, $h - \frac{\pi \overline{c_0}}{3} E_2 \in M_2^!(\widetilde{\Gamma}_0)$, and $h$ satisfies an autonomous ADE of order at most $3$ over $\C$.
  \item If $k \in \Z_{\le 0}$, then Bol's identity holds:
  \begin{equation}\label{eq:bol-proof}
    \partial_\tau^{1-k} h + \kappa_0 \;=\; \partial_\tau^{1-k}\widehat{h} \;\in\; M_{2-k}^!(\widetilde{\Gamma}_0),
    \qquad
    \kappa_0 := \frac{(-k)!}{(2i)^{1-k}}\,\overline{c_g(0)},
  \end{equation}
  and $h$ satisfies an autonomous ADE of order at most $4 - k$ over $\C$.
  \item Every weakly holomorphic quasimodular form lies in $\overline{\C(E_2, E_4, E_6)}$ (autonomous ADE of order $\le 3$ over $\C$).
  Consequently, every element of $\FADE$ is differentially algebraic over $\C$, i.e., $\dtrdeg_{\C}\FADE = 0$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\Gamma_0 := \pi(\widetilde{\Gamma}_0) \subset \SL_2(\Z)$ (finite index), let $\overline{\Gamma}_0 \subset \PSL_2(\Z)$ be its projective image, and let $X(\Gamma_0) := \overline{\Gamma}_0 \backslash (\Hh \cup \PP^1(\Q))$ be the associated compact modular curve.
Recall Ramanujan's discriminant $\Delta(\tau) = q\prod_{n\ge 1}(1-q^n)^{24} = \frac{E_4^3 - E_6^2}{1728} \in S_{12}(\SL_2(\Z))$, which is nonvanishing on $\Hh$ and vanishes at every cusp.

(a) Since $2k \in \Z$ and $\phi(\tau)^2 = c\tau + d$ for all $(\gamma, \phi) \in \widetilde{\Gamma}_0$, the function $F := h^{24}/\Delta^{2k}$ satisfies $F(\gamma\tau) = F(\tau)$ for all $\gamma \in \Gamma_0$ (and trivially for $-I$), is meromorphic on $\Hh$, and is meromorphic at every cusp of $\Gamma_0$ because $h$ is weakly holomorphic.
Hence $F \in \C(X(\Gamma_0))$.
Since the natural projection $X(\Gamma_0) \to X(1) \cong \PP^1(\C)$ is a finite branched covering of degree $[\PSL_2(\Z) : \overline{\Gamma}_0] < \infty$, the function field $\C(X(\Gamma_0))$ is a finite algebraic extension of $\C(j) \subset \C(E_4, E_6)$, where $j = E_4^3/\Delta$.
Thus $h$ is algebraic over $K := \C(E_2, E_4, E_6)$.
By~\eqref{eq:ramanujan-odes}, $K$ is closed under $\thetaq$, so its algebraic closure $\overline{K} \subset \cM(\Hh)$ is also closed under $\thetaq$ and has $\trdeg_{\C}\overline{K} = \trdeg_{\C} K = 3$.
Therefore the four elements $h, \thetaq h, \thetaq^2 h, \thetaq^3 h \in \overline{K}$ are algebraically dependent over $\C$, yielding an autonomous ADE of order at most $3$ over $\C$.

(b) If $k > 2$, then $2(k-2) \in \Z_{>0}$ and $G_0 := g^{24}\Delta^{2(k-2)}$ is a $\Gamma_0$-invariant holomorphic function on $\Hh$ that vanishes at every cusp of $X(\Gamma_0)$.
By the Maximum Modulus Principle on the compact Riemann surface $X(\Gamma_0)$, $G_0 \equiv 0$, so $g \equiv 0$, reducing to~(a).

(c) If $k = 2$, then $g \in M_0(\widetilde{\Gamma}_0)$ descends to a holomorphic function on the compact Riemann surface $X(\Gamma_0)$, hence $g \equiv c_0 \in \C$ is constant.
Then $h^-(\tau) = -\overline{c_0}/y$ by~\eqref{eq:h0-minus}.
Since $E_2^*(\tau) := E_2(\tau) - \frac{3}{\pi y}$ transforms as a weight-$2$ modular form on $\SL_2(\Z)$ and satisfies $\xi_2(E_2^*) = 2i y^2 \overline{\partial_{\bar\tau}(-3/(\pi y))} = \frac{3}{\pi}$, the combination
\[
  \widehat{h}(\tau) - \frac{\pi \overline{c_0}}{3} E_2^*(\tau) \;=\; h(\tau) - \frac{\pi \overline{c_0}}{3} E_2(\tau)
\]
is holomorphic on $\Hh$ and lies in $M_2^!(\widetilde{\Gamma}_0) \subset \overline{K}$.
Hence $h \in \C E_2 + \overline{K} = \overline{K}$ satisfies an autonomous ADE of order at most $3$ over $\C$.

(d) Let $k \in \Z_{\le 0}$ and set $N := 1 - k \in \Z_{\ge 1}$.
Bol's classical identity~\cite{Bol1949} states that for any smooth function $F : \Hh \to \C$ and any $\gamma = \bigl(\begin{smallmatrix} a & b \\ c & d \end{smallmatrix}\bigr) \in \SL_2(\R)$,
\[
  \partial_\tau^N\!\bigl((c\tau + d)^{-k} F(\gamma\tau)\bigr) \;=\; (c\tau + d)^{-2+k} (\partial_\tau^N F)(\gamma\tau),
\]
which holds verbatim for smooth (non-holomorphic) functions because $\partial_\tau(\gamma\bar\tau) = 0$.
Applying this to $F = \widehat{h}$ shows that $\partial_\tau^N \widehat{h}$ transforms with weight $2 - k$ on $\Gamma_0$.
Moreover, for each $\lambda \in \frac{1}{L}\Z_{>0}$, the elementary identity for the incomplete Gamma function at positive integer argument $N$ gives
\[
  \Gamma(N, 4\pi\lambda y)\, q^{-\lambda} \;=\; (N-1)!\, e^{-2\pi i\lambda\bar\tau} \sum_{j=0}^{N-1} \frac{(4\pi\lambda)^j}{j!}\left(\frac{\tau - \bar\tau}{2i}\right)^j.
\]
Each term is an antiholomorphic function times a polynomial in $\tau$ of degree at most $N - 1 < N$, so $\partial_\tau^N$ annihilates $h_{\mathrm{cusp}}^-$ identically.
On the zero mode~\eqref{eq:h0-minus}, $\partial_\tau^N\bigl(\frac{\overline{c_g(0)}}{N}\bigl(\frac{\tau-\bar\tau}{2i}\bigr)^N\bigr) = \frac{(N-1)!}{(2i)^N}\overline{c_g(0)} = \kappa_0$.
Thus $\partial_\tau^N \widehat{h} = \partial_\tau^N h + \kappa_0$ is holomorphic on $\Hh$ and transforms with weight $2 - k$ on $\Gamma_0$.
At any cusp $\sigma(i\infty)$ ($\widetilde{\sigma} = (\sigma, \psi) \in \Mp_2(\Z)$), Bol's identity gives $(\partial_\tau^N \widehat{h})|_{2-k}\widetilde{\sigma} = \partial_\tau^N(\widehat{h}|_k\widetilde{\sigma}) = \partial_\tau^N h_\sigma + \kappa_{0,\sigma}$, which is meromorphic at $i\infty$ because $\widehat{h}|_k\widetilde{\sigma}$ has linear exponential growth $O(e^{Cy})$ as $y \to \infty$ by Definition~\ref{def:hwmf}(3) and Lemma~\ref{lem:eichler-canonical}.
This proves~\eqref{eq:bol-proof}.
Writing $\widetilde{F} := (2\pi i)^{-N}(\partial_\tau^N h + \kappa_0) = \thetaq^N h + \frac{(-k)!}{(-4\pi)^N}\overline{c_g(0)} \in M_{2-k}^!(\widetilde{\Gamma}_0)$, part~(a) provides a nonzero polynomial $P \in \C[Y_0, Y_1, Y_2, Y_3]$ with $P(\widetilde{F}, \thetaq\widetilde{F}, \thetaq^2\widetilde{F}, \thetaq^3\widetilde{F}) = 0$, which is an autonomous ADE of order at most $3 + N = 4 - k$ over $\C$ for $h$.

(e) Every weakly holomorphic quasimodular form of weight $w$ and depth $p$ on $(\widetilde{\Gamma}, \nu)$ is a polynomial $\sum_{j=0}^p f_j E_2^j$ with $f_j \in M_{w-2j}^!(\widetilde{\Gamma}, \nu)$~\cite[Prop.~20]{Zagier2008}, hence lies in $\overline{K}$ and satisfies an autonomous ADE of order $\le 3$ over $\C$.
Since every $q^\lambda$ ($\lambda \in \Q$) satisfies $\thetaq(q^\lambda) = \lambda q^\lambda$ (order $1$ over $\C$), every generator of $\FADE$ over $\C$ is differentially algebraic over $\C$.
By Lemma~\ref{lem:transfer}(a) applied with $K = \C$ and $F = \FADE$, every element of $\FADE$ is differentially algebraic over $\C$, i.e., $\dtrdeg_{\C}\FADE = 0$.
\end{proof}

\subsection{Elementary Differential Transcendence Transfer}

To remove all coefficients from $\FADE$ before entering the analytic proof, we include a short, direct proof of differential transcendence transfer over differentially algebraic base fields (cf.\ Kolchin~\cite[Ch.~II, \S 9]{Kolchin1973}).

\begin{lemma}[Differential transcendence transfer]\label{lem:transfer}
Let $K \subset F \subset \mathcal{U}$ be differential fields of characteristic $0$ such that $F$ is generated as a differential field over $K$ by elements that are differentially algebraic over $K$.
Then:
\begin{enumerate}[(a)]
  \item every element of $F$ is differentially algebraic over $K$;
  \item elements $h_1, \dots, h_s \in \mathcal{U}$ are jointly differentially algebraically independent over $F$ if and only if they are jointly differentially algebraically independent over $K$.
\end{enumerate}
\end{lemma}

\begin{proof}
First consider any finitely generated differential subfield $F_0 = K\langle f_1, \dots, f_t \rangle \subset F$ where each $f_\ell$ is differentially algebraic over $K$.
For each $1 \le \ell \le t$, choose a nonzero polynomial $Q_\ell \in K[Y_0, \dots, Y_{d_\ell}]$ of minimal order $d_\ell \ge 0$, and among those of order $d_\ell$, of minimal degree in $Y_{d_\ell}$, such that $Q_\ell(f_\ell, f_\ell', \dots, f_\ell^{(d_\ell)}) = 0$.
Since $\operatorname{char} K = 0$ and $\deg_{Y_{d_\ell}} Q_\ell \ge 1$, the separant $S_\ell := \frac{\partial Q_\ell}{\partial Y_{d_\ell}}$ has strictly smaller degree in $Y_{d_\ell}$, so $S_\ell(f_\ell, \dots, f_\ell^{(d_\ell)}) \neq 0$.
Differentiating $Q_\ell(f_\ell, \dots, f_\ell^{(d_\ell)}) = 0$ repeatedly gives $S_\ell \cdot f_\ell^{(d_\ell+n)} + R_{\ell, n}(f_\ell, \dots, f_\ell^{(d_\ell+n-1)}) = 0$, whence by induction $f_\ell^{(d_\ell+n)} \in K(f_\ell, \dots, f_\ell^{(d_\ell)})$ for all $n \ge 1$.
Since $f_\ell^{(d_\ell)}$ is algebraic over $K(f_\ell, \dots, f_\ell^{(d_\ell-1)})$, we have $\trdeg_K K\langle f_\ell \rangle \le d_\ell$, and therefore
\begin{equation}\label{eq:trdeg-F0}
  B \;:=\; \trdeg_K F_0 \;\le\; \sum_{\ell=1}^t d_\ell \;<\; \infty.
\end{equation}
For~(a), any $g \in F$ lies in some such $F_0$; then $g, g', \dots, g^{(B)} \in F_0$ are $B + 1$ elements in a field of transcendence degree at most $B$ over $K$, hence algebraically dependent over $K$.

For~(b), the forward implication is immediate from $K \subset F$.
Conversely, suppose $h_1, \dots, h_s$ are jointly differentially algebraically independent over $K$, yet satisfy a nontrivial algebraic differential relation over $F$.
Let $F_0 = K\langle f_1, \dots, f_t \rangle \subset F$ be generated by the finitely many coefficients of this relation (each differentially algebraic over $K$ by~(a)), so $B := \trdeg_K F_0 < \infty$ by~\eqref{eq:trdeg-F0}.
Choose a minimal order $r \ge 0$ for which there exists a nonzero polynomial $P \in F_0[(X_{i,j})_{1\le i\le s,\, 0\le j\le r}]$ annihilating $(h_i^{(j)})$, and among all such order-$r$ annihilators choose $P$ of minimal total degree.
By minimality of $r$ (and, when $r = 0$, the fact that a nonzero annihilator cannot be constant), some variable $X_{i_0, r}$ appears in $P$ with positive degree; by minimality of total degree and $\operatorname{char} F_0 = 0$, the partial derivative $S_P := \frac{\partial P}{\partial X_{i_0, r}}$ satisfies $S_P((h_i^{(j)})) \neq 0$.
Differentiating $P((h_i^{(j)})) = 0$ successively $k = 1, 2, \dots, N - r$ times (for any $N \ge r$) produces
\[
  S_P\bigl((h_i^{(j)})\bigr)\, h_{i_0}^{(r+k)}
  + \sum_{i \neq i_0} \frac{\partial P}{\partial X_{i, r}}\bigl((h_i^{(j)})\bigr)\, h_i^{(r+k)}
  + (\text{terms of order } \le r + k - 1) \;=\; 0,
\]
expressing $h_{i_0}^{(r+k)}$ rationally over $F_0$ in terms of all derivatives of order $\le r + k - 1$ together with $\{h_i^{(r+k)} : i \neq i_0\}$.
Moreover, since $S_P((h_i^{(j)})) \neq 0$, the polynomial $P$ viewed in $X_{i_0, r}$ does not vanish identically upon substituting the remaining variables, so $h_{i_0}^{(r)}$ is algebraic over $F_0(\{h_i^{(j)} : j \le r,\, (i,j) \neq (i_0, r)\})$.
Consequently, the finite-jet field $M_N := F_0((h_i^{(j)})_{1\le i\le s,\, 0\le j\le N})$ is algebraic over the subfield generated over $F_0$ by the $s(N+1) - (N - r + 1)$ elements $\{h_i^{(j)} : 0 \le j \le N\} \setminus \{h_{i_0}^{(r)}, \dots, h_{i_0}^{(N)}\}$, so $\trdeg_{F_0} M_N \le s(N+1) - (N - r + 1)$.
On the other hand, $L_N := K((h_i^{(j)})_{0\le j\le N}) \subset M_N$ has $\trdeg_K L_N = s(N+1)$ by hypothesis.
Additivity of transcendence degree gives
\[
  s(N+1) \;=\; \trdeg_K L_N \;\le\; \trdeg_K M_N \;=\; \trdeg_K F_0 + \trdeg_{F_0} M_N \;\le\; B + s(N+1) - (N - r + 1),
\]
whence $N + 1 \le B + r$ for every $N \ge r$, a contradiction for $N = B + r$.
\end{proof}

\section{Single-Cusp \texorpdfstring{$y = 1$}{y = 1} Eichler Split and Gevrey-1 Analysis}
\label{sec:split}

\subsection{The Single-Cusp \texorpdfstring{$y = 1$}{y = 1} Eichler Integral Split}

Let $\widehat{h} = h + h^-$ be a scalar harmonic weak Maass form of weight $k \in \{1\} \cup (\frac{1}{2}+\Z)_{\le 3/2}$ with trivial multiplier on $\widetilde{\Gamma}_0 \subset \Mp_2(\Z)$ and holomorphic shadow $g(\tau) = c_g(0) + g_{\mathrm{cusp}}(\tau) \in M_{2-k}(\widetilde{\Gamma}_0)$, where $\widetilde{\gamma}_1^M, \widetilde{T}^L \in \widetilde{\Gamma}_0$ ($M, L \ge 1$) are given by Lemma~\ref{lem:metaplectic}.
Write $\gamma := \bigl(\begin{smallmatrix} 1 & 0 \\ M & 1 \end{smallmatrix}\bigr)$.
For $u \in (0, 1)$, define
\begin{equation}\label{eq:tau-u}
  \tau(u) \;:=\; -\frac{1}{M} + \frac{iu}{M^2}, \qquad
  \gamma\tau(u) \;=\; \frac{1}{M} + \frac{i}{u}, \qquad
  M\tau(u) + 1 \;=\; \frac{iu}{M}.
\end{equation}
Notice that $\arg(M\tau(u)+1) = +\frac{\pi}{2}$, so the principal branch gives $(M\tau(u)+1)^k = (iu/M)^k = e^{i\pi k/2}(u/M)^k$, and the derivation $\thetaq = \frac{1}{2\pi i}\frac{d}{d\tau}$ pulls back along $\tau(u)$ to
\begin{equation}\label{eq:theta-pullback}
  \thetaq \;=\; -\frac{M^2}{2\pi}\,\frac{d}{du}.
\end{equation}
Because $c_g(0)$ may be nonzero at weight $k \le 1$ (so $g(1/M + iy) \sim c_g(0)(-iMy)^{k-2}$ is non-integrable at $y = 0$), splitting the Eichler integral at the interior point $y = 1$ (equivalently $t = 1/M^2$) is essential.

\begin{proposition}[Single-cusp $y = 1$ Eichler integral split]\label{prop:y1-split}
For every $k \in \{1\} \cup (\frac{1}{2}+\Z)_{\le 3/2}$, every holomorphic shadow $g(\tau) = c_g(0) + \sum_{\lambda \in \frac{1}{L}\Z_{>0}} c_g(\lambda) q^\lambda \in M_{2-k}(\widetilde{\Gamma}_0)$, and every $u \in (0, 1)$, the holomorphic part $h$ satisfies the exact identity
\begin{equation}\label{eq:y1-split}
  h\!\left(-\frac{1}{M} + \frac{iu}{M^2}\right)
  \;=\;
  \left(\frac{iu}{M}\right)^{-k} h\!\left(\frac{1}{M} + \frac{i}{u}\right)
  - 2^{k-1}\left(\frac{i}{M}\right)^{-k} \Phi_{[1,\infty)}(u)
  + F_{\mathrm{hol}}(u) + E_{\mathrm{elem}}(u),
\end{equation}
where:
\begin{enumerate}[(a)]
  \item $\Phi_{[1,\infty)}(u)$ is the convergent Eichler tail integral
  \begin{equation}\label{eq:Phi-def}
    \Phi_{[1,\infty)}(u) \;:=\; \int_1^\infty \frac{b(y)}{(1 + uy)^k}\,dy,
    \qquad
    b(y) \;:=\; \overline{g_{\mathrm{cusp}}\!\left(\frac{1}{M} + iy\right)}
    \;=\; \sum_{\lambda \in \frac{1}{L}\Z_{>0}} \overline{c_g(\lambda)}\, e^{-2\pi i\lambda/M}\, e^{-2\pi\lambda y};
  \end{equation}
  \item $F_{\mathrm{hol}}(u)$ extends to a single-valued holomorphic function on the open unit disk $\D_1 := \{|u| < 1\}$:
  \begin{equation}\label{eq:Fhol-def}
    F_{\mathrm{hol}}(u) \;:=\; 2^{k-1}\int_{1/M^2}^\infty \frac{\overline{g_{\mathrm{cusp}}(-1/M + it)}}{(t + u/M^2)^k}\,dt \;\in\; \cO(\D_1);
  \end{equation}
  \item $E_{\mathrm{elem}}(u)$ vanishes identically when $c_g(0) = 0$, and in general is given by the exact closed forms
  \begin{equation}\label{eq:Eelem-def}
    E_{\mathrm{elem}}(u) \;=\; \begin{cases}
      \dfrac{2^{k-1}\,\overline{c_g(0)}}{1-k}\,(1+u)^{1-k}\!\left[\left(\dfrac{i}{M}\right)^{-k} u^{-1} - M^{2k-2}\right] \;\in\; \cO(\D_1)[u^{-1}], & k \in \frac{1}{2}+\Z, \\[12pt]
      \overline{c_g(0)}\!\left[\dfrac{M}{iu}\log\!\left(\dfrac{1+u}{2u}\right) + \log\!\left(\dfrac{2M^2}{1+u}\right)\right] \;\in\; \cO(\D_1)[u^{-1}, \log u], & k = 1.
    \end{cases}
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:metaplectic}(a), $\widehat{h}(\gamma\tau) = (M\tau + 1)^k \widehat{h}(\tau) = (iu/M)^k \widehat{h}(\tau)$ at $\tau = \tau(u)$, hence
\begin{equation}\label{eq:mod-bracket}
  h(\tau) \;=\; \left(\frac{iu}{M}\right)^{-k} h(\gamma\tau)
  + \left(\frac{iu}{M}\right)^{-k}\Bigl[h^-(\gamma\tau) - \left(\frac{iu}{M}\right)^k h^-(\tau)\Bigr].
\end{equation}
Write $\alpha := u/M^2 \in (0, 1/M^2)$.
Parametrizing $z = \frac{1}{M} + it$ ($t \ge \alpha$) in~\eqref{eq:hcusp-minus} for $\tau = -\frac{1}{M} + i\alpha$ gives
\[
  h_{\mathrm{cusp}}^-(\tau) \;=\; -2^{k-1}\int_\alpha^\infty \frac{\overline{g_{\mathrm{cusp}}(-1/M + it)}}{(t+\alpha)^k}\,dt
  \;=\; -2^{k-1}\left(\int_\alpha^{1/M^2} + \int_{1/M^2}^\infty\right)\frac{\overline{g_{\mathrm{cusp}}(-1/M + it)}}{(t+\alpha)^k}\,dt.
\]
The upper integral $\int_{1/M^2}^\infty$, multiplied by $-(iu/M)^k$ and then divided by $(iu/M)^k$ in~\eqref{eq:mod-bracket}, yields precisely $+F_{\mathrm{hol}}(u)$ in~\eqref{eq:Fhol-def}.
For $|u| \le r < 1$ and $t \ge 1/M^2$, we have $\Re(t + u/M^2) \ge t - r/M^2 \ge (1-r)/M^2 > 0$ (keeping $(t + u/M^2)^{-k}$ in the principal branch), while $\overline{g_{\mathrm{cusp}}(-1/M + it)} = O(e^{-2\pi t/L})$; thus $F_{\mathrm{hol}} \in \cO(\D_1)$.

On the lower interval $t \in [\alpha, 1/M^2]$, substitute $t = \frac{1}{M^2 y}$ so $y$ runs from $1/u$ down to $1$ with $dt = -\frac{dy}{M^2 y^2}$.
Set $\tau' := -\frac{1}{M} + \frac{i}{M^2 y} \in \Hh$; then $\gamma\tau' = \frac{1}{M} + iy$ and $M\tau' + 1 = \frac{i}{My}$ (argument $+\frac{\pi}{2}$).
Since $g \in M_{2-k}(\widetilde{\Gamma}_0)$, modularity gives $g(\frac{1}{M}+iy) = (i/(My))^{2-k} g(\tau')$, hence
\[
  g\!\left(-\frac{1}{M} + \frac{i}{M^2 y}\right) \;=\; (-iMy)^{2-k} g\!\left(\frac{1}{M} + iy\right),
\]
where both powers are evaluated by multiplying the principal logarithm of the base by the indicated exponent.
Taking complex conjugates and subtracting $\overline{c_g(0)}$ yields
\begin{equation}\label{eq:gcusp-inv}
  \overline{g_{\mathrm{cusp}}\!\left(-\frac{1}{M} + \frac{i}{M^2 y}\right)}
  \;=\; (iMy)^{2-k}\overline{g_{\mathrm{cusp}}\!\left(\frac{1}{M} + iy\right)} + (iMy)^{2-k}\overline{c_g(0)} - \overline{c_g(0)}.
\end{equation}
On the first term of~\eqref{eq:gcusp-inv}, since $t + \alpha = \frac{u}{M^2 y}(y + 1/u)$ and $(iu/M)^k (iMy)^{2-k} = -u^k M^{2-2k} y^{2-k}$, we obtain
\begin{align*}
  2^{k-1}\!\left(\frac{iu}{M}\right)^k \int_\alpha^{1/M^2} \frac{(iMy)^{2-k}\overline{g_{\mathrm{cusp}}(1/M + iy)}}{(t+\alpha)^k}\,dt
  &\;=\; 2^{k-1}\int_1^{1/u} \frac{-u^k M^{2-2k} y^{2-k}}{(u/(M^2 y))^k (y+1/u)^k}\,b(y)\,\frac{dy}{M^2 y^2} \\
  &\;=\; -2^{k-1}\int_1^{1/u} \frac{b(y)}{(y + 1/u)^k}\,dy.
\end{align*}
Meanwhile, parametrizing $z = -\frac{1}{M} + iy$ ($y \ge 1/u$) in~\eqref{eq:hcusp-minus} for $\gamma\tau = \frac{1}{M} + \frac{i}{u}$ gives
\[
  h_{\mathrm{cusp}}^-(\gamma\tau) \;=\; -2^{k-1}\int_{1/u}^\infty \frac{b(y)}{(y + 1/u)^k}\,dy.
\]
Adding the two integrals combines $\int_1^{1/u} + \int_{1/u}^\infty = \int_1^\infty$, and dividing by $(iu/M)^k = (i/M)^k u^k$ yields
\[
  -\left(\frac{iu}{M}\right)^{-k}\cdot 2^{k-1}\int_1^\infty \frac{b(y)}{(y+1/u)^k}\,dy
  \;=\; -2^{k-1}\left(\frac{i}{M}\right)^{-k}\int_1^\infty \frac{b(y)}{(1+uy)^k}\,dy
  \;=\; -2^{k-1}\left(\frac{i}{M}\right)^{-k}\Phi_{[1,\infty)}(u).
\]

It remains to sum the three $c_g(0)$ contributions in~\eqref{eq:mod-bracket}: $h_0^-(\gamma\tau) - (iu/M)^k h_0^-(\tau)$, together with the remaining two terms of~\eqref{eq:gcusp-inv}, namely $-2^{k-1}\overline{c_g(0)}\int_1^{1/u} (y+1/u)^{-k}\,dy$ and $-2^{k-1}(iu/M)^k\overline{c_g(0)}\int_\alpha^{1/M^2} (t+\alpha)^{-k}\,dt$.
\begin{itemize}
  \item For $k \in \frac{1}{2}+\Z$ ($k \neq 1$), evaluating the two elementary integrals gives
  \begin{align*}
    \frac{\overline{c_g(0)}}{1-k}\Bigl[u^{k-1} - \left(\frac{iu}{M}\right)^k\left(\frac{u}{M^2}\right)^{1-k}\Bigr]
    &- \frac{2^{k-1}\overline{c_g(0)}}{1-k}\Bigl[\left(\frac{2}{u}\right)^{1-k} - \left(1+\frac{1}{u}\right)^{1-k}\Bigr] \\
    &- \frac{2^{k-1}\overline{c_g(0)}}{1-k}\left(\frac{iu}{M}\right)^k\Bigl[\left(\frac{1+u}{M^2}\right)^{1-k} - \left(\frac{2u}{M^2}\right)^{1-k}\Bigr].
  \end{align*}
  Both $u^{k-1}$ terms cancel identically ($1 - 2^{k-1}\cdot 2^{1-k} = 0$), and both $(u/M^2)^{1-k}$ terms cancel identically ($-1 + 2^{k-1}\cdot 2^{1-k} = 0$).
  Dividing the surviving terms by $(iu/M)^k$ gives the first line of~\eqref{eq:Eelem-def}; since $(1+u)^{1-k} \in \cO(\D_1)$, we have $E_{\mathrm{elem}} \in \cO(\D_1)[u^{-1}]$.
  \item For $k = 1$, the three terms are
  \[
    \overline{c_g(0)}\Bigl[-\log u - \frac{iu}{M}\log\frac{u}{M^2}\Bigr]
    - \overline{c_g(0)}\Bigl[\log\frac{2}{u} - \log\frac{1+u}{u}\Bigr]
    - \frac{iu}{M}\overline{c_g(0)}\Bigl[\log\frac{1+u}{M^2} - \log\frac{2u}{M^2}\Bigr].
  \]
  Dividing by $iu/M$, the $-\log u$ and $+\log u$ inside the $u^0$ bracket cancel identically, yielding the second line of~\eqref{eq:Eelem-def}.
\end{itemize}
This completes the proof.
\end{proof}

\subsection{Uniform Gevrey-1 Asymptotics and the Watson uniqueness lemma}

We recall that a holomorphic function $A(u)$ on a sector $S(\theta_0, u_0) := \{u \in \C : 0 < |u| < u_0,\, |\arg u| < \theta_0\}$ has \emph{uniform Gevrey-$1$ asymptotics} $\widehat{A}(u) = \sum_{n=0}^\infty a_n u^n \in \C[[u]]$ if there exist constants $C, B > 0$ such that for all $N \ge 0$ and all $u \in S(\theta_0, u_0)$,
\begin{equation}\label{eq:gevrey1-def}
  \left|A(u) - \sum_{n=0}^{N-1} a_n u^n\right| \;\le\; C B^N N!\, |u|^N.
\end{equation}

\begin{lemma}[Gevrey-$1$ asymptotics of $\Phi_{[1,\infty)}^{(j)}$ and algebra closure]\label{lem:gevrey}
\leavevmode
\begin{enumerate}[(a)]
  \item For every $k \in \frac{1}{2}\Z$, every integer $j \ge 0$, and every $u_0 > 0$, the $j$-th derivative $\Phi_{[1,\infty)}^{(j)}(u)$ is holomorphic on $\C \setminus (-\infty, 0]$ and satisfies uniform Gevrey-$1$ asymptotics on the bounded sector $\{0 < |u| \le u_0,\, |\arg u| \le \frac{3\pi}{4}\}$ (of opening $\frac{3\pi}{2} > \pi$) with formal power series
  \begin{equation}\label{eq:Phi-formal}
    \widehat{\Phi}_{[1,\infty)}^{(j)}(u) \;=\; \sum_{n=0}^\infty (n+j)(n+j-1)\cdots(n+1)\binom{-k}{n+j} \mu_{n+j}\, u^n,
    \qquad \mu_m := \int_1^\infty y^m b(y)\,dy.
  \end{equation}
  \item If $A_1, A_2$ have uniform Gevrey-$1$ asymptotics $\widehat{A}_1, \widehat{A}_2$ on $S(\theta_0, u_0)$, then so do $A_1 + A_2$ and $A_1 A_2$ (with formal series $\widehat{A}_1 + \widehat{A}_2$ and $\widehat{A}_1 \widehat{A}_2$), and every $f \in \cO(\D_{\rho_0})$ has uniform Gevrey-$1$ asymptotics given by its Taylor series on $S(\theta_0, \rho_0/2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For any $u \in \C \setminus (-\infty, 0]$ and $y \ge 1$, $1 + uy \notin (-\infty, 0]$, so differentiation under the integral sign gives
\[
  \Phi_{[1,\infty)}^{(j)}(u) \;=\; (-1)^j (k)_j \int_1^\infty \frac{y^j b(y)}{(1 + uy)^{k+j}}\,dy,
\]
where $(k)_j := k(k+1)\cdots(k+j-1)$.
On the sector $|\arg u| \le \frac{3\pi}{4}$, every $t \in [0, 1]$ and $y \ge 1$ satisfy $\arg(tuy) = \arg u \in [-\frac{3\pi}{4}, \frac{3\pi}{4}]$, hence
\[
  |1 + tuy|^2 \;=\; 1 + 2t|u|y\cos(\arg u) + (t|u|y)^2 \;\ge\; 1 - \sqrt{2}\,t|u|y + (t|u|y)^2 \;\ge\; \frac{1}{2}.
\]
In particular, $|1 + tuy| \ge 2^{-1/2}$ uniformly.
For any integer $N \ge N_* := \max(1, \lceil -k - j \rceil)$ (so $k + j + N \ge 0$), Taylor's integral remainder for $(1+w)^{-k-j}$ at $w = uy$ gives
\[
  (1 + uy)^{-k-j} \;=\; \sum_{n=0}^{N-1} \binom{-k-j}{n} (uy)^n
  + N\binom{-k-j}{N} (uy)^N \int_0^1 (1-t)^{N-1}(1+tuy)^{-k-j-N}\,dt.
\]
Since $|1+tuy|^{-(k+j+N)} \le 2^{(k+j+N)/2}$, $\bigl|N\binom{-k-j}{N}\bigr| \le C_0 2^N$, and $|b(y)| \le C_1 e^{-2\pi y/L}$ on $y \ge 1$ gives
\[
  \int_1^\infty y^{N+j} |b(y)|\,dy \;\le\; C_1 \left(\frac{L}{2\pi}\right)^{N+j+1} (N+j)! \;\le\; C_2 B_0^N N!,
\]
multiplying by $(-1)^j(k)_j y^j b(y)$ and integrating over $y \in [1, \infty)$ establishes~\eqref{eq:gevrey1-def} for all $N \ge N_*$.
For each of the finitely many $0 \le N < N_*$, writing $R_N(u) = R_{N_*}(u) + \sum_{n=N}^{N_*-1} a_n u^n$ and using $|u| \le u_0$ gives $|R_N(u)| \le C' |u|^N$ on $\{0 < |u| \le u_0,\, |\arg u| \le \frac{3\pi}{4}\}$, yielding~\eqref{eq:gevrey1-def} for all $N \ge 0$ upon adjusting $C, B$.

(b) Linearity is immediate, and for $f(z) = \sum c_n z^n \in \cO(\D_{\rho_0})$ Cauchy's estimate on the circle $|z| = \frac{3}{4}\rho_0$ gives $|c_n| \le M(\frac{4}{3\rho_0})^n$, so on $|u| \le \rho_0/2$ (where $\frac{4|u|}{3\rho_0} \le \frac{2}{3}$) the $N$-th remainder is bounded by $3M(\frac{4}{3\rho_0})^N |u|^N \le 3M(\frac{4}{3\rho_0})^N N! |u|^N$.
For the product $A_1 A_2$, assume $|A_\nu(u) - \sum_{n<N} a_{\nu,n} u^n| \le C B^N N! |u|^N$ ($\nu = 1, 2$) on $S(\theta_0, u_0)$.
Subtracting the bounds at $N = n$ and $N = n + 1$ and letting $u \to 0$ gives $|a_{\nu, n}| \le C B^n n!$ (and in particular $|A_2(u)| \le C_2$ is bounded on $S(\theta_0, u_0)$).
Writing $R_{\nu, N}(u) := A_\nu(u) - \sum_{n=0}^{N-1} a_{\nu, n} u^n$, we have the exact identity
\[
  A_1(u) A_2(u) - \sum_{m=0}^{N-1} \Bigl(\sum_{p+q=m} a_{1,p} a_{2,q}\Bigr) u^m
  \;=\; R_{1,N}(u) A_2(u) + \sum_{p=0}^{N-1} a_{1,p} u^p R_{2, N-p}(u).
\]
Here $|R_{1,N}(u) A_2(u)| \le C_2 C B^N N! |u|^N$, while
\[
  \sum_{p=0}^{N-1} |a_{1,p}|\, |u|^p\, |R_{2, N-p}(u)|
  \;\le\; \sum_{p=0}^{N-1} (C B^p p!)\, C B^{N-p} (N-p)!\, |u|^N
  \;=\; C^2 B^N |u|^N \sum_{p=0}^{N-1} p!\,(N-p)!.
\]
Because $p!(N-p)! = N!/\binom{N}{p} \le N!$ for $0 \le p \le N - 1$, the sum is bounded by $N \cdot N! \le 2^N N!$, yielding the uniform Gevrey-$1$ bound $(C_2 C + C^2)(2B)^N N! |u|^N$.
\end{proof}

The opening matters when we pass from formal vanishing to analytic vanishing. On $|\arg u|\le\theta<\pi/2$, the nonzero function $e^{-1/u}$ is bounded in modulus by $e^{-\cos(\theta)/|u|}\le N!(|u|/\cos\theta)^N$ for every $N$. Thus even a zero Gevrey-$1$ expansion on each closed subsector of the right half-plane leaves an ambiguity. Our uniform estimates on a sector of opening $3\pi/2>\pi$ remove it by Watson's lemma.

\begin{lemma}[Watson uniqueness lemma]\label{lem:watson}
Let $A(u)$ be holomorphic on $\{0 < |u| \le u_1,\, |\arg u| \le \frac{3\pi}{4}\}$ and satisfy uniform Gevrey-$1$ asymptotics~\eqref{eq:gevrey1-def} with zero formal expansion $\widehat{A}(u) \equiv 0$.
Then $A(u) \equiv 0$ identically.
\end{lemma}

\begin{proof}
Since $\widehat{A} \equiv 0$,~\eqref{eq:gevrey1-def} gives $|A(u)| \le C B^N N! |u|^N$ for all $N \ge 0$.
Choosing $N = \lfloor (B|u|)^{-1} \rfloor$ and applying $N! \le 3\sqrt{N+1}\, N^N e^{-N}$ for $N \ge 1$ (while for $|u| > 1/B$, i.e., $N = 0$,~\eqref{eq:gevrey1-def} gives $|A(u)| \le C \le (C e^{c'B}) e^{-c'/|u|}$) yields constants $C', c' > 0$ such that $|A(u)| \le C' e^{-c'/|u|}$ for all $0 < |u| \le u_1$, $|\arg u| \le \frac{3\pi}{4}$.
Put $z := 1/u$ and $R_0 := 1/u_1$, and restrict to the subsector $\Sigma := \{|z| \ge R_0,\, |\arg z| \le \frac{2\pi}{3}\}$.
Set $\beta := \frac{4}{5} \in (0, 1)$, so $\beta \cdot \frac{2\pi}{3} = \frac{8\pi}{15} \in (\frac{\pi}{2}, \pi)$ and $\cos(\frac{8\pi}{15}) < 0$.
For any $\lambda > 0$ and any $R > R_0$, consider the holomorphic function $h_\lambda(z) := e^{\lambda(z^{4/5} - R_0^{4/5})} A(1/z)$ on the compact sector $\Sigma_R := \{R_0 \le |z| \le R,\, |\arg z| \le \frac{2\pi}{3}\}$:
\begin{itemize}
  \item on the boundary rays $\arg z = \pm \frac{2\pi}{3}$: $\Re(z^{4/5}) = |z|^{4/5}\cos(\frac{8\pi}{15}) < 0 < R_0^{4/5}$, so $|h_\lambda(z)| \le C'$;
  \item on the inner arc $|z| = R_0$: $\Re(z^{4/5} - R_0^{4/5}) \le R_0^{4/5} - R_0^{4/5} = 0$, so $|h_\lambda(z)| \le C'$;
  \item on the outer arc $|z| = R$: $|h_\lambda(z)| \le C' e^{\lambda R^{4/5} - c' R} \to 0$ as $R \to \infty$ (since $\frac{4}{5} < 1$).
\end{itemize}
By the Maximum Modulus Principle on $\Sigma_R$ followed by letting $R \to \infty$, we obtain $|h_\lambda(z)| \le C'$ on $\Sigma$, i.e., $|A(1/z)| \le C' e^{-\lambda(\Re(z^{4/5}) - R_0^{4/5})}$ for every $\lambda > 0$.
For real $z > R_0$, $\Re(z^{4/5}) - R_0^{4/5} = z^{4/5} - R_0^{4/5} > 0$, so letting $\lambda \to +\infty$ yields $A(1/z) = 0$ on $(R_0, \infty)$; by the identity theorem, $A \equiv 0$.
\end{proof}

\section{Uniform Cauchy \texorpdfstring{$q_1$}{q1}-Induction and Minimal-Degree Descent}
\label{sec:descent}

Now let $h_1, \dots, h_s$ be scalar mock modular forms on $\widetilde{\Gamma}_0$ (with $\widetilde{\gamma}_1^M, \widetilde{T}^L \in \widetilde{\Gamma}_0$) of weights $k_1, \dots, k_s \in \{1\} \cup (\frac{1}{2}+\Z)_{\le 3/2}$ and holomorphic shadows $g_1, \dots, g_s \in M_{2-k_i}(\widetilde{\Gamma}_0)$.
Suppose for contradiction that $h_1, \dots, h_s$ are differentially algebraically dependent over $\C$: there exists a nonzero constant-coefficient polynomial
\begin{equation}\label{eq:P-hyp}
  P\bigl((X_{i, j})_{1\le i\le s,\, 0\le j\le r}\bigr) \;\in\; \C\bigl[(X_{i,j})\bigr],
  \qquad D := \deg P \;\ge\; 1,
\end{equation}
such that $P\bigl((\thetaq^j h_i(\tau))\bigr) \equiv 0$ on $\Hh$.

For each $i$, write the Fourier expansion at $i\infty$ as $h_i(\tau) = \sum_{n \ge -N_0} a_{i, n} q^{n/L}$ (with a common pole bound $N_0 \in \Z_{\ge 0}$).
Along $\tau(u) = -\frac{1}{M} + \frac{iu}{M^2}$ ($u \in (0, 1)$), set $q_1 := e^{-2\pi/u}$, so that
\[
  \widetilde{h}_i(u) \;:=\; \left(\frac{iu}{M}\right)^{-k_i} h_i\!\left(\frac{1}{M} + \frac{i}{u}\right)
  \;=\; \left(\frac{iu}{M}\right)^{-k_i} \sum_{n = -N_0}^\infty b_{i, n}\, q_1^{n/L},
  \qquad b_{i, n} := a_{i, n}\, e^{2\pi i n/(ML)}.
\]
By Proposition~\ref{prop:y1-split} and~\eqref{eq:theta-pullback}, for each $1 \le i \le s$ and $0 \le j \le r$,
\begin{equation}\label{eq:X-decomp}
  \thetaq^j h_i(\tau(u)) \;=\; \gamma_{i, j} \Phi_i^{(j)}(u) + B_{i, j}(u),
\end{equation}
where $\Phi_i := \Phi_{[1,\infty), i}$ is the integral~\eqref{eq:Phi-def} for $g_i$, the constant
\[
  \gamma_{i, j} \;:=\; \left(-\frac{M^2}{2\pi}\right)^j \cdot \bigl(-2^{k_i - 1}(i/M)^{-k_i}\bigr) \;\in\; \C^\times
\]
is nonzero and independent of $u$, and
\[
  B_{i, j}(u) \;:=\; \left(-\frac{M^2}{2\pi}\right)^j \Bigl(\widetilde{h}_i^{(j)}(u) + F_{\mathrm{hol}, i}^{(j)}(u) + E_{\mathrm{elem}, i}^{(j)}(u)\Bigr).
\]

\begin{lemma}[Uniform Cauchy $q_1$-tail bound with arbitrary poles at $i\infty$]\label{lem:cauchy-q1}
Fix $u_0 \in (0, \frac{1}{2})$ and let $N_1 := D(2 + 2r + 1)$.
Expanding $u^{N_1} P\bigl((\gamma_{i,j} Z_{i,j} + B_{i,j}(u))\bigr)$ formally in powers of $q_1^{1/L}$ yields a series
\begin{equation}\label{eq:q1-expansion}
  u^{N_1} P\bigl((\gamma_{i,j} Z_{i,j} + B_{i,j}(u))\bigr)
  \;=\; \sum_{m = -D N_0}^\infty q_1^{m/L} \sum_{\epsilon \in \{0, 1\}} \sum_{a = 0}^D u^{\epsilon/2} (\log u)^a\, Q_{m, \epsilon, a}(u; Z),
\end{equation}
where every $Q_{m, \epsilon, a}(u; Z) \in \cO(\D_1)[Z]$ is a polynomial in $Z = (Z_{i,j})$ of total degree at most $D$ with holomorphic coefficients on $\D_1$.
Moreover, setting
\[
  C_m(u) \;:=\; \sum_{\epsilon \in \{0, 1\}} \sum_{a = 0}^D u^{\epsilon/2} (\log u)^a\, Q_{m, \epsilon, a}\bigl(u;\, (\Phi_i^{(j)}(u))\bigr),
\]
for every integer $r_0 \ge -D N_0$ there exists a constant $K_1(r_0) > 0$ (depending only on $r_0, P, h_i, u_0$, not on $u$) such that for all $u \in (0, u_0/2]$,
\begin{equation}\label{eq:q1-tail}
  \left|\sum_{m = r_0 + 1}^\infty C_m(u)\, q_1^{(m - r_0)/L}\right|
  \;\le\; K_1(r_0)\, e^{-\pi/(Lu)}.
\end{equation}
\end{lemma}

\begin{proof}
Since $h_i(\tau)$ is holomorphic on $\Hh$, the Laurent series $\sum_{n \ge -N_0} b_{i, n} w^n$ converges absolutely on $0 < |w| < 1$.
Set $\rho := e^{-2\pi/(Lu_0)} \in (0, 1)$ and $\rho_1 := \rho^{1/2} \in (\rho, 1)$.
By Cauchy's estimate on $|w| = \rho_1$, there exists $K_0 > 0$ such that $|b_{i, n}| \le K_0 \rho_1^{-n}$ for all $i$ and all $n \ge -N_0$.

Differentiating $(iu/M)^{-k_i} q_1^{n/L} = (iu/M)^{-k_i} e^{-2\pi n/(Lu)}$ up to $j \le r$ times with respect to $u$ multiplies $q_1^{n/L}$ by $u^{-k_i - 2j}$ times a polynomial in $(u, n)$ of degree at most $j$ in $n$ and at most $2j$ in $u$.
Recall $k_i \le \frac{3}{2}$, so $k_i + 2j \le \frac{3}{2} + 2r$.
Meanwhile $F_{\mathrm{hol}, i}^{(j)} \in \cO(\D_1)$, and by~\eqref{eq:Eelem-def}, $u^{j+1} E_{\mathrm{elem}, i}^{(j)}(u)$ lies in $\cO(\D_1) + (\log u)\,\cO(\D_1)$ (with $\log u$ occurring at most linearly when $k_i = 1$).
Hence multiplying each linear factor $\gamma_{i,j} Z_{i,j} + B_{i,j}(u)$ by $u^{2 + 2r + 1}$ clears all negative powers of $u$ uniformly in $m$, putting every coefficient $Q_{m, \epsilon, a}(u; Z)$ inside $\cO(\D_1)[Z]$ (with $u^{1/2}$ entering only via $(iu/M)^{-k_i}$ for $k_i \in \frac{1}{2}+\Z$, and $\log u$ occurring to power at most $D$).

Before substitution, work in $\cO(\D_1)[Z,\ell,v]/(v^2-u)$ with formal symbols $\ell,v$ for $\log u,u^{1/2}$. At each Fourier index take the unique remainder of degree at most one in $v$ and read off $Q_{m,\epsilon,a}$ as the coefficient of $v^\epsilon\ell^a$. This prescription requires no uniqueness after evaluation.

Now substitute $Z_{i, j} = \Phi_i^{(j)}(u)$, which is uniformly bounded on $(0, u_0]$.
For each factor $B_{i,j}(u) + \gamma_{i,j}\Phi_i^{(j)}(u)$, the $q_1^{n/L}$-coefficient ($n \ge -N_0$) multiplied by $u^{2r+3}$ is bounded on $(0, u_0]$ by $K_0' (|n| + 1)^r \rho_1^{-n} (1 + |\log u|)$ (for $n = 0$ incorporating $F_{\mathrm{hol}, i}^{(j)}, E_{\mathrm{elem}, i}^{(j)}, \Phi_i^{(j)}$).
For a product of $d\le D$ factors the shifted indices $n_j+N_0$ are nonnegative with sum $m+dN_0$. There are at most $(1+m+dN_0)^{d}$ such tuples when that sum is nonnegative. Each $1+|n_j|$ is at most $(1+N_0)(1+m+DN_0)$ and $\prod_j(1+|n_j|)^r\le (1+N_0)^{Dr}(1+m+DN_0)^{Dr}$. The geometric weights multiply to $\rho_1^{-m}$. Taking the $D$-fold Cauchy product in $q_1^{1/L}$ over monomials of degree at most $D$ in $P$ gives, for every $m \ge -D N_0$ and all $u \in (0, u_0]$,
\[
  |C_m(u)| \;\le\; K_2 (m + D N_0 + 1)^{D(r+1)} (1 + |\log u|)^D \rho_1^{-m}.
\]
For $u \in (0, u_0/2]$, we have $q_1^{1/L} = e^{-2\pi/(Lu)} \le \rho^2 = \rho_1^4$, so $q_1^{1/L}/\rho_1 \le \rho_1^3 < 1$ and $q_1^{1/L} = e^{-2\pi/(Lu)}$.
Consequently, for any fixed $r_0 \ge -D N_0$ and $u \in (0, u_0/2]$,
\begin{align*}
  \left|\sum_{m = r_0 + 1}^\infty C_m(u)\, q_1^{(m - r_0)/L}\right|
  &\;\le\; K_2 (1 + |\log u|)^D \rho_1^{-r_0} \sum_{t = 1}^\infty (r_0 + t + D N_0 + 1)^{D(r+1)} \left(\frac{q_1^{1/L}}{\rho_1}\right)^t \\
  &\;\le\; K_3(r_0) (1 + |\log u|)^D\, e^{-2\pi/(Lu)}
  \;\le\; K_1(r_0)\, e^{-\pi/(Lu)},
\end{align*}
where we absorbed $(1 + |\log u|)^D e^{-\pi/(Lu)}$ into a constant on $(0, u_0/2]$.
\end{proof}

\begin{proposition}[Scale separation and minimal-degree descent into {$\C\{x\}[Z]$}]\label{prop:descent}
Under the hypothesis~\eqref{eq:P-hyp}, let $\widehat{Y}(x) := \bigl(\partial_x^j \widehat{\Phi}_i(-x)\bigr)_{1\le i\le s,\, 0\le j\le r} \in \C[[x]]^{s(r+1)}$ be the formal power-series jet of $\Phi_i(-x)$.
Then there exists a nonzero polynomial $R(x; Z) \in \C\{x\}[(Z_{i,j})]$ of minimal total $Z$-degree $D_0 := \deg_Z(R) \ge 1$ (convergent on $|x| < \rho_0$ for some $\rho_0 \in (0, 1)$) such that
\begin{equation}\label{eq:R-formal}
  R\bigl(x;\, \widehat{Y}(x)\bigr) \;=\; 0 \qquad \text{in } \C[[x]].
\end{equation}
\end{proposition}

\begin{proof}
By~\eqref{eq:P-hyp},~\eqref{eq:X-decomp}, and~\eqref{eq:q1-expansion}, $\sum_{m = -D N_0}^\infty C_m(u) q_1^{m/L} = 0$ for all $u \in (0, u_0/2]$.
We show by finite induction on $m = -D N_0, -D N_0 + 1, \dots, 0$ that
\begin{equation}\label{eq:Q-kill}
  Q_{m, \epsilon, a}\bigl(u;\, (\Phi_i^{(j)}(u))\bigr) \;\equiv\; 0 \qquad \text{on } \D_1 \setminus (-1, 0]
\end{equation}
for every $\epsilon \in \{0, 1\}$ and every $0 \le a \le D$.
Assume~\eqref{eq:Q-kill} holds for all $m' < m$ (vacuously true for $m = -D N_0$).
Then $C_{m'}(u) \equiv 0$ for all $m' < m$, so dividing $\sum_{m' \ge m} C_{m'}(u) q_1^{m'/L} = 0$ by $q_1^{m/L}$ and applying Lemma~\ref{lem:cauchy-q1} with $r_0 = m$ yields
\begin{equation}\label{eq:Cm-exp}
  \left|\sum_{\epsilon \in \{0, 1\}} \sum_{a = 0}^D u^{\epsilon/2} (\log u)^a\, A_{m, \epsilon, a}(u)\right|
  \;=\; |C_m(u)| \;\le\; K_1(m)\, e^{-\pi/(Lu)} \qquad (u \in (0, u_0/2]),
\end{equation}
where $A_{m, \epsilon, a}(u) := Q_{m, \epsilon, a}\bigl(u;\, (\Phi_i^{(j)}(u))\bigr)$.
By Lemma~\ref{lem:gevrey}(a)--(b), each $A_{m, \epsilon, a}(u)$ is holomorphic on $\D_1 \setminus (-1, 0]$ and has uniform Gevrey-$1$ asymptotics $\widehat{A}_{m, \epsilon, a}(u) = \sum_{n=0}^\infty c_{m,\epsilon,a,n} u^n \in \C[[u]]$ on $\{0 < |u| \le u_0,\, |\arg u| \le \frac{3\pi}{4}\}$.

We claim $\widehat{A}_{m, \epsilon, a}(u) \equiv 0$ for all $\epsilon, a$.
Suppose to the contrary that not all $c_{m, \epsilon, a, n}$ vanish.
Let $\nu_0 := \min\{n + \epsilon/2 : c_{m, \epsilon, a, n} \neq 0\} \in \frac{1}{2}\Z_{\ge 0}$, which uniquely determines both $n_0 \in \Z_{\ge 0}$ and $\epsilon_0 \in \{0, 1\}$ with $\nu_0 = n_0 + \epsilon_0/2$.
Let $a_0 := \max\{a \in \{0, \dots, D\} : c_{m, \epsilon_0, a, n_0} \neq 0\}$.
Expanding each $A_{m, \epsilon, a}(u)$ to order $n_0 + 1$ as $u \to 0^+$, every term with $n + \epsilon/2 > \nu_0$ is $O(u^{\nu_0 + 1/2} |\log u|^D) = o(u^{\nu_0}|\log u|^{a_0})$, and every term with $n + \epsilon/2 = \nu_0$ and $a < a_0$ is $O(u^{\nu_0}|\log u|^{a_0 - 1}) = o(u^{\nu_0}|\log u|^{a_0})$.
Dividing~\eqref{eq:Cm-exp} by $u^{\nu_0}(\log u)^{a_0}$ and letting $u \to 0^+$ therefore yields $c_{m, \epsilon_0, a_0, n_0} = 0$, a contradiction.
Hence $\widehat{A}_{m, \epsilon, a}(u) \equiv 0$ for every $\epsilon, a$.
By the Watson uniqueness lemma (Lemma~\ref{lem:watson}), $A_{m, \epsilon, a}(u) \equiv 0$ on $\{0 < |u| \le u_0,\, |\arg u| \le \frac{3\pi}{4}\}$, hence identically on $\D_1 \setminus (-1, 0]$ by the identity theorem.
This completes the induction through $m = 0$.

Now examine the polynomial $Q_{0, 0, 0}(u; Z) \in \cO(\D_1)[Z]$.
Write $P(X) = P_D(X) + P_{< D}(X)$, where $P_D \in \C[X]$ is the nonzero homogeneous part of top total degree $D \ge 1$.
In~\eqref{eq:q1-expansion}, because $\gamma_{i, j} \in \C^\times$ is independent of $u, q_1, u^{1/2}, \log u$, expanding $u^{N_1} P(\gamma Z + B(u))$ shows that every monomial $Z^\alpha$ of total degree $|\alpha| = D$ receives a contribution \emph{solely} from $u^{N_1} P_D(\gamma Z)$, which carries $q_1^0 u^0 (\log u)^0$:
\[
  [Z^\alpha]\, Q_{0, 0, 0}(u; Z) \;=\; u^{N_1} ([X^\alpha] P_D)\, \gamma^\alpha \qquad (|\alpha| = D).
\]
Since $P_D \not\equiv 0$ and every $\gamma_{i,j} \neq 0$, it follows that $Q_{0, 0, 0}(u; Z) \in \cO(\D_1)[Z]$ is a nonzero polynomial of total $Z$-degree exactly $D \ge 1$.

Setting $\widetilde{R}(x; Z) := Q_{0, 0, 0}\bigl(-x;\, ((-1)^j Z_{i,j})\bigr) \in \cO(\D_1)[Z] \subset \C\{x\}[Z]$, we have $\widetilde{R} \not\equiv 0$ and, since $\partial_x^j(\Phi_i(-x)) = (-1)^j \Phi_i^{(j)}(-x)$,~\eqref{eq:Q-kill} at $(m, \epsilon, a) = (0, 0, 0)$ yields $\widetilde{R}(x; \widehat{Y}(x)) = 0$ in $\C[[x]]$.
Finally, among all nonzero polynomials in $\C\{x\}[Z]$ annihilating $\widehat{Y}(x)$, choose $R(x; Z)$ of minimal total degree $D_0 := \deg_Z(R)$.
Clearly $D_0 \ge 1$, for a degree-$0$ element $R_0(x) \in \C\{x\}$ satisfying $R_0(x) = 0$ in $\C[[x]]$ must vanish identically.
\end{proof}

\section{Rotated-Ray Asymptotics, Hankel Jump, and Translation-Invariance Induction}
\label{sec:hankel}

Let $R(x; Z) \in \C\{x\}[(Z_{i,j})]$ be the minimal-degree nonzero annihilator of $\widehat{Y}(x)$ constructed in Proposition~\ref{prop:descent}, with coefficient power series converging on $|x| < \rho_0$ ($\rho_0 \in (0, 1)$).
Set $x_0 := \min(\rho_0/2,\, 1/4) \in (0, 1/4]$.

\subsection{Rotated-Ray Continuation and Uniform Asymptotics on Both Sides of the Cut}

Define the two rotated rays in the right half-plane starting at $y = 1$ and the two open analytic-continuation sectors inside $\D_{\rho_0}$:
\[
  \gamma_\mp \;:=\; \bigl\{\, y = 1 + r e^{\mp i\pi/4} \;:\; r \ge 0 \,\bigr\},
\]
\[
  U_+ \;:=\; \bigl\{\, u \in \C \;:\; 0 < |u| < x_0,\; -\tfrac{\pi}{8} < \arg u < \tfrac{9\pi}{8} \,\bigr\},
  \qquad
  U_- \;:=\; \bigl\{\, u \in \C \;:\; 0 < |u| < x_0,\; -\tfrac{9\pi}{8} < \arg u < \tfrac{\pi}{8} \,\bigr\}.
\]
Note that $U_+$ and $U_-$ are connected open subsets of $\D_{\rho_0}$ (since $x_0 \le \rho_0/2 < \rho_0$), each containing the positive segment $(0, x_0)$ and the negative segment $(-x_0, 0)$ in its interior (where $u = -x \in U_+$ has $\arg u = +\pi$ and $u = -x \in U_-$ has $\arg u = -\pi$).

\begin{lemma}[Simultaneous lateral annihilation and identical Gevrey-$1$ asymptotics]\label{lem:rotated}
For each $1 \le i \le s$, define the lateral rotated-ray integrals
\begin{equation}\label{eq:Phi-pm}
  \Phi_{i, +}(u) \;:=\; \int_{\gamma_-} \frac{b_i(y)}{(1 + uy)^{k_i}}\,dy \quad (u \in U_+),
  \qquad
  \Phi_{i, -}(u) \;:=\; \int_{\gamma_+} \frac{b_i(y)}{(1 + uy)^{k_i}}\,dy \quad (u \in U_-),
\end{equation}
using the principal branch of $(1 + uy)^{-k_i}$, and for $x \in (0, x_0)$ set $Y_\pm(x) := \bigl(\partial_x^j \Phi_{i, \pm}(-x)\bigr)_{1\le i\le s,\, 0\le j\le r}$.
Then:
\begin{enumerate}[(a)]
  \item $1 + uy \in \C \setminus (-\infty, 0]$ for all $(u, y) \in U_+ \times \gamma_-$ and all $(u, y) \in U_- \times \gamma_+$. Consequently $\Phi_{i, \pm}$ is holomorphic on $U_\pm$, agrees identically with $\Phi_i$ on the open overlap $\{0 < |u| < x_0,\, |\arg u| < \frac{\pi}{8}\}$, and realizes the exact analytic continuation of $\Phi_i$ to the upper (resp.\ lower) lip $u = -x \pm i0$ of the negative real axis;
  \item the same minimal polynomial $R(x; Z) \in \C\{x\}[Z]$ annihilates both lateral jets simultaneously:
  \[
    R\bigl(x;\, Y_+(x)\bigr) \;=\; 0 \qquad \text{and} \qquad R\bigl(x;\, Y_-(x)\bigr) \;=\; 0 \qquad \text{for all } x \in (0, x_0);
  \]
  \item for all $t \in [0, 1]$, $x \in (0, \frac{1}{2}]$, and $y = 1 + r e^{\mp i\pi/4} \in \gamma_\mp$ ($r \ge 0$),
  \begin{equation}\label{eq:rotated-bound}
    |1 - txy| \;\ge\; \frac{1 - tx}{\sqrt{2}} \;\ge\; \frac{1}{2\sqrt{2}};
  \end{equation}
  \item both lateral jets $Y_+(x)$ and $Y_-(x)$ admit uniform Gevrey-$1$ (in particular, Poincar\'e) asymptotic expansions as $x \to 0^+$ equal to the same formal jet $\widehat{Y}(x) = (\partial_x^j \widehat{\Phi}_i(-x)) \in \C[[x]]^{s(r+1)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $u = |u| e^{i\theta} \in U_+$ ($0 < |u| < x_0 \le \frac{1}{4}$, $-\frac{\pi}{8} < \theta < \frac{9\pi}{8}$) and $y = 1 + r e^{-i\pi/4} \in \gamma_-$ ($r \ge 0$).
We verify $1 + uy \notin (-\infty, 0]$ directly:
\begin{itemize}
  \item if $r \le 1$: $|uy| \le |u|(1 + r) \le \frac{1}{2}$, so $\Re(1+uy) \ge \frac{1}{2} > 0$;
  \item if $\theta \in (-\frac{\pi}{8}, \frac{\pi}{4}]$ and $r > 1$: $\cos\theta > 0$ and $\cos(\theta - \frac{\pi}{4}) > \cos(-\frac{3\pi}{8}) > 0$, so $\Re(1+uy) > 1$;
  \item if $\theta \in (\frac{\pi}{4}, \pi]$ and $r > 1$: $\sin\theta \ge 0$ and $\sin(\theta - \frac{\pi}{4}) > 0$, so $\Im(1+uy) = |u|\sin\theta + |u|r\sin(\theta - \frac{\pi}{4}) > 0$;
  \item if $\theta = \pi + \delta$ with $\delta \in (0, \frac{\pi}{8})$ and $r > 1$: $\sin(\theta - \frac{\pi}{4}) = \sin(\frac{3\pi}{4} + \delta) = \cos(\frac{\pi}{4} + \delta) > \cos(\frac{3\pi}{8}) = \sin(\frac{\pi}{8}) > \sin\delta$, so $\Im(1+uy) = |u|\bigl(-\sin\delta + r\sin(\frac{3\pi}{4}+\delta)\bigr) > |u|(r - 1)\sin(\frac{\pi}{8}) > 0$.
\end{itemize}
Thus $1 + uy \in \C \setminus (-\infty, 0]$ throughout $U_+ \times \gamma_-$, and $|1 + uy|$ is bounded below on every compact subset of $U_+$ uniformly in $r \ge 0$.
Since $b_i(y) = O(e^{-2\pi\Re(y)/L}) = O(e^{-\sqrt{2}\pi r/L})$, differentiation under the integral sign shows that $\Phi_{i, +}$ is holomorphic on $U_+$.
On the open overlap $\{0 < |u| < x_0,\, |\arg u| < \frac{\pi}{8}\}$, Cauchy's theorem rotates $[1, \infty)$ to $\gamma_-$ without crossing any singularity, giving $\Phi_{i, +}(u) = \Phi_i(u)$.
In particular, evaluating at $u = -x \in U_+$ ($x \in (0, x_0)$) gives $\Phi_{i, +}(-x) = \lim_{\varepsilon \downarrow 0} \Phi_i(-x + i\varepsilon)$, with $\Im(1 - xy) = xr/\sqrt{2} > 0$ for $r > 0$.
Complex conjugation of the same argument establishes the corresponding statement for $\Phi_{i, -}$ on $U_- \times \gamma_+$, with $\Im(1 - xy) = -xr/\sqrt{2} < 0$ for $r > 0$.

(b) Because the coefficients of $R(x; Z) \in \C\{x\}[Z]$ converge on $|x| < \rho_0$ and $U_\pm \subset \D_{\rho_0}$, the two compositions
\[
  F_+(u) \;:=\; R\Bigl(-u;\, \bigl((-1)^j \Phi_{i, +}^{(j)}(u)\bigr)\Bigr) \quad (u \in U_+),
  \qquad
  F_-(u) \;:=\; R\Bigl(-u;\, \bigl((-1)^j \Phi_{i, -}^{(j)}(u)\bigr)\Bigr) \quad (u \in U_-)
\]
are holomorphic on the connected open domains $U_+$ and $U_-$, respectively.
Meanwhile, $F(u) := R\bigl(-u;\, ((-1)^j \Phi_i^{(j)}(u))\bigr)$ is holomorphic on $\{0 < |u| < \rho_0,\, |\arg u| < \pi\}$, and by Lemma~\ref{lem:gevrey}(a)--(b) satisfies uniform Gevrey-$1$ asymptotics on $\{0 < |u| \le \rho_0/2,\, |\arg u| \le \frac{3\pi}{4}\}$ with formal power series $\widehat{F}(u) = R(-u; \widehat{Y}(-u)) = 0$ by~\eqref{eq:R-formal}.
By the Watson uniqueness lemma (Lemma~\ref{lem:watson}), $F(u) \equiv 0$ identically on $\{0 < |u| < \rho_0,\, |\arg u| < \pi\}$.
By~(a), $F_+(u) = F(u) = 0$ on the nonempty open set $\{0 < |u| < x_0,\, 0 < \arg u < \frac{\pi}{8}\} \subset U_+$, and $F_-(u) = F(u) = 0$ on $\{0 < |u| < x_0,\, -\frac{\pi}{8} < \arg u < 0\} \subset U_-$.
By the identity theorem on the connected open domains $U_+$ and $U_-$, both $F_+ \equiv 0$ on $U_+$ and $F_- \equiv 0$ on $U_-$.
Evaluating at the interior points $u = -x \in U_+ \cap U_-$ ($x \in (0, x_0)$), where $(-1)^j \Phi_{i, \pm}^{(j)}(-x) = \partial_x^j \Phi_{i, \pm}(-x)$, yields $R(x; Y_+(x)) = 0$ and $R(x; Y_-(x)) = 0$ identically on $(0, x_0)$.

(c) Write $A := 1 - tx \in [\frac{1}{2}, 1]$ and $s := \frac{txr}{\sqrt{2}} \ge 0$. Then
\[
  |1 - tx(1 + r e^{\mp i\pi/4})|^2 \;=\; (A - s)^2 + s^2 \;=\; 2\Bigl(s - \frac{A}{2}\Bigr)^2 + \frac{A^2}{2} \;\ge\; \frac{A^2}{2} \;\ge\; \frac{1}{8},
\]
and taking square roots gives~\eqref{eq:rotated-bound}.

(d) Recall that $F_{\mathrm{hol}, i}$ and $E_{\mathrm{elem}, i}$ were eliminated in Proposition~\ref{prop:descent} before forming $R$, so $Y_\pm(x)$ depends solely on the lateral Eichler tail integrals~\eqref{eq:Phi-pm}.
Differentiating~\eqref{eq:Phi-pm} $j$ times in $x$ along $u = -x \in U_\pm$ yields
\[
  \partial_x^j \Phi_{i, \pm}(-x) \;=\; (k_i)_j \int_{\gamma_\mp} \frac{y^j b_i(y)}{(1 - xy)^{k_i + j}}\,dy.
\]
For any integer $N \ge N_* := \max(1, \lceil -k_i - j \rceil)$, Taylor's integral remainder at $w = -xy$ gives
\[
  (1 - xy)^{-k_i - j} \;=\; \sum_{n=0}^{N-1} \binom{-k_i - j}{n} (-xy)^n
  + N\binom{-k_i - j}{N}(-xy)^N \int_0^1 (1-t)^{N-1}(1 - txy)^{-k_i - j - N}\,dt.
\]
By Cauchy's theorem on the sector between $[1, \infty)$ and $\gamma_\mp$ (where $|y|^m |b_i(y)| = O(|y|^m e^{-2\pi\Re(y)/L})$ decays exponentially on arcs $|y-1| = R \to \infty$), every moment satisfies $\int_{\gamma_\mp} y^m b_i(y)\,dy = \int_1^\infty y^m b_i(y)\,dy = \mu_m$.
By~\eqref{eq:rotated-bound}, $|(1 - txy)^{-k_i - j - N}| \le (2\sqrt{2})^{k_i + j + N}$ uniformly for $t \in [0, 1]$, $x \in (0, x_0)$, and $y \in \gamma_\mp$, while $\int_{\gamma_\mp} |y|^{N+j}|b_i(y)|\,|dy| \le C_2 B_2^N N!$.
Hence the $N$-th remainder is bounded uniformly by $C_3 B_3^N N! x^N$ on $(0, x_0)$ (for all $N \ge 0$ upon adjusting constants for $N < N_*$).
Thus both $Y_+(x)$ and $Y_-(x)$ satisfy uniform Gevrey-$1$ asymptotics with the same formal jet $\widehat{Y}(x) = (\partial_x^j \widehat{\Phi}_i(-x)) \in \C[[x]]^{s(r+1)}$ as $x \to 0^+$.
\end{proof}

\subsection{Exact Hankel Keyhole Jump}

\begin{lemma}[Exact Hankel keyhole jump]\label{lem:hankel}
For every $1 \le i \le s$ and every $x \in (0, x_0)$,
\begin{equation}\label{eq:hankel-jump}
  \Phi_{i, +}(-x) - \Phi_{i, -}(-x)
  \;=\; -\frac{2\pi i}{\Gamma(k_i)}\, x^{-k_i} \sum_{\lambda \in \frac{1}{L}\Z_{>0}}
  \overline{c_{g_i}(\lambda)}\, e^{-2\pi i\lambda/M}\, (2\pi\lambda)^{k_i - 1}\, e^{-2\pi\lambda/x}.
\end{equation}
Moreover, the right-hand side may be differentiated term by term arbitrarily many times with respect to $x \in (0, x_0)$.
\end{lemma}

\begin{proof}
Since $0 < x < x_0 \le \frac{1}{2}$, the branch point $1/x$ satisfies $1/x > 2 > 1$.
By~\eqref{eq:Phi-pm},
\[
  \Phi_{i, +}(-x) - \Phi_{i, -}(-x) \;=\; \int_{\gamma_- - \gamma_+} \frac{b_i(y)}{(1 - xy)^{k_i}}\,dy.
\]
The integrand is holomorphic on $\{\Re y > 0\} \setminus [1/x, \infty)$ and decays exponentially as $|y| \to \infty$ in $|\arg(y-1)| \le \frac{\pi}{4}$.
By Cauchy's theorem, the path $-\gamma_+ + \gamma_-$ (which arrives from $+\infty e^{+i\pi/4}$ above the real axis, passes through $y = 1$, and exits to $+\infty e^{-i\pi/4}$ below the real axis) deforms without crossing any singularity to a Hankel keyhole contour $\cH_{1/x}$ arriving from $+\infty$ along the upper lip of $[1/x, \infty)$, encircling $1/x$ counterclockwise at radius $\frac{1}{2x}$ (hence staying inside $\{\Re y \ge \frac{1}{2x} > 1\}$), and exiting to $+\infty$ along the lower lip of $[1/x, \infty)$.
Along the upper lip ($y = t + i0$, $t > 1/x$), $\arg(1 - xy) = -\pi$; along the lower lip ($y = t - i0$, $t > 1/x$), $\arg(1 - xy) = +\pi$.

On $\cH_{1/x}$, $\Re y \ge \frac{1}{2x}$, so $\sum_{\lambda > 0} |c_{g_i}(\lambda)| \int_{\cH_{1/x}} |1-xy|^{-k_i} e^{-2\pi\lambda\Re y}\,|dy| < \infty$; Fubini's theorem therefore permits term-by-term integration of $b_i(y) = \sum_{\lambda > 0} \overline{c_{g_i}(\lambda)} e^{-2\pi i\lambda/M} e^{-2\pi\lambda y}$.
For each $\lambda > 0$, substituting $y = \frac{1}{x} + \frac{s}{2\pi\lambda}$ ($1 - xy = -\frac{xs}{2\pi\lambda}$) gives
\[
  \int_{\cH_{1/x}} \frac{e^{-2\pi\lambda y}}{(1 - xy)^{k_i}}\,dy
  \;=\; x^{-k_i} (2\pi\lambda)^{k_i - 1} e^{-2\pi\lambda/x} \int_{\cH_0} (-s)^{-k_i} e^{-s}\,ds,
\]
where $\cH_0$ arrives from $+\infty$ above $\R_{\ge 0}$ ($\arg(-s) = -\pi$), encircles $0$ counterclockwise at radius $\pi\lambda/x$, and exits to $+\infty$ below $\R_{\ge 0}$ ($\arg(-s) = +\pi$).
By Cauchy's theorem, $\int_{\cH_0} (-s)^{-k} e^{-s}\,ds$ is independent of the circle radius and defines an entire function of $k \in \C$.
For $\Re k < 1$, shrinking the circle radius to $0$ yields
\[
  \int_{\cH_0} (-s)^{-k} e^{-s}\,ds
  \;=\; \bigl(e^{-i\pi k} - e^{i\pi k}\bigr)\int_0^\infty s^{-k} e^{-s}\,ds
  \;=\; -2i\sin(\pi k)\,\Gamma(1-k) \;=\; -\frac{2\pi i}{\Gamma(k)}
\]
by Euler's reflection formula.
By analytic continuation in $k$, this identity holds for all $k \in \C$ (including $k_i = 1$ and $k_i = \frac{3}{2}$), proving~\eqref{eq:hankel-jump}.
Term-by-term differentiation in $x$ is justified by uniform absolute convergence of the $x$-derivatives on compact subsets of $(0, x_0)$.
\end{proof}

\subsection{Collision-Free Translation-Invariance Induction and \texorpdfstring{$x^{1/2}$}{x\^{}\{1/2\}}-Parity Decoupling}

For any $k \in \C$, $0 \le j \le r$, and $\omega \in \C$, define the polynomial $P_j^{(k)}(x; \omega) \in \C[x, \omega]$ by
\begin{equation}\label{eq:Pj-def}
  P_j^{(k)}(x; \omega) \;:=\; x^{k + 2r} e^{\omega/x} \partial_x^j\!\bigl(x^{-k} e^{-\omega/x}\bigr).
\end{equation}
An immediate induction on $j$ shows that $P_0^{(k)}(x; \omega) = x^{2r}$ and
\begin{equation}\label{eq:Pj-lead}
  P_j^{(k)}(x; \omega) \;=\; x^{2r - 2j} \omega^j + \sum_{\ell = 0}^{j - 1} c_{j, \ell}(k)\, x^{2r - j - \ell} \omega^\ell \;\in\; \C[x, \omega],
\end{equation}
so its minimal $x$-power is $x^{2r - 2j}$ with exact coefficient $\omega^j$, and its highest $\omega$-power is $\omega^j$ with exact coefficient $x^{2r - 2j}$.

Let $\lambda_n := n/L$ and $\omega_n := 2\pi n/L$ for $n \in \Z_{\ge 1}$.
Differentiating~\eqref{eq:hankel-jump} $j$ times with respect to $x$ gives
\begin{equation}\label{eq:Y-diff}
  Y_+(x) - Y_-(x) \;=\; \sum_{n=1}^\infty e^{-\omega_n/x}\,\mathbf{v}_n(x),
\end{equation}
where the $(i, j)$-component of $\mathbf{v}_n(x) \in \C^{s(r+1)}$ is
\begin{equation}\label{eq:vn-def}
  v_{n;\, i, j}(x) \;=\; -\frac{2\pi i}{\Gamma(k_i)}\,\overline{c_{g_i}(\lambda_n)}\, e^{-2\pi i\lambda_n/M}\, \omega_n^{k_i - 1}\, x^{-k_i - 2r}\, P_j^{(k_i)}(x; \omega_n).
\end{equation}
Partition the index set $\{1, \dots, s\}$ by weight parity into $I_{\mathrm{int}} := \{i : k_i = 1\}$ and $I_{\mathrm{half}} := \{i : k_i \in \frac{1}{2}+\Z\}$.
Fix an integer $K_0 \ge 3$ (so $K_0 - k_i \ge \frac{3}{2}$ for all $i$).
Multiplying~\eqref{eq:vn-def} by $x^{K_0 + 2r}$ gives the exact parity decomposition
\begin{equation}\label{eq:W-parity}
  x^{K_0 + 2r}\,\mathbf{v}_n(x) \;=\; \mathbf{W}_n^{\mathrm{int}}(x) + x^{1/2}\,\mathbf{W}_n^{\mathrm{half}}(x),
\end{equation}
where $\mathbf{W}_n^{\mathrm{int}}(x), \mathbf{W}_n^{\mathrm{half}}(x) \in \C[x]^{s(r+1)}$ are polynomial vectors supported on $I_{\mathrm{int}} \times \{0, \dots, r\}$ and $I_{\mathrm{half}} \times \{0, \dots, r\}$, respectively, with entries
\begin{equation}\label{eq:W-entries}
  W_{n;\, i, j}^I(x) \;=\; -\frac{2\pi i}{\Gamma(k_i)}\,\overline{c_{g_i}(\lambda_n)}\, e^{-2\pi i\lambda_n/M}\, \omega_n^{k_i - 1}\, x^{K_0 - k_i - \sigma_I}\, P_j^{(k_i)}(x; \omega_n),
\end{equation}
where $\sigma_{\mathrm{int}} := 0$ and $\sigma_{\mathrm{half}} := \frac{1}{2}$ (note $K_0 - k_i - \sigma_I \in \Z_{\ge 1}$ in both cases.).

\begin{proposition}[Translation-invariance minimality induction]\label{prop:trans-inv}
For every integer $n \ge 1$, both directional derivatives of $R$ vanish identically in $\C\{x\}[Z]$:
\begin{equation}\label{eq:W-grad-zero}
  \mathbf{W}_n^{\mathrm{int}}(x) \cdot \nabla_Z R(x; Z) \;\equiv\; 0
  \qquad \text{and} \qquad
  \mathbf{W}_n^{\mathrm{half}}(x) \cdot \nabla_Z R(x; Z) \;\equiv\; 0.
\end{equation}
\end{proposition}

\begin{proof}
We induct on $n \ge 1$.
Assume~\eqref{eq:W-grad-zero} holds for all $1 \le \ell < n$ (vacuously for $n = 1$).
For any fixed $x \in (0, x_0)$ and every $1 \le \ell < n$, the vector $\mathbf{v}_\ell(x) = x^{-K_0 - 2r}(\mathbf{W}_\ell^{\mathrm{int}}(x) + x^{1/2}\mathbf{W}_\ell^{\mathrm{half}}(x))$ satisfies $\mathbf{v}_\ell(x) \cdot \nabla_Z R(x; Z) \equiv 0$ identically as a polynomial in $Z \in \C^{s(r+1)}$.
Hence for every $Z \in \C^{s(r+1)}$ and $t \in \C$,
\[
  \frac{d}{dt}\, R\bigl(x;\, Z + t\mathbf{v}_\ell(x)\bigr) \;=\; \bigl(\mathbf{v}_\ell(x) \cdot \nabla_Z R\bigr)\bigl(x;\, Z + t\mathbf{v}_\ell(x)\bigr) \;=\; 0,
\]
so $R(x; Z + t\mathbf{v}_\ell(x)) = R(x; Z)$.
Applying this sequentially for $\ell = 1, \dots, n - 1$ with $t = -e^{-\omega_\ell/x}$ removes all earlier modes $\ell < n$ from $Y_+(x)$ \emph{exactly}:
\begin{equation}\label{eq:R-shifted}
  R\bigl(x;\, Y_-(x) + \boldsymbol{\delta}_n(x)\bigr) \;=\; R\bigl(x;\, Y_+(x)\bigr) \;=\; 0 \qquad \forall\, x \in (0, x_0),
\end{equation}
where $\boldsymbol{\delta}_n(x) := \sum_{m = n}^\infty e^{-\omega_m/x}\,\mathbf{v}_m(x)$.

We now bound the tail $\boldsymbol{\delta}_{n+1}(x)$ and quadratic remainder $\|\boldsymbol{\delta}_n(x)\|^2$ as $x \to 0^+$.
Because $g_i$ is holomorphic on $\Hh$, absolute convergence at $\tau = i/(2\pi)$ gives $|c_{g_i}(\lambda_m)| \le C_0 e^{\lambda_m}$.
Using~\eqref{eq:Pj-lead} and~\eqref{eq:vn-def}, there exist $C_1, A > 0$ (independent of $m, x$) such that $\|\mathbf{v}_m(x)\| \le C_1 x^{-K_0 - 2r} m^A e^{m/L}$ for all $m \ge 1$ and $x \in (0, x_0)$.
For $0 < x \le x_n := \min\bigl(x_0/2,\, \frac{1}{2(n+1)}\bigr) < x_0$ and every $m \ge n + 1$, we have $\frac{m}{L} \le \frac{(n+1)(m-n)}{L} \le \frac{m-n}{2Lx}$, hence
\[
  \frac{2\pi m}{Lx} - \frac{m}{L} \;=\; \frac{2\pi n}{Lx} + \frac{2\pi(m-n)}{Lx} - \frac{m}{L} \;\ge\; \frac{2\pi n}{Lx} + \frac{\pi(m-n)}{Lx}.
\]
Summing over $m \ge n + 1$ yields $\|\boldsymbol{\delta}_{n+1}(x)\| \le C_n x^{-K_0 - 2r} e^{-(\omega_n + \pi/L)/x}$ on $(0, x_n]$.
Likewise $\|\boldsymbol{\delta}_n(x)\| \le C_n' x^{-K_0 - 2r} e^{-\omega_n/x}$, so $\|\boldsymbol{\delta}_n(x)\|^2 \le (C_n')^2 x^{-2K_0 - 4r} e^{-2\omega_n/x}$.
Since $2\omega_n = \frac{4\pi n}{L} \ge \omega_n + \frac{2\pi}{L} > \omega_n + \frac{\pi}{L}$, Taylor-expanding the polynomial $Z \mapsto R(x; Z)$ around the bounded jet $Y_-(x)$ (as $x \to 0^+$) in~\eqref{eq:R-shifted} and using $R(x; Y_-(x)) = 0$ (Lemma~\ref{lem:rotated}(b)) gives
\[
  0 \;=\; e^{-\omega_n/x}\,\mathbf{v}_n(x) \cdot \nabla_Z R\bigl(x;\, Y_-(x)\bigr) + O\bigl(x^{-2K_0 - 4r} e^{-(\omega_n + \pi/L)/x}\bigr).
\]
Multiplying by $x^{K_0 + 2r} e^{+\omega_n/x}$ and using~\eqref{eq:W-parity} produces
\begin{equation}\label{eq:parity-asym}
  F_n^{\mathrm{int}}\bigl(x;\, Y_-(x)\bigr) + x^{1/2} F_n^{\mathrm{half}}\bigl(x;\, Y_-(x)\bigr)
  \;=\; O\bigl(x^{-K_0 - 2r} e^{-\pi/(Lx)}\bigr) \;=\; o(x^N) \qquad \forall\, N \ge 0,
\end{equation}
where $F_n^I(x; Z) := \mathbf{W}_n^I(x) \cdot \nabla_Z R(x; Z) \in \C\{x\}[Z]$ ($I \in \{\mathrm{int}, \mathrm{half}\}$).

By Lemma~\ref{lem:rotated}(d), $Y_-(x) \sim \widehat{Y}(x) \in \C[[x]]^{s(r+1)}$ as $x \to 0^+$, so both $F_n^{\mathrm{int}}(x; Y_-(x))$ and $F_n^{\mathrm{half}}(x; Y_-(x))$ admit asymptotic power series in integer powers of $x$, namely $F_n^{\mathrm{int}}(x; \widehat{Y}(x))$ and $F_n^{\mathrm{half}}(x; \widehat{Y}(x))$ in $\C[[x]]$.
Since $\{x^m\}$ and $\{x^{m + 1/2}\}$ have strictly distinct asymptotic orders as $x \to 0^+$,~\eqref{eq:parity-asym} forces both $F_n^{\mathrm{int}}(x; \widehat{Y}(x)) = 0$ and $F_n^{\mathrm{half}}(x; \widehat{Y}(x)) = 0$ in $\C[[x]]$.
Because $\deg_Z(F_n^I) \le D_0 - 1 < \deg_Z(R)$, the minimality of $R$ forces $F_n^{\mathrm{int}}(x; Z) \equiv 0$ and $F_n^{\mathrm{half}}(x; Z) \equiv 0$ identically in $\C\{x\}[Z]$, completing the induction.
\end{proof}

\subsection{The scalar determinant}

Before turning to the joint multi-form theorem in Section~\ref{sec:joint}, we record how the scalar case $s = 1$ of Theorem~\ref{thm:main}(A) follows via an exact determinant identity.

\begin{lemma}[Exact Stokes--Vandermonde determinant]\label{lem:vandermonde}
For every $k \in \C$, every $r \ge 0$, and arbitrary $\omega_1, \dots, \omega_{r+1} \in \C$, the $(r+1) \times (r+1)$ matrix of polynomials~\eqref{eq:Pj-def} satisfies the exact identity
\begin{equation}\label{eq:stokes-vand}
  \det\!\Bigl(P_j^{(k)}(x; \omega_m)\Bigr)_{1 \le m \le r+1,\; 0 \le j \le r}
  \;=\; x^{r(r+1)} \prod_{1 \le a < b \le r+1} (\omega_b - \omega_a).
\end{equation}
\end{lemma}

\begin{proof}
By~\eqref{eq:Pj-lead}, for each $0 \le j \le r$, $P_j^{(k)}(x; \omega) = x^{2r - 2j}\omega^j + \sum_{\ell=0}^{j-1} c_{j,\ell}(k) x^{2r - j - \ell}\omega^\ell$.
Hence the matrix $M := \bigl(P_j^{(k)}(x; \omega_m)\bigr)$ factors as $M = V(\omega_1, \dots, \omega_{r+1})\cdot U(x)$, where $V_{m, \ell} = \omega_m^\ell$ is the classical Vandermonde matrix and $U(x)$ is upper triangular with diagonal entries $U_{j, j}(x) = x^{2r - 2j}$ ($0 \le j \le r$).
Therefore
\[
  \det M \;=\; \det V \cdot \det U(x) \;=\; \left(\prod_{1 \le a < b \le r+1} (\omega_b - \omega_a)\right) \prod_{j=0}^r x^{2r - 2j} \;=\; x^{r(r+1)} \prod_{1 \le a < b \le r+1} (\omega_b - \omega_a),
\]
using $\sum_{j=0}^r (2r - 2j) = r(r+1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(A)]
By Lemma~\ref{lem:metaplectic}(b), pass to $\widetilde{\Gamma}_0 = \ker\rho$ so each component $h_j$ is scalar with trivial multiplier.
The ADE direction (i) and $\dtrdeg_{\C}\FADE = 0$ are proved in Proposition~\ref{prop:ade}.
For the differentially transcendental direction (ii), suppose $k \in \{1\} \cup (\frac{1}{2}+\Z)_{\le 3/2}$ and $g_j \not\equiv 0$, yet $h_j$ is differentially algebraic over $\FADE$.
By Lemma~\ref{lem:transfer}, $h_j$ is differentially algebraic over $\C$, so Propositions~\ref{prop:descent} and~\ref{prop:trans-inv} (with $s = 1$) produce a nonzero $R(x; Z_0, \dots, Z_r) \in \C\{x\}[Z_0, \dots, Z_r]$ with $\deg_Z(R) \ge 1$ such that for every $n \ge 1$,
\[
  -\frac{2\pi i}{\Gamma(k)}\,\overline{c_{g_j}(\lambda_n)}\, e^{-2\pi i\lambda_n/M}\, \omega_n^{k-1} x^{K_0 - k - \sigma} \sum_{\nu=0}^r P_\nu^{(k)}(x; \omega_n)\,\frac{\partial R}{\partial Z_\nu}(x; Z) \;\equiv\; 0.
\]
Since $g_j \in M_{2-k}(\widetilde{\Gamma}_0)$ is a nonzero modular form of strictly positive weight $2 - k > 0$, it has infinitely many nonzero Fourier coefficients: indeed, a nonzero finite sum $g_j(\tau) = \sum_{m=0}^N c_m q^{m/L}$ is entire in $\tau$ with finite vanishing order $d \ge 0$ at $-1/M$, so evaluating $g_j(\gamma_1^M\tau) = (M\tau+1)^{2-k} g_j(\tau)$ along $\tau = -\frac{1}{M} + iy$ ($y \downarrow 0$) yields $c_0 + O(e^{-2\pi/(LM^2 y)}) \asymp y^{2-k+d}$ ($2 - k + d > 0$), forcing $c_0 = 0$ and then $y^{2-k+d} = O(e^{-2\pi/(LM^2 y)})$, a contradiction.
Since $1/\Gamma(k) \neq 0$ for all $k \in \{1\} \cup (\frac{1}{2}+\Z)_{\le 3/2}$, choosing $r + 1$ distinct frequencies $\omega_{n_1} < \dots < \omega_{n_{r+1}}$ with $c_{g_j}(\lambda_{n_m}) \neq 0$ yields the homogeneous linear system
\[
  \sum_{\nu=0}^r P_\nu^{(k)}(x; \omega_{n_m})\,\frac{\partial R}{\partial Z_\nu}(x; Z) \;\equiv\; 0 \qquad (1 \le m \le r+1).
\]
By Lemma~\ref{lem:vandermonde}, the coefficient matrix has nonzero determinant $x^{r(r+1)}\prod_{a<b}(\omega_{n_b} - \omega_{n_a}) \not\equiv 0$, forcing $\frac{\partial R}{\partial Z_\nu}(x; Z) \equiv 0$ for all $0 \le \nu \le r$, contradicting $\deg_Z(R) \ge 1$.
Finally, if $\rho$ is irreducible and $G \not\equiv 0$, then the subspace $V_0 := \Span_{\C}\{G(\tau) : \tau \in \Hh\} \subset \C^d$ is a nonzero $\bar\rho(\widetilde{\Gamma})$-invariant subspace (since $G(\gamma\tau) = \phi(\tau)^{2(2-k)}\bar\rho(\widetilde{\gamma})G(\tau)$).
Because $\rho$ is irreducible, $\bar\rho$ is also irreducible, so $V_0 = \C^d$; hence no coordinate functional can vanish identically on $V_0$, i.e., $g_j \not\equiv 0$ for every $1 \le j \le d$.
\end{proof}

\begin{remark}[A shorter scalar reduction over $\operatorname{Frac}\C\{u\}$]\label{rem:short-scalar}
For a \emph{single} scalar mock modular form $h$, Proposition~\ref{prop:descent} can be bypassed  once the single-cusp identity~\eqref{eq:y1-split} is established.
Put $K := \operatorname{Frac}\C\{u\}$.
If $h$ is differentially algebraic over $\FADE$, hence over $\C(q)$ by Lemma~\ref{lem:transfer}, then its pullbacks $u \mapsto h(-\frac{1}{M} + \frac{iu}{M^2})$ and $u \mapsto h(\frac{1}{M} + \frac{i}{u})$ along $\tau(u)$ and $\gamma\tau(u)$ are both differentially algebraic over $\C(u) \subset K$ on the positive real ray: in each case $q = e^{2\pi i\tau(u)}$ is nonconstant and differentially algebraic over $\C(u)$, and pulling back an annihilator by the chain rule yields a triangular jet substitution with nonzero diagonal away from $0$ (requiring no meromorphicity at the cusp).
Taking their weight-corrected difference in~\eqref{eq:y1-split}, since $F_{\mathrm{hol}} \in K$, every elementary zero mode, logarithm, and algebraic power in $E_{\mathrm{elem}}$ and $(iu/M)^{-k}$ is differentially algebraic over $K$, and the multiplier $-2^{k-1}(i/M)^{-k}$ of $\Phi_{[1,\infty)}$ is a nonzero constant, it follows then that $\Phi_{[1,\infty)}$ is differentially algebraic over $K$, after which Lemmas~\ref{lem:rotated}--\ref{lem:vandermonde} and Proposition~\ref{prop:trans-inv} finish the scalar dichotomy directly.
For the \emph{joint} differential transcendence degree in Theorem~\ref{thm:main}(B), however, the same subtraction alone does not suffice—two copies of a tuple of differential transcendence degree $s - 1$ can together have differential transcendence degree up to $2(s - 1)$—so the cusp-separation descent of Section~\ref{sec:descent} remains essential for Part~(B).
\end{remark}

\section{Constant-coefficient linear relations among modular derivatives and Proof of Part (B)}
\label{sec:joint}

To handle arbitrary mixed weights and different finite-index subgroups in Theorem~\ref{thm:main}(B) without any auxiliary differential-independence hypothesis on the shadows, we establish a lemma showing that positive-weight holomorphic modular forms admit no nontrivial constant-coefficient linear differential relations beyond plain $\C$-linear relations within a single weight.

\begin{theorem}[Constant-coefficient linear relations among modular derivatives]\label{thm:pos-weight}
Let $g_1 \in M_{w_1}(\widetilde{\Gamma}_1, \nu_1), \dots, g_s \in M_{w_s}(\widetilde{\Gamma}_s, \nu_s)$ be holomorphic modular forms of arbitrary positive weights $w_i \in \frac{1}{2}\Z_{>0}$ on arbitrary finite-index subgroups $\widetilde{\Gamma}_i \subset \Mp_2(\Z)$ with finite-order multipliers $\nu_i$.
Suppose there exist polynomials $Q_1, \dots, Q_s \in \C[X]$ such that
\begin{equation}\label{eq:lin-diff-rel}
  \sum_{i=1}^s Q_i(\thetaq)\, g_{i, \mathrm{cusp}}(\tau) \;\equiv\; 0,
\end{equation}
where $g_{i,\mathrm{cusp}}(\tau) := g_i(\tau) - c_{g_i}(0)$.
Then for every weight $w \in \frac{1}{2}\Z_{>0}$ and every integer $j \ge 0$,
\begin{equation}\label{eq:weight-slice-zero}
  \sum_{i : w_i = w} \bigl([X^j] Q_i\bigr)\, g_i \;\equiv\; 0.
\end{equation}
In particular, if $g_1, \dots, g_s$ are $\C$-linearly independent, then $Q_1 = \dots = Q_s = 0$.
\end{theorem}

\begin{proof}
Pass via Lemma~\ref{lem:metaplectic}(b) to a common finite-index subgroup $\widetilde{\Gamma}_0 \subset \Mp_2(\Z)$ on which every $g_i$ has trivial multiplier and $\widetilde{\gamma}_1^M, \widetilde{T}^L \in \widetilde{\Gamma}_0$ ($M, L \ge 1$).
For $j \ge 1$, $\thetaq^j g_{i,\mathrm{cusp}} = \thetaq^j g_i$, while for $j = 0$, $g_{i,\mathrm{cusp}} = g_i - c_{g_i}(0)$.
Rewriting $\thetaq = \frac{1}{2\pi i}\partial_\tau$ and grouping~\eqref{eq:lin-diff-rel} by weight $w$ and derivative order $j \ge 0$ gives
\begin{equation}\label{eq:G-sum}
  \sum_{w, j} G_{w, j}^{(j)}(\tau) \;=\; C \qquad (\forall\, \tau \in \Hh),
\end{equation}
where $C := \sum_{i=1}^s Q_i(0)\, c_{g_i}(0) \in \C$ is constant and $G_{w, j} := (2\pi i)^{-j} \sum_{i : w_i = w} ([X^j] Q_i)\, g_i \in M_w(\widetilde{\Gamma}_0)$ (with finitely many pairs $(w, j)$).
We must prove $G_{w, j} \equiv 0$ for every $(w, j)$.

First, for any $G \in M_w(\widetilde{\Gamma}_0)$ ($w \in \frac{1}{2}\Z_{>0}$) and any $n \ge 1$, Lemma~\ref{lem:metaplectic}(a) gives $G(\gamma_n\tau) = Z^w G(\tau)$, where $\gamma_n := \bigl(\begin{smallmatrix} 1 & 0 \\ nM & 1 \end{smallmatrix}\bigr)$ and $Z := nM\tau + 1 \in \Hh$ (principal branch).
Since $\frac{d(\gamma_n\tau)}{d\tau} = Z^{-2}$, we claim that for every integer $j \ge 0$,
\begin{equation}\label{eq:mod-deriv-law}
  G^{(j)}(\gamma_n\tau) \;=\; \sum_{r=0}^j \binom{j}{r}\frac{\Gamma(w+j)}{\Gamma(w+j-r)}\,(nM)^r Z^{w + 2j - r}\, G^{(j-r)}(\tau).
\end{equation}
Indeed,~\eqref{eq:mod-deriv-law} is the modularity law at $j = 0$; assuming it for $j$ and applying $Z^2\frac{d}{d\tau}$ (using $\frac{dZ}{d\tau} = nM$) gives the coefficient of $(nM)^r Z^{w + 2(j+1) - r} G^{(j+1-r)}(\tau)$ as
\[
  \binom{j}{r}\frac{\Gamma(w+j)}{\Gamma(w+j-r)} + (w + 2j + 1 - r)\binom{j}{r-1}\frac{\Gamma(w+j)}{\Gamma(w+j+1-r)}
  \;=\; \binom{j+1}{r}\frac{\Gamma(w+j+1)}{\Gamma(w+j+1-r)},
\]
since $(w+j-r)(j+1-r) + (w+2j+1-r)r = (w+j)(j+1)$ identically.

Fix an arbitrary $\tau \in \Hh$ (so $\tau \neq 0$) and substitute $\tau \mapsto \gamma_n\tau$ in~\eqref{eq:G-sum}, using~\eqref{eq:mod-deriv-law} and $nM = (Z_n - 1)/\tau$ where $Z_n := nM\tau + 1 \in \Hh$ ($n \ge 1$):
\begin{equation}\label{eq:Zn-poly}
  \sum_{w, j} \sum_{r=0}^j \binom{j}{r}\frac{\Gamma(w+j)}{\Gamma(w+j-r)}\,\tau^{-r} Z_n^{w + 2j - r} (Z_n - 1)^r\, G_{w, j}^{(j-r)}(\tau) \;=\; C.
\end{equation}
Separating integer weights $w \in \Z_{\ge 1}$ and half-integer weights $w \in \frac{1}{2}+\Z_{\ge 0}$ writes~\eqref{eq:Zn-poly} as $P_{\mathrm{int}}(Z_n) + Z_n^{1/2} P_{\mathrm{half}}(Z_n) = C$ for infinitely many distinct complex numbers $Z_n$ ($n \ge 1$), where $P_{\mathrm{int}}, P_{\mathrm{half}} \in \C[Z]$ (with $P_{\mathrm{int}}(0) = 0$ since $w + 2j - r \ge w \ge 1$ for every integer-weight term).
Squaring gives $(P_{\mathrm{int}}(Z_n) - C)^2 = Z_n P_{\mathrm{half}}(Z_n)^2$ for infinitely many $Z_n$, hence the polynomial identity $(P_{\mathrm{int}}(Z) - C)^2 = Z P_{\mathrm{half}}(Z)^2$ in $\C[Z]$.
Comparing the parity of degrees in $Z$ forces $P_{\mathrm{half}}(Z) \equiv 0$, whence $P_{\mathrm{int}}(Z) \equiv C$ (and since $P_{\mathrm{int}}(0) = 0$, $C = 0$ and $P_{\mathrm{int}}(Z) \equiv 0$).

Now fix either parity (integer or half-integer weights) and suppose not all $G_{w, j}$ of that parity vanish identically.
Let $m_{\min} := \min\{w + j : G_{w, j} \not\equiv 0\} \ge \frac{1}{2} > 0$.
In~\eqref{eq:Zn-poly}, every term has lowest $Z$-exponent $w + 2j - r = (w + j) + (j - r) \ge m_{\min}$, with equality if and only if $w + j = m_{\min}$ and $r = j$ (contributing $(-1)^j$ from $(Z - 1)^j$).
Extracting the coefficient of $Z^{m_{\min}}$ from $P_{\mathrm{int}}(Z) \equiv 0$ (resp.\ $Z^{1/2} P_{\mathrm{half}}(Z) \equiv 0$) yields
\begin{equation}\label{eq:tau-shift}
  \sum_{w + j = m_{\min}} \frac{\Gamma(w+j)}{\Gamma(w)}\, (-\tau)^{-j}\, G_{w, j}(\tau) \;=\; 0 \qquad (\forall\, \tau \in \Hh).
\end{equation}
Fix $\tau_0 \in \Hh$ and replace $\tau$ by $\tau_0 + nL$ for all $n \in \Z$.
Because $\widetilde{T}^L \in \widetilde{\Gamma}_0$, every $G_{w, j}(\tau_0 + nL) = G_{w, j}(\tau_0)$ is independent of $n$.
Thus the rational function $\sum_{w+j=m_{\min}} \frac{\Gamma(w+j)}{\Gamma(w)} G_{w,j}(\tau_0)\, (-(\tau_0 + nL))^{-j}$ vanishes for all $n \in \Z$, hence identically in $n$.
Since distinct pairs $(w, j)$ with $w + j = m_{\min}$ have distinct exponents $-j$, every coefficient vanishes: $\frac{\Gamma(w+j)}{\Gamma(w)} G_{w,j}(\tau_0) = 0$.
Because $w > 0$, $\frac{\Gamma(w+j)}{\Gamma(w)} = w(w+1)\cdots(w+j-1) > 0$, forcing $G_{w, j}(\tau_0) = 0$ for all $\tau_0 \in \Hh$, contradicting the definition of $m_{\min}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(B)]
Set $V := \Span_{\C}\{g_i : k_i \in \{1\} \cup (\frac{1}{2}+\Z)_{\le 3/2}\}$ and $s := \dim_{\C} V$.
After reindexing, suppose $g_1, \dots, g_s$ form a $\C$-basis of $V$ (with $k_1, \dots, k_s \in \{1\} \cup (\frac{1}{2}+\Z)_{\le 3/2}$).
Pass via Lemma~\ref{lem:metaplectic}(b) to a common finite-index subgroup $\widetilde{\Gamma}_0 \subset \Mp_2(\Z)$ on which all $h_1, \dots, h_m$ and $g_1, \dots, g_m$ are scalar with trivial multiplier and $\widetilde{\gamma}_1^M, \widetilde{T}^L \in \widetilde{\Gamma}_0$.

\smallskip
\noindent\emph{Step 1: Lower bound ($\ge s$).}
By Lemma~\ref{lem:transfer}(b) and $\dtrdeg_{\C}\FADE = 0$, it suffices to prove that $h_1, \dots, h_s$ are jointly differentially algebraically independent over $\C$.
Suppose to the contrary that they satisfy a nontrivial polynomial relation~\eqref{eq:P-hyp}.
Propositions~\ref{prop:descent} and~\ref{prop:trans-inv} produce a nonzero $R(x; Z) \in \C\{x\}[(Z_{i,j})_{1\le i\le s,\, 0\le j\le r}]$ with $\deg_Z(R) \ge 1$ satisfying~\eqref{eq:W-grad-zero} for all $n \ge 1$.
Since $\deg_Z(R) \ge 1$, $\nabla_Z R(x; Z) \not\equiv 0$; choose a monomial $Z^\alpha$ appearing with a nonzero coefficient in some component of $\nabla_Z R$, and set
\[
  A_{i, j}(x) \;:=\; [Z^\alpha]\,\frac{\partial R}{\partial Z_{i, j}}(x; Z) \;\in\; \C\{x\}
  \qquad (1 \le i \le s,\; 0 \le j \le r),
\]
not all identically zero.
Pick a parity block $I \in \{I_{\mathrm{int}}, I_{\mathrm{half}}\}$ containing at least one $(i, j)$ with $A_{i, j} \not\equiv 0$, and write $\sigma := \sigma_I \in \{0, \frac{1}{2}\}$.
For each $(i, j) \in I \times \{0, \dots, r\}$ with $A_{i, j} \not\equiv 0$, write $A_{i, j}(x) = a_{i, j} x^{v_{i, j}} + O(x^{v_{i, j} + 1})$ with $a_{i, j} \in \C^\times$ and $v_{i, j} := \ord_{x=0}(A_{i, j}) \in \Z_{\ge 0}$.

Extracting $[Z^\alpha]$ from $\mathbf{W}_n^I(x) \cdot \nabla_Z R(x; Z) \equiv 0$ using~\eqref{eq:W-entries} gives, for every $n \ge 1$,
\begin{equation}\label{eq:A-sum}
  \sum_{i \in I}\sum_{j=0}^r \left(-\frac{2\pi i}{\Gamma(k_i)}\right) \overline{c_{g_i}(\lambda_n)}\, e^{-2\pi i\lambda_n/M}\, \omega_n^{k_i - 1}\, x^{K_0 - k_i - \sigma} P_j^{(k_i)}(x; \omega_n)\, A_{i, j}(x) \;\equiv\; 0
\end{equation}
in $\C\{x\}$.
By~\eqref{eq:Pj-lead}, the lowest $x$-valuation of the $(i, j)$-term (when $A_{i, j} \not\equiv 0$) is
\[
  \nu_{i, j} \;:=\; (K_0 - k_i - \sigma) + (2r - 2j) + v_{i, j} \;\in\; \Z_{\ge 0},
\]
with exact leading coefficient $\bigl(-\frac{2\pi i\, a_{i, j}}{\Gamma(k_i)}\bigr)\overline{c_{g_i}(\lambda_n)} e^{-2\pi i\lambda_n/M} \omega_n^{k_i - 1 + j}$.
Let $\nu_{\min} := \min\{\nu_{i, j} : i \in I,\, 0 \le j \le r,\, A_{i, j} \not\equiv 0\}$ and $\cS := \{(i, j) : i \in I,\, A_{i,j}\not\equiv 0,\, \nu_{i,j} = \nu_{\min}\} \neq \emptyset$.
Extracting $[x^{\nu_{\min}}]$ in~\eqref{eq:A-sum} and dividing by the nonzero common phase $e^{-2\pi i\lambda_n/M}$ gives
\[
  \sum_{(i, j) \in \cS} \left(-\frac{2\pi i\, a_{i, j}}{\Gamma(k_i)}\right) \overline{c_{g_i}(\lambda_n)}\, \omega_n^{k_i - 1 + j} \;=\; 0 \qquad (\forall\, n \ge 1).
\]
Set $k_{\min} := \min_{i \in I} k_i$.
Because every $i \in I$ belongs to the same parity class, $k_i - k_{\min} \in \Z_{\ge 0}$ for all $i \in I$.
Multiplying by $\omega_n^{1 - k_{\min}} = (2\pi\lambda_n)^{1 - k_{\min}} > 0$ and taking complex conjugates (using $\omega_n > 0$ and $\Gamma(k_i) \in \R^\times$) yields
\[
  \sum_{i \in I} c_{g_i}(\lambda_n)\,\widetilde{Q}_i(\lambda_n) \;=\; 0 \qquad (\forall\, n \ge 1),
\]
where each
\[
  \widetilde{Q}_i(X) \;:=\; \sum_{j : (i, j) \in \cS} \frac{2\pi i\,\overline{a_{i, j}}}{\Gamma(k_i)}\, (2\pi)^{k_i - k_{\min} + j}\, X^{k_i - k_{\min} + j} \;\in\; \C[X]
\]
is a polynomial in $X$.
For any $i \in I$ occurring in $\cS$, distinct $j$'s yield strictly distinct exponents $k_i - k_{\min} + j$, and every coefficient is nonzero (since $a_{i, j} \neq 0$ and $1/\Gamma(k_i) \neq 0$); hence at least one $\widetilde{Q}_i \not\equiv 0$.
Since $\thetaq(q^{\lambda_n}) = \lambda_n q^{\lambda_n}$, we have obtained a nontrivial linear differential relation $\sum_{i \in I} \widetilde{Q}_i(\thetaq)\, g_{i, \mathrm{cusp}} \equiv 0$ among $\C$-linearly independent holomorphic modular forms $g_i \in M_{2-k_i}(\widetilde{\Gamma}_0)$ of positive weights $w_i = 2 - k_i \in \frac{1}{2}\Z_{>0}$, contradicting Theorem~\ref{thm:pos-weight}.

\smallskip
\noindent\emph{Step 2: Upper bound ($\le s$).}
Consider any remaining form $h_\ell$ ($s < \ell \le m$).
If $k_\ell \notin \{1\} \cup (\frac{1}{2}+\Z)_{\le 3/2}$, then $h_\ell \in \FADE$ by Proposition~\ref{prop:ade}.
Otherwise $k_\ell \in \{1\} \cup (\frac{1}{2}+\Z)_{\le 3/2}$, so $g_\ell \in V = \Span_{\C}\{g_1, \dots, g_s\}$; write $g_\ell = \sum_{i=1}^s \beta_i g_i$ ($\beta_i \in \C$).
Applying Theorem~\ref{thm:pos-weight} (with constant polynomials $Q_i$, i.e., $j = 0$) to $g_\ell - \sum_{i=1}^s \beta_i g_i \equiv 0$ separates weights, forcing
\[
  g_\ell \;=\; \sum_{\substack{1 \le i \le s \\ k_i = k_\ell}} \beta_i g_i.
\]
By antilinearity of $\xi_{k_\ell}$ and the canonical integral~\eqref{eq:h0-minus}--\eqref{eq:hcusp-minus}, the same-weight combination
\[
  \widehat{F} \;:=\; \widehat{h}_\ell - \sum_{\substack{1 \le i \le s \\ k_i = k_\ell}} \overline{\beta_i}\,\widehat{h}_i
\]
satisfies both $\xi_{k_\ell}(\widehat{F}) = g_\ell - \sum_{k_i = k_\ell} \beta_i g_i = 0$ and $h_\ell^- - \sum_{k_i = k_\ell} \overline{\beta_i}\, h_i^- \equiv 0$.
Hence $h_\ell - \sum_{k_i = k_\ell} \overline{\beta_i}\, h_i = \widehat{F} \in M_{k_\ell}^!(\widetilde{\Gamma}_0) \subset \FADE$, so $h_\ell \in \FADE(h_1, \dots, h_s)$.
Therefore $\FADE\langle h_1, \dots, h_m \rangle = \FADE\langle h_1, \dots, h_s \rangle$ has differential transcendence degree exactly $s$ over $\FADE$.
\end{proof}

\section{Applications}
\label{sec:corollaries}

We first determine the effect of dilating the argument.

\begin{corollary}[Dilations]\label{cor:dilates}
Let $h(\tau)$ be any mock modular form of weight $k \in \{1\} \cup (\frac{1}{2}+\Z)_{\le 3/2}$ on a finite-index subgroup $\widetilde{\Gamma} \subset \Mp_2(\Z)$ with nonzero holomorphic shadow $g \in M_{2-k}(\widetilde{\Gamma}, \bar\rho)$.
Then the infinite family of dilates $\{h(d\tau) : d \in \Z_{\ge 1}\}$ is jointly differentially algebraically independent over $\FADE$.
\end{corollary}

\begin{proof}
Pass to $\widetilde{\Gamma}_0 = \ker\rho$ with $\widetilde{T}^L \in \widetilde{\Gamma}_0$, and set $\Gamma_0 := \pi(\widetilde{\Gamma}_0) \subset \SL_2(\Z)$.
For each $d \in \Z_{\ge 1}$, let $\alpha_d := \mathrm{diag}(d, 1) \in \GL_2^+(\Q)$ and $\Gamma_d := \SL_2(\Z) \cap \alpha_d^{-1}\Gamma_0\alpha_d = \alpha_d^{-1}(\Gamma_0 \cap \Gamma^0(d))\alpha_d \subset \Gamma_0(d)$.
Since $[\Gamma^0(d) : \Gamma_0 \cap \Gamma^0(d)] \le [\SL_2(\Z) : \Gamma_0] < \infty$ (even when $\Gamma_0$ is non-congruence) and $\alpha_d^{-1}\Gamma^0(d)\alpha_d = \Gamma_0(d)$ has finite index in $\SL_2(\Z)$, $\Gamma_d$ has finite index in $\SL_2(\Z)$.
For $\gamma = \bigl(\begin{smallmatrix} a & b \\ c & e \end{smallmatrix}\bigr) \in \Gamma_d$, $\gamma' := \alpha_d\gamma\alpha_d^{-1} = \bigl(\begin{smallmatrix} a & db \\ c/d & e \end{smallmatrix}\bigr) \in \Gamma_0$ satisfies $d(\gamma\tau) = \gamma'(d\tau)$ and $(c/d)(d\tau) + e = c\tau + e$.
When $k \in \frac{1}{2}+\Z$, because $g \not\equiv 0$ forces $(I, -1) \notin \widetilde{\Gamma}_0$, every $\gamma' \in \Gamma_0$ has a unique lift $(\gamma', \phi_{\gamma'}) \in \widetilde{\Gamma}_0$, and $\nu_d(\gamma, \phi) := \phi_{\alpha_d\gamma\alpha_d^{-1}}(d\tau)/\phi(\tau) \in \{\pm 1\}$ defines a homomorphism $\pi^{-1}(\Gamma_d) \to \{\pm 1\}$; thus $\widehat{h}(d\tau)$ is a harmonic weak Maass form of weight $k$ on $\pi^{-1}(\Gamma_d)$ with finite-order multiplier $\nu_d^{2k}$.
At $k=1$ the dilated zero mode is $\overline{c_g(0)}(\log y+\log d)$. Thus the canonical holomorphic part of the dilated completion differs from $h(d\tau)$ by the constant $\overline{c_g(0)}\log d$. This translation preserves all differential independence assertions. Direct differentiation in~\eqref{eq:xi-def} gives
\[
  \xi_k\bigl(\widehat{h}(d\tau)\bigr) \;=\; 2i y^k \overline{d\,(\partial_{\bar\tau}\widehat{h})(d\tau)} \;=\; d^{1-k} g(d\tau).
\]
Since $g \in M_{2-k}(\widetilde{\Gamma}_0)$ is a nonzero modular form of strictly positive weight $2 - k > 0$, it cannot be constant, so $g_{\mathrm{cusp}} \not\equiv 0$.
Let $\lambda_1 \in \frac{1}{L}\Z_{>0}$ be the strictly smallest positive exponent with $c_g(\lambda_1) \neq 0$.
If $\sum_{d \in S} a_d d^{1-k} g(d\tau) \equiv 0$ for a finite nonempty set $S \subset \Z_{\ge 1}$ with all $a_d \neq 0$, then taking $d_0 := \min S$ shows that every $d \in S \setminus \{d_0\}$ has all positive exponents $\ge d\lambda_1 > d_0\lambda_1$, so extracting $[q^{d_0\lambda_1}]$ yields $a_{d_0} d_0^{1-k} c_g(\lambda_1) = 0$, a contradiction.
Thus $\{d^{1-k} g(d\tau) : d \ge 1\}$ are $\C$-linearly independent, and Theorem~\ref{thm:main}(B) applies to every finite subset.
\end{proof}

\subsection{Rank and crank generating functions}

In 1944 Dyson~\cite{Dyson1944} introduced the \emph{rank} of a partition (largest part minus number of parts) to explain Ramanujan's congruences modulo $5$ and $7$ combinatorially, and conjectured the existence of a ``crank'' accounting for modulo $11$ as well; Andrews and Garvan~\cite{AndrewsGarvan1988} discovered the crank in 1988.
Let $N(m, n)$ (resp.\ $M(m, n)$) denote the number of partitions of $n$ with rank $m$ (resp.\ the Andrews--Garvan crank count, agreeing with the combinatorial crank $\widetilde{M}(m, n)$ for all $n \neq 1$), and for any modulus $N \ge 2$ and residue $r \in \Z/N\Z$ set
\[
  N(r, N; q) \;:=\; \sum_{n=0}^\infty \sum_{m \equiv r \pmod N} N(m, n)\, q^n,
  \qquad
  M(r, N; q) \;:=\; \sum_{n=0}^\infty \sum_{m \equiv r \pmod N} M(m, n)\, q^n.
\]
Their bivariate generating functions are
\[
  R(w; q) \;=\; 1 + \sum_{n=1}^\infty \frac{q^{n^2}}{(wq; q)_n (w^{-1}q; q)_n},
  \qquad
  C(w; q) \;=\; \prod_{n=1}^\infty \frac{1 - q^n}{(1 - wq^n)(1 - w^{-1}q^n)}.
\]
Classical decompositions of rank generating functions into mock and modular pieces were established by Bringmann--Ono~\cite{BringmannOno2010} and, for all moduli, by Hickerson--Mortenson~\cite{HickersonMortenson2014}.
Theorem~\ref{thm:main} upgrades these structural decompositions to an exact differential-algebraic dichotomy and exact all-moduli differential transcendence degree law.

\begin{corollary}[All-Moduli Rank--Crank Differential Transcendence Dichotomy]\label{cor:rank-crank}
Let $N \ge 2$ be any integer (odd or even).
\begin{enumerate}[(a)]
  \item \emph{(Crank: uniformly ADE)} For every residue $r \in \Z/N\Z$, the Andrews--Garvan crank-mod-$N$ generating function $M(r, N; q)$ (as well as its combinatorial variant $\widetilde{M}(r, N; q)$) lies in $\FADE$; specifically, $q^{-1/24} M(r, N; q)$ satisfies an autonomous ADE of order at most $3$ over $\C$, and $M(r, N; q)$ satisfies an ADE of order at most $3$ over $\C(q)$ (autonomous order at most $4$ over $\C$).
  \item \emph{(Exact joint rank and folded-cycle cancellation criterion)} The differential transcendence degree of the full modulo-$N$ Dyson rank family over $\FADE$ equals the exact complex shadow rank
  \begin{equation}\label{eq:rank-dtrdeg}
    r_N \;:=\; \dtrdeg_{\FADE}\,\FADE\bigl\langle N(0, N; q),\, \dots,\, N(N-1, N; q)\bigr\rangle
    \;=\; \begin{cases}
      \left\lfloor \dfrac{N}{2} \right\rfloor, & 3 \nmid N, \\[10pt]
      \dfrac{N}{3}, & 3 \mid N.
    \end{cases}
  \end{equation}
  More precisely, a weighted rank combination $\sum_{r \in \Z/N\Z} w(r)\, N(r, N; q)$ ($w : \Z/N\Z \to \C$) lies in $\FADE$ if and only if its shadow vanishes, where the shadow is taken after removing the $h=0$ Fourier summand and multiplying by $q^{-1/24}$. This holds if and only if the even part $w_{\mathrm{even}}(r) := \frac{1}{2}(w(r) + w(-r))$ is constant on every connected component of the folded graph $G_N$ on vertices $[v] = \{v, -v\} \subset \Z/N\Z$ with edges $\{[3n], [3n+1]\}$ ($n \in \Z$).
  For $3 \nmid N$, $G_N$ is connected; for $N = 3m$, the connected components are the folded images of the triples $\{3j-1, 3j, 3j+1\}$ ($0 \le j \le \lfloor m/2 \rfloor$; e.g., $\{5, 0, 1\}$ and $\{2, 3, 4\}$ at $N = 6$).
  \item \emph{(Individual rank series)} Every individual Dyson rank-mod-$N$ generating function $N(r, N; q)$ ($N \ge 2$, every $r \in \Z/N\Z$) has a nonzero shadow after this normalization and is differentially transcendental over $\FADE$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) At $w = 1$, $q^{-1/24} C(1; q) = 1/\eta(\tau) \in M_{-1/2}^!(\SL_2(\Z), \nu_\eta^{-1})$.
For each $1 \le h \le N - 1$, comparing the product formula for $C(\zeta_N^h; q)$ with the Jacobi theta function $\vartheta(z; \tau) = -i q^{1/8}(e^{\pi iz} - e^{-\pi iz})\prod_{n\ge 1}(1-q^n)(1-e^{2\pi iz}q^n)(1-e^{-2\pi iz}q^n)$ yields
\[
  q^{-1/24} C(\zeta_N^h; q) \;=\; 2\sin\!\left(\frac{\pi h}{N}\right)\frac{\eta(\tau)^2}{\vartheta(h/N;\, \tau)}.
\]
Since $\vartheta(h/N; \tau)$ is a holomorphic modular form of weight $1/2$ on a congruence subgroup with finite-order multiplier and has no zeros on $\Hh$ (as $h/N \notin \Z + \Z\tau$), every $q^{-1/24} C(\zeta_N^h; q)$ is a weakly holomorphic modular form of weight $1/2$, hence lies in $\overline{\C(E_2, E_4, E_6)} \cap \FADE$ by Proposition~\ref{prop:ade}(a).
By discrete Fourier inversion, $q^{-1/24} M(r, N; q) = \frac{1}{N}\sum_{h=0}^{N-1} \zeta_N^{-hr}\, q^{-1/24} C(\zeta_N^h; q) \in \overline{\C(E_2, E_4, E_6)} \cap \FADE$ satisfies an autonomous ADE of order $\le 3$ over $\C$.
Since $q^{1/24} \in \FADE$ is algebraic over $\C(q)$ and $\trdeg_{\C}\C(q, E_2, E_4, E_6) \le 4$, both $M(r, N; q)$ and $\widetilde{M}(r, N; q)$ (which differs by a scalar multiple of $q$) lie in $\FADE$ and satisfy an ADE of order $\le 3$ over $\C(q)$ and autonomous order $\le 4$ over $\C$.

(b)--(c) Put $\zeta_N=e^{2\pi i/N}$. For each $0<h<N$,
Zagier~\cite[Theorem~7.1]{Zagier2009} gives the weight-$1/2$ completion of $q^{-1/24}R(\zeta_N^h;q)$ and its unary theta shadow for any root of unity other than one. Thus even denominators are included. In his formula pair the opposite indices and use $(\frac{12}{6n+1})=(-1)^n$. In the normalization~\eqref{eq:xi-def} the common constant is fixed by $R(-1;q)=f(q)$ and its shadow below. The result is
\begin{equation}\label{eq:rank-shadow}
  g_{h/N}(\tau) \;=\; \frac{\sqrt{6}}{3}\sin\!\left(\frac{\pi h}{N}\right) \sum_{n \in \Z} (-1)^n (6n+1)\sin\!\left(\frac{\pi h}{N}(6n+1)\right) q^{(6n+1)^2/24}.
\end{equation}

\emph{Folded-cycle graph reduction for $r_N$ and exact cancellation.}
Since $q^{1/24} \in \FADE$, $R(1; q) = q^{1/24}/\eta(\tau) \in \FADE$, and discrete Fourier inversion relates $\{N(r, N; q)\}_{0\le r<N}$ and $\{R(\zeta_N^h; q)\}_{0\le h<N}$ invertibly over $\C$, Theorem~\ref{thm:main}(B) identifies $\dtrdeg_{\FADE}\,\FADE\langle N(0, N; q), \dots, N(N-1, N; q)\rangle$ with $\dim_{\C}\Span_{\C}\{g_{h/N} : 1 \le h \le N - 1\}$.
In~\eqref{eq:rank-shadow}, the Fourier exponents $(6n+1)^2/24$ ($n \in \Z$) are pairwise distinct (as $(6n_1+1) = -(6n_2+1)$ has no integer solution), and the torsion factors at mode $n$ obey the trigonometric identity
\[
  2\sin\!\left(\frac{\pi h}{N}\right)\sin\!\left(\frac{\pi h}{N}(6n+1)\right)
  \;=\; C_{[3n]}(h) - C_{[3n+1]}(h),
  \qquad C_{[v]}(h) := \cos\!\left(\frac{2\pi v h}{N}\right).
\]
Index the folded vertex set $V := \{[v] = \{v, -v\} : v \in \Z/N\Z\}$ of cardinality $|V| = \lfloor N/2 \rfloor + 1$.
As vectors in $\C^{\Z/N\Z}$ indexed by $h \in \{0, 1, \dots, N - 1\}$, the cosine vectors $\{C_{[v]}\}_{[v] \in V}$ form an orthogonal basis of the even subspace of $\C^{\Z/N\Z}$.
Because $C_{[3n]}(0) - C_{[3n+1]}(0) = 1 - 1 = 0$, the missing twist $h = 0$ adds a zero column and does not change the rank.
Hence the matrix of torsion factors $\bigl(C_{[3n]}(h) - C_{[3n+1]}(h)\bigr)_{n \in \Z,\; 1 \le h \le N-1}$ has the same rank as the incidence matrix of the folded graph $G_N = (V, E_N)$ with edges $\{[3n], [3n+1]\}$ ($n \in \Z$), namely $|V| - c(G_N)$, where $c(G_N)$ is the number of connected components of $G_N$:
\begin{itemize}
  \item If $3 \nmid N$, then $3n$ visits every residue in $\Z/N\Z$, so $E_N$ contains every adjacent pair $\{[u], [u+1]\}$ and traverses the entire folded cycle ($c(G_N) = 1$), giving $r_N = (\lfloor N/2 \rfloor + 1) - 1 = \lfloor N/2 \rfloor$.
  \item If $N = 3m$ ($m \ge 1$), then for each $j \in \Z/m\Z$ the edges at $n = j$ and $n = -j$ are $\{[3j], [3j+1]\}$ and $\{[-3j], [-3j+1]\} = \{[3j], [3j-1]\}$, while no edge joins two classes $\equiv \pm 1 \pmod 3$.
  Hence the connected components are precisely the folded images of the triples $\{3j-1, 3j, 3j+1\}$, indexed bijectively by $[j]_m = \{j, -j\} \in (\Z/m\Z)/\{\pm 1\}$ (since each component contains a unique multiple-of-$3$ folded vertex $[3j]$).
  Thus $c(G_{3m}) = \lfloor m/2 \rfloor + 1$, giving
  \[
    r_{3m} \;=\; \Bigl(\Bigl\lfloor \frac{3m}{2}\Bigr\rfloor + 1\Bigr) - \Bigl(\Bigl\lfloor \frac{m}{2}\Bigr\rfloor + 1\Bigr) \;=\; m \;=\; \frac{N}{3},
  \]
  which proves~\eqref{eq:rank-dtrdeg}.
\end{itemize}
For an arbitrary weight $w : \Z/N\Z \to \C$, symmetry $N(-r, N; q) = N(r, N; q)$ replaces $w$ by $w_{\mathrm{even}}(r) = \frac{1}{2}(w(r) + w(-r))$; antilinearity of $\xi_{1/2}$ and discrete cosine orthogonality show that the shadow coefficient of $q^{-1/24}\sum_r w(r)(N(r, N; q) - \frac{1}{N}R(1;q))$ at mode $(6n+1)^2/24$ is $\frac{\sqrt{6}}{6}(-1)^n(6n+1)\bigl(\overline{w_{\mathrm{even}}([3n])} - \overline{w_{\mathrm{even}}([3n+1])}\bigr)$.
Thus the shadow cancels identically if and only if $w_{\mathrm{even}}$ is constant on every connected component of $G_N$, and by Theorem~\ref{thm:main}(A) this is equivalent to membership in $\FADE$.
In particular, since every connected component of $G_N$ has size at least $2$ (when $3 \nmid N$, $G_N$ is connected of size $|V| = \lfloor N/2\rfloor + 1 \ge 2$; when $3 \mid N$, $[3j] \equiv 0 \pmod 3$ and $[3j+1] \equiv \pm 1 \pmod 3$ are always distinct in $V$), the indicator weight $w = \mathbf{1}_{r}$ of any single residue $r \in \Z/N\Z$ is never constant on its component, proving~(c).
\end{proof}

\subsection{Zagier's Hurwitz Class Number Series and Andrews' Smallest Parts Function}

Recall Zagier's weight-$3/2$ generating series for Hurwitz class numbers~\cite{Zagier1975},
\[
  \cH(\tau) \;:=\; -\frac{1}{12} + \sum_{n=1}^\infty H(n) q^n
  \;=\; -\frac{1}{12} + \frac{1}{3}q^3 + \frac{1}{2}q^4 + q^7 + q^8 + q^{11} + \frac{4}{3}q^{12} + \dots,
\]
whose non-holomorphic completion $\widehat{\cH}(\tau) = \cH(\tau) + h_{-\frac{1}{16\pi}\theta}^-(\tau)$ transforms of weight $3/2$ on $\Gamma_0(4)$ with theta multiplier and non-cuspidal shadow $-\frac{1}{16\pi}\theta(\tau)$ ($\theta(\tau) := \sum_{n\in\Z} q^{n^2} \in M_{1/2}(\Gamma_0(4))$).
Likewise, let $S(q) := \sum_{n=1}^\infty \spt(n) q^n = q + 3q^2 + 5q^3 + 10q^4 + 14q^5 + \dots$ be the generating function of Andrews' smallest parts partition function~\cite{Andrews2008}, counting the total number of appearances of the smallest part across all partitions of $n$.
By Bringmann~\cite{Bringmann2008}, the shifted combination
\begin{equation}\label{eq:bringmann-spt}
  \cM(\tau) \;:=\; 12 q^{-1/24} S(q) - \frac{E_2(\tau)}{\eta(\tau)}
  \;=\; q^{-1/24}\!\left(-1 + \sum_{n=1}^\infty \bigl(12\spt(n) + (24n - 1) p(n)\bigr) q^n\right)
\end{equation}
is a weakly holomorphic mock modular form of weight $3/2$ on $\SL_2(\Z)$ (with multiplier $\nu_\eta^{-1}$), whose exact completion $\widehat{\cM}(\tau) = \cM(\tau) - \frac{3\sqrt{6}}{\pi} h_\eta^-(\tau)$ has cuspidal shadow
\[
  \xi_{3/2}(\widehat{\cM}) \;=\; -\frac{3\sqrt{6}}{\pi}\,\eta(\tau) \;\in\; S_{1/2}(\SL_2(\Z), \nu_\eta).
\]

\begin{corollary}[Joint differential independence of all dilates of $\cH(q)$ and $\spt(q)$]\label{cor:hurwitz-spt}
Both Zagier's Hurwitz class number series $\cH(q)$ and Andrews' smallest parts series $S(q) = \sum_{n\ge 1}\spt(n)q^n$ are differentially transcendental over $\FADE$.
More strongly, the entire infinite union
\[
  \bigl\{\,\cH(q^d) \;:\; d \in \Z_{\ge 1}\,\bigr\} \;\cup\; \bigl\{\,S(q^{d'}) \;:\; d' \in \Z_{\ge 1}\,\bigr\}
\]
is jointly differentially algebraically independent over $\FADE$.
\end{corollary}

\begin{proof}
For every $d' \ge 1$, $q^{d'/24} \in \FADE$ and $E_2(d'\tau)/\eta(d'\tau) \in \FADE$, so~\eqref{eq:bringmann-spt} gives $\FADE\langle S(q^{d'}) : d' \in S'\rangle = \FADE\langle \cM(d'\tau) : d' \in S'\rangle$ for any finite set $S' \subset \Z_{\ge 1}$.
By Theorem~\ref{thm:main}(B), it suffices to show that the family $\{\theta(d\tau) : d \ge 1\} \cup \{\eta(d'\tau) : d' \ge 1\}$ is $\C$-linearly independent.

Suppose $\sum_{d \in S} a_d \theta(d\tau) + \sum_{d' \in S'} b_{d'} \eta(d'\tau) \equiv 0$ for finite sets $S, S' \subset \Z_{\ge 1}$ with not all coefficients zero.
Recall $\theta(d\tau) = 1 + 2\sum_{n\ge 1} q^{dn^2}$ and Euler's pentagonal identity $\eta(d'\tau) = \sum_{m\in\Z} (-1)^m q^{d'(6m-1)^2/24} = \sum_{k\ge 1} \chi_{12}(k) q^{d' k^2/24}$, where $\chi_{12}(k) = \bigl(\frac{12}{k}\bigr)$ satisfies $\chi_{12}(k) = +1$ for $k \equiv \pm 1 \pmod{12}$, $-1$ for $k \equiv \pm 5 \pmod{12}$, and $0$ for $\gcd(k, 6) > 1$.
Every positive exponent $\lambda = dn^2$ of $\theta(d\tau)$ has square-class $[d]$ in $\Q_{>0}^\times/(\Q_{>0}^\times)^2$, while every exponent $\lambda = d' k^2/24$ of $\eta(d'\tau)$ has square-class $[d'/24] = [6d']$.
Hence the relation decouples across square-free positive integers $t$.
Pick a square-free $t \ge 1$ containing at least one nonzero coefficient.
Every $\theta(d\tau)$ in class $t$ has $d = t r^2$ ($r \in \Z_{\ge 1}$), and every $\eta(d'\tau)$ in class $t$ has $d'/24 = t(c/12)^2$ for a unique integer $c = \sqrt{6 d'/t} \in \Z_{\ge 1}$.
Writing exponents as $t(N/12)^2$ ($N \in \Z_{\ge 1}$), the coefficient of $q^{t(N/12)^2}$ is $2\mathbf{1}_{12r \mid N}$ in $\theta(tr^2\tau)$ and $\chi_{12}(N/c)\mathbf{1}_{c \mid N}$ in $\eta((tc^2/6)\tau)$.
Let $k_0 := \min\bigl(\{12r : a_{tr^2} \neq 0\} \cup \{c : b_{tc^2/6} \neq 0\}\bigr) \ge 1$, and let $a := a_{t(k_0/12)^2}$ (taken to be $0$ if $12 \nmid k_0$) and $b := b_{tk_0^2/6}$ (taken to be $0$ if $6 \nmid tk_0^2$), so $(a, b) \neq (0, 0)$.
\begin{itemize}
  \item Extracting $[q^{t(k_0/12)^2}]$ ($N = k_0$): by minimality of $k_0$, no larger index divides $k_0$, giving $2a + \chi_{12}(1)b = 2a + b = 0$.
  \item Choosing a prime $p > \max(\{12r : a_{tr^2} \neq 0\} \cup \{c : b_{tc^2/6} \neq 0\})$ with $p \equiv 5 \pmod{12}$ (by Dirichlet's theorem) and extracting $[q^{t(pk_0/12)^2}]$ ($N = pk_0$): since $p$ exceeds every active index, any active index dividing $pk_0$ must divide $k_0$, hence equals $k_0$ by minimality, giving $2a + \chi_{12}(p)b = 2a - b = 0$.
\end{itemize}
Thus $a = b = 0$, a contradiction.
\end{proof}

\subsection{Ramanujan Mock Theta Functions, Watson's Shadow-Dimension Drop, and Mathieu \texorpdfstring{$M_{24}$}{M24} Moonshine}

By Zwegers~\cite{Zwegers2002} and Bringmann--Folsom--Ono--Rolen~\cite{BringmannFolsomOnoRolen2017}, every classical Ramanujan mock theta function of orders $2, 3, 5, 6, 7, 8$, and $10$ (up to an explicit rational power $q^\alpha \in \FADE$) is a component of a finite-image vector-valued mock modular form of weight $k = \frac{1}{2}$ with a nonzero unary weight-$3/2$ theta shadow.
For example, for Ramanujan's third-order mock theta functions
\[
  f(q) := \sum_{n=0}^\infty \frac{q^{n^2}}{(-q;q)_n^2}, \qquad
  \phi(q) := \sum_{n=0}^\infty \frac{q^{n^2}}{(-q^2;q^2)_n}, \qquad
  \omega(q) := \sum_{n=0}^\infty \frac{q^{2n^2+2n}}{(q;q^2)_{n+1}^2},
\]
Zwegers~\cite{Zwegers2001} shows that $H_0(\tau) = q^{-1/24} f(q)$ and $H_1(\tau) = 2q^{1/3}\omega(q^{1/2})$ are components of a $3$-dimensional weight-$1/2$ mock modular vector whose exact completions under our normalization~\eqref{eq:xi-def} satisfy
\[
  \xi_{1/2}(\widehat{H}_0) \;=\; 2\sqrt{6}\sum_{n\in\Z} \left(n + \frac{1}{6}\right) q^{\frac{3}{2}(n + 1/6)^2}, \qquad
  \xi_{1/2}(\widehat{H}_1) \;=\; -2\sqrt{6}\sum_{n\in\Z} (-1)^n \left(n + \frac{1}{3}\right) q^{\frac{3}{2}(n + 1/3)^2}.
\]
Similarly, the Mathieu $M_{24}$ moonshine mock modular form~\cite{EguchiOoguriTachikawa2010,Cheng2010,DabholkarMurthyZagier2012}
\[
  H^{(2)}(\tau) \;=\; \frac{-2E_2(\tau) + 48 F_2^{(2)}(\tau)}{\eta(\tau)^3} \;=\; -2q^{-1/8} + 90q^{7/8} + 462q^{15/8} + 1540q^{23/8} + \dots
\]
is a weakly holomorphic weight-$1/2$ mock modular form on $\SL_2(\Z)$ (multiplier $\nu_\eta^{-3}$) with completion $\widehat{H}^{(2)}(\tau) = H^{(2)}(\tau) - 12\sqrt{2}\, h_{\eta^3}^-(\tau)$ and shadow $-12\sqrt{2}\,\eta(\tau)^3 \in S_{3/2}(\SL_2(\Z), \nu_\eta^3)$.

\begin{corollary}[Mock theta functions, Watson's drop, and umbral moonshine]\label{cor:mock-theta-m24}
\leavevmode
\begin{enumerate}[(a)]
  \item Every classical Ramanujan mock theta function of orders $2, 3, 5, 6, 7, 8$, and $10$, as well as Mathieu $M_{24}$'s $H^{(2)}(\tau)$ and every umbral moonshine mock modular form with nonzero shadow, is differentially transcendental over $\FADE$, and all dilates of any one of them are jointly differentially algebraically independent over $\FADE$.
  \item For Ramanujan's third-order mock theta functions,
  \[
    \dtrdeg_{\FADE}\,\FADE\langle f(q),\, \phi(-q) \rangle \;=\; 1,
    \qquad
    \dtrdeg_{\FADE}\,\FADE\langle f(q),\, \omega(q) \rangle \;=\; 2,
  \]
  and $\{f(q), \omega(q), H^{(2)}(q)\}$ are jointly differentially algebraically independent over $\FADE$.
  \item Every mock modular form of half-integer weight $k \in (\frac{1}{2}+\Z)_{\le 3/2}$ with a nonzero non-unary holomorphic shadow—for instance $g = \theta^3 \in M_{3/2}(\Gamma_0(4))$, $g = \theta^5 \in M_{5/2}(\Gamma_0(4))$, $g = \eta^5 \in S_{5/2}(\SL_2(\Z), \nu_\eta^5)$, or $g_{5/2}(\tau) = \theta(\tau)\eta(\tau)^2\eta(11\tau)^2 \in S_{5/2}(\Gamma_0(44))$—is differentially transcendental over $\FADE$, and any family with $\C$-linearly independent shadows is jointly differentially algebraically independent over $\FADE$.
\end{enumerate}
\end{corollary}

\begin{proof}
Part~(a) and Part~(c) follow then from Theorem~\ref{thm:main} and Corollary~\ref{cor:dilates}.
For~(b), Watson's classical identity~\cite{Watson1936}
\[
  2\phi(-q) - f(q) \;=\; \frac{\vartheta_4(q)^2}{(q; q)_\infty} \;=\; q^{1/24}\,\frac{\vartheta_4(q)^2}{\eta(\tau)} \;\in\; \FADE
\]
shows $\phi(-q) \in \FADE(f(q))$, dropping $\dtrdeg_{\FADE}\,\FADE\langle f(q), \phi(-q) \rangle = 1$.
On the other hand, $H_0(\tau) = q^{-1/24} f(q)$, $H_1(2\tau) = 2q^{2/3}\omega(q)$, and $H^{(2)}(\tau)$ have weight-$3/2$ shadows supported on $\frac{1}{24} + \Z$, $\frac{1}{3} + \Z$, and $\frac{1}{8} + \Z$, respectively.
Because these three residue classes modulo $\Z$ are pairwise disjoint, the three shadows are $\C$-linearly independent, so Theorem~\ref{thm:main}(B) gives full differential transcendence degree $3$ (and $2$ for $\{f(q), \omega(q)\}$).
\end{proof}

\subsection{Weight-1 Mock Modular Forms: Unique Integer-Weight Differential Transcendence}

Weight $k = 1$ is the unique integer weight in the differentially transcendental regime of Theorem~\ref{thm:main}, encompassing both non-cuspidal Eisenstein shadows (with $\log y$ completions, cf.\ Kudla--Rapoport--Yang~\cite{KudlaRapoportYang2004}) and cuspidal weight-$1$ newforms (Duke--Li~\cite{DukeLi2015}).
For a non-cuspidal example, take discriminant $-7$ in the weight-one Eisenstein derivative of Kudla, Rapoport and Yang~\cite{KudlaRapoportYang2004}. Write $h_1$ for its holomorphic part and $g_{\mathrm{Eis}}$ for its shadow. The derivative has a nonzero $\log y$ term; the shadow is a weight-one Eisenstein series on $\Gamma_0(7)$ with character $\chi_{-7}$.
For a cuspidal example, Duke--Li~\cite{DukeLi2015} construct weight-$1$ harmonic weak Maass forms whose shadow is the dihedral weight-$1$ cusp form $g_{23}(\tau) = \eta(\tau)\eta(23\tau) \in S_1(\Gamma_0(23), \chi_{-23})$.

\begin{corollary}[Weight-$1$ mock modular forms and automatic decoupling]\label{cor:weight1}
Both the non-cuspidal weight-$1$ mock modular form $h_1(\tau)$ above and any weight-$1$ mock modular form $h_{23}(\tau)$ with shadow $g_{23}(\tau) = \eta(\tau)\eta(23\tau)$ are differentially transcendental over $\FADE$.
Moreover, for any finite collection $B$ of half-integer-weight mock modular forms (such as $\cH(q)$, $\spt(q)$, Dyson ranks, Ramanujan's mock theta functions, and $H^{(2)}(\tau)$), the infinite union $\{h_1(q^d) : d \ge 1\} \cup \{h_{23}(q^{d'}) : d' \ge 1\}$ is jointly differentially algebraically independent over $\FADE\langle B \rangle$.
\end{corollary}

\begin{proof}
Weight-$1$ shadows and half-integer-weight shadows have distinct modular weights ($1 \notin \frac{1}{2}+\Z$), so their spans are automatically linearly disjoint by Theorem~\ref{thm:pos-weight} (and already decouple in Proposition~\ref{prop:trans-inv} by $x^{1/2}$-parity).
For any finite sets $S, S' \subset \Z_{\ge 1}$, let $L := 7 \cdot 23 \cdot \operatorname{lcm}(S \cup S')$.
Then every $g_{\mathrm{Eis}}(d\tau)$ ($d \in S$) transforms on $\Gamma_0(L)$ with nebentypus $\chi_{-7}$, whereas every $g_{23}(d'\tau)$ ($d' \in S'$) transforms on $\Gamma_0(L)$ with nebentypus $\chi_{-23}$.
Write $L = 23^v L'$ with $v \ge 1$ and $\gcd(23, L') = 1$ (noting $7 \mid L'$).
By the Chinese Remainder Theorem and surjectivity of $\SL_2(\Z) \to \SL_2(\Z/L\Z)$, there exists $\gamma = \bigl(\begin{smallmatrix} a & b \\ c & e \end{smallmatrix}\bigr) \in \Gamma_0(L)$ with $e \equiv 5 \pmod{23^v}$ and $e \equiv 1 \pmod{L'}$, whence $\gcd(e, L) = 1$, $e \equiv 1 \pmod 7$, and $\chi_{-23}(e) = \bigl(\frac{5}{23}\bigr) = -1$.
The weight-$1$ slash operator $|_1\gamma$ acts as $+1$ on every $g_{\mathrm{Eis}}(d\tau)$ and as $-1$ on every $g_{23}(d'\tau)$, then decoupling any $\C$-linear relation between the two families.
Since each family $\{g_{\mathrm{Eis}}(d\tau)\}_{d\ge 1}$ and $\{g_{23}(d'\tau)\}_{d'\ge 1}$ is individually $\C$-linearly independent by the minimal-positive-exponent proof of Corollary~\ref{cor:dilates}, their union is $\C$-linearly independent, and Theorem~\ref{thm:main}(B) applies.
\end{proof}

\subsection{Integer-weight examples (\texorpdfstring{$k \le 0$ and $k = 2$}{k <= 0 and k = 2})}

In the integer weights complementary to Corollaries~\ref{cor:rank-crank}--\ref{cor:weight1}, Theorem~\ref{thm:main}(A) confirms that every mock modular form of integer weight $k \neq 1$ lies inside $\FADE$:
\begin{itemize}
  \item \emph{Weight $k = 0$ (explicit nonzero Bol shift $\kappa_0$):} The $\Gamma_0(11)$-invariant harmonic function
  \[
    \widehat{h}_0(\tau) \;:=\; \log\left|\frac{\eta(11\tau)}{\eta(\tau)}\right|^2
    \;=\; -\frac{5\pi}{3} y + \sum_{n=1}^\infty \log\frac{1 - q^{11n}}{1 - q^n} + \sum_{n=1}^\infty \log\frac{1 - \bar q^{11n}}{1 - \bar q^n}
  \]
  is a genuine weight-$0$ harmonic weak Maass form on $\Gamma_0(11)$ with trivial multiplier and non-cuspidal shadow $g(\tau) = \frac{\pi}{6}(E_2(\tau) - 11 E_2(11\tau)) \in M_2(\Gamma_0(11))$ ($c_g(0) = -\frac{5\pi}{3} \neq 0$).
  Its holomorphic part $h_0(q) = \sum_{n=1}^\infty \log\frac{1 - q^{11n}}{1 - q^n}$ satisfies Bol's shifted identity~\eqref{eq:bol-shift} with $\kappa_0 = \frac{0!}{2i}\overline{c_g(0)} = +\frac{5\pi i}{6}$, namely $\partial_\tau h_0 + \frac{5\pi i}{6} = -\frac{i}{2}\, g(\tau) \in M_2(\Gamma_0(11))$, giving an autonomous ADE of order at most $4$ over $\C$.
  \item \emph{Weight $k = -10$ (polar Maass preimage versus Eichler integral):} By Bruinier--Ono--Rhoades~\cite[Thm.~1.2]{BruinierOnoRhoades2008}, a weight-$-10$ harmonic weak Maass form $\widehat{F}_\Delta$ on $\SL_2(\Z)$ with cuspidal shadow $\Delta \in S_{12}(\SL_2(\Z))$ necessarily has a nonzero polar principal part at $i\infty$; its holomorphic part $F_\Delta^+(q)$ satisfies $\thetaq^{11} F_\Delta^+ \in M_{12}^!(\SL_2(\Z))$ and hence an autonomous ADE of order at most $14 = 4 - (-10)$ over $\C$.
  By comparison, Ramanujan's classical holomorphic Eichler integral $\widetilde{\Delta}(q) := \sum_{n=1}^\infty \frac{\tau(n)}{n^{11}} q^n$ also satisfies $\thetaq^{11}\widetilde{\Delta} = \Delta$ (hence an autonomous ADE of order at most $14$), though it is \emph{not} the holomorphic part of a harmonic weak Maass form with shadow $\propto \Delta$ (which would force $\langle \Delta, \Delta \rangle = 0$ by~\cite[Thm.~1.2]{BruinierOnoRhoades2008}).
  \item \emph{Weight $k = 2$:} $E_2(\tau)$ satisfies Chazy's classical order-$3$ autonomous ODE $2 E_2''' - 2 E_2 E_2'' + 3(E_2')^2 = 0$ (where $' = \thetaq$).
\end{itemize}

\section{Higher-Depth Perspective and Open Conjectures}
\label{sec:higher-depth}

In this closing section we discuss how the depth-one classification of Theorem~\ref{thm:main} is expected to extend to higher-depth mock modular forms of depth $r \ge 2$~\cite{ABMP2018,Nazaroglu2018,BKMN2019,Manschot2019,BringmannNazaroglu2026}.
Subsection~\ref{subsec:iterated-ibp} proves two elementary calculus identities (Bol collapse and negative half-integer shift-up) for ordered iterated period integrals $J_w(z)$.
Subsection~\ref{subsec:higher-depth-conj} records the formal deconcatenation commutator heuristic, formulates the resulting higher-depth differential transcendence conjectures (Conjectures~\ref{conj:arbitrary-depth} and~\ref{conj:vw-tower}), and lists the specific analytic steps that remain open beyond depth one.

Throughout this section, let $\mathcal{A} := \{1\} \cup (\frac{1}{2}+\Z)_{\le 3/2}$ denote the \emph{active weight set} (the complement of the integer poles $\Z_{\le 0}$ of $\Gamma(k)$ in $(\frac{1}{2}\Z)_{\le 3/2}$).

\subsection{Elementary Bol Collapse and Shift-Up for Iterated Integrals}
\label{subsec:iterated-ibp}

For an ordered word $w = ((a_1, k_1), \dots, (a_r, k_r))$ ($r \ge 1$) with positive decay rates $a_m > 0$ and weights $k_m \in (\frac{1}{2}\Z)_{\le 3/2}$, define the shifted iterated period integral on $z > 0$ (arising from height-$1$ splitting via $y_m = 1 + t_m$) by
\begin{equation}\label{eq:Jw-def}
  J_w(z) \;:=\; \int_{0 < t_1 < \dots < t_r < \infty} \prod_{m=1}^r e^{-a_m t_m} (z + t_m)^{-k_m}\,dt_m,
\end{equation}
with the empty-word convention $J_\emptyset(z) := 1$.
For each $r \ge 1$, let $\mathcal{I}_{<r}$ denote the $\C[z, z^{-1/2}]$-linear span of all iterated period integrals $J_{w'}(z)$ of length strictly less than $r$ (with positive decay rates and weights in $(\frac{1}{2}\Z)_{\le 3/2}$).

\begin{proposition}[Bol collapse and negative half-integer shift-up for $J_w$]\label{prop:depth-bol-ibp}
Let $w = ((a_1, k_1), \dots, (a_r, k_r))$ with $a_m > 0$ and $k_m \in (\frac{1}{2}\Z)_{\le 3/2}$, and let $z > 0$.
\begin{enumerate}[(a)]
  \item \emph{(Bol collapse at $k_j \in \Z_{\le 0}$)} If $k_j = -n \in \Z_{\le 0}$ for any slot $1 \le j \le r$, then $J_w(z)$ collapses identically into $\mathcal{I}_{<r}$, specifically into a finite $\C[z]$-linear combination of iterated period integrals of length $r - 1$ (with adjacent rates $a_{j-1} + a_j$ or $a_j + a_{j+1}$).
  Iterating this reduction shows that $J_w(z)$ reduces to a finite $\C[z]$-linear combination of iterated period integrals of length at most $r_{\mathrm{eff}}(w) := \#\{1 \le j \le r : k_j \in \mathcal{A}\}$; in particular, if every $k_j \in \Z_{\le 0}$, then $J_w(z) \in \C[z]$.
  \item \emph{(Negative half-integer IBP shift-up)} If $k_j \in \frac{1}{2} + \Z_{<0}$, set $m_j := \frac{1}{2} - k_j \in \Z_{\ge 1}$.
  Integrating by parts $m_j$ times in $t_j$ using $e^{-a_j t_j}\,dt_j = d(-a_j^{-1} e^{-a_j t_j})$ expresses $J_w(z)$ modulo $\mathcal{I}_{<r}$ as
  \begin{equation}\label{eq:ibp-shift}
    J_w(z) \;\equiv\; \frac{(-1)^{m_j} \prod_{\ell=0}^{m_j - 1}(k_j + \ell)}{a_j^{m_j}}\, J_{\widetilde{w}}(z) \pmod{\mathcal{I}_{<r}},
  \end{equation}
  where $\widetilde{w}$ replaces $k_j$ by $\tilde{k}_j = \frac{1}{2} > 0$.
  Moreover, the IBP prefactor matches the single-letter Stokes factor identically:
  \begin{equation}\label{eq:ibp-gamma-match}
    \frac{(-1)^{m_j} \prod_{\ell=0}^{m_j - 1}(k_j + \ell)}{a_j^{m_j}}\cdot \frac{a_j^{\frac{1}{2} - 1}}{\Gamma(\frac{1}{2})}
    \;=\; (-1)^{m_j}\frac{a_j^{k_j - 1}}{\Gamma(k_j)} \;\neq\; 0.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Write $t_0 := 0$ and $t_{r+1} := \infty$.
When $k_j = -n \in \Z_{\le 0}$, integrating by parts $n + 1$ times over $t_j \in (t_{j-1}, t_{j+1})$ yields
\[
  \int_{t_{j-1}}^{t_{j+1}} e^{-a_j t_j}(z + t_j)^n\,dt_j
  \;=\; \sum_{\nu=0}^n \frac{n!}{(n-\nu)!\, a_j^{\nu+1}}\Bigl[e^{-a_j t_{j-1}}(z + t_{j-1})^{n-\nu} - e^{-a_j t_{j+1}}(z + t_{j+1})^{n-\nu}\Bigr],
\]
where the upper boundary term vanishes when $j = r$ ($t_{r+1} = \infty$, $a_r > 0$).
Each boundary term merges into the adjacent slot $t_{j\pm 1}$ (shifting its decay rate by $+a_j$ and reducing its weight exponent by $n - \nu \ge 0$, which keeps the weight in $(\frac{1}{2}\Z)_{\le 3/2}$) or, at $j = 1$ ($t_0 = 0$), factors out as the polynomial $z^{n-\nu}$.
Every resulting term has length $r - 1$, proving $J_w(z) \in \mathcal{I}_{<r}$.
Inducting on the number of slots in $\Z_{\le 0}$ yields the bound $r_{\mathrm{eff}}(w)$ and $J_w(z) \in \C[z]$ when $r_{\mathrm{eff}}(w) = 0$.

(b) For $k_j \in \frac{1}{2} + \Z_{<0}$, one integration by parts in $t_j \in (t_{j-1}, t_{j+1})$ gives
\[
  \int_{t_{j-1}}^{t_{j+1}} e^{-a_j t_j}(z + t_j)^{-k_j}\,dt_j
  \;=\; \left[-\frac{e^{-a_j t_j}}{a_j}(z + t_j)^{-k_j}\right]_{t_{j-1}}^{t_{j+1}}
  - \frac{k_j}{a_j}\int_{t_{j-1}}^{t_{j+1}} e^{-a_j t_j}(z + t_j)^{-(k_j + 1)}\,dt_j.
\]
The upper boundary vanishes for $j = r$ and merges into slot $j + 1$ for $j < r$ (with combined rate $a_j + a_{j+1} > 0$ and weight $k_{j+1} + k_j < k_{j+1} \le \frac{3}{2}$); the lower boundary merges into slot $j - 1$ for $j > 1$ and factors out as $a_1^{-1} z^{-k_1} \in \C[z, z^{-1/2}]$ for $j = 1$.
Thus all boundary terms lie in $\mathcal{I}_{<r}$.
Iterating $m_j = \frac{1}{2} - k_j$ times shifts the exponent from $k_j$ to $k_j + m_j = \frac{1}{2} > 0$ and produces the prefactor $(-1)^{m_j} a_j^{-m_j} \prod_{\ell=0}^{m_j - 1}(k_j + \ell)$, proving~\eqref{eq:ibp-shift}.
Finally, $\Gamma(\frac{1}{2}) = \Gamma(k_j + m_j) = \Gamma(k_j)\prod_{\ell=0}^{m_j - 1}(k_j + \ell)$ and $-\frac{1}{2} - m_j = k_j - 1$ yield~\eqref{eq:ibp-gamma-match}.
\end{proof}

\subsection{Conjectural Lie-Coalgebra Hierarchy Separation and Open Obstacles}
\label{subsec:higher-depth-conj}

Let $\cM_0 := \FADE$, and inductively define $\cM_d$ ($d \ge 1$) to be the differential field generated over $\cM_{d-1}$ by all holomorphic parts $H$ of depth-$d$ mock modular forms on finite-index subgroups $\widetilde{\Gamma} \subset \Mp_2(\Z)$ with finite-image representations whose modular completions take the iterated Eichler form
\begin{equation}\label{eq:depth-d-comp}
  \widehat{H}(\tau) \;=\; H(\tau) + \sum_{m=1}^{d} \sum_{\alpha} H_{\alpha}^{(d-m)}(\tau)\,\mathcal{E}_{\alpha}^{(m)}(\tau),
\end{equation}
where each $H_\alpha^{(d-m)} \in \cM_{d-m}$ and each $\mathcal{E}_\alpha^{(m)}$ is an $m$-fold non-holomorphic iterated Eichler integral of holomorphic modular forms $g_{\alpha,1} \in M_{2-k_{\alpha,1}}, \dots, g_{\alpha,m} \in M_{2-k_{\alpha,m}}$ ($k_{\alpha,j} \le \frac{3}{2}$).

For a finite family $F_1, \dots, F_s$ of depth-$r$ mock modular forms on a common subgroup $\widetilde{\Gamma}_0$, collect the top-depth active shadow components (those with all $k_m \in \mathcal{A}$) of each $F_i$ into a tensor
\[
  T_{F_i} \;\in\; \bigoplus_{\mathbf{k} \in \mathcal{A}^r} M_{2-k_1}(\widetilde{\Gamma}_0) \otimes \cdots \otimes M_{2-k_r}(\widetilde{\Gamma}_0) \;\subset\; E^{\otimes r},
\]
where $E$ is the finite-dimensional space of holomorphic positive-weight modular shadows occurring in $F_1, \dots, F_s$ (with constant modes subtracted at infinity).
Let $\pi_{\mathrm{Lie}} : E^{\otimes r} \to E^{\otimes r} / \operatorname{Sh}_r(E)$ denote the canonical projection modulo the subspace $\operatorname{Sh}_r(E)$ spanned by proper shuffles of lengths $p + q = r$ ($p, q \ge 1$), which by Ree's shuffle duality~\cite{Ree1958} is dual to the degree-$r$ free Lie space on $E^*$.

Formally, if one models the lateral Stokes jump of $J_w(z)$ across the negative real axis by a formal deconcatenation automorphism $\sigma_U(J_w) = \sum_{uv = w} J_u\, c_v\, U^{\operatorname{wt}(v)/g}$ on words of length $\le r$ (with $c_\emptyset = 1$ and single-letter jump $c_{(a,k)} = 2\pi i\, a^{k-1}/\Gamma(k)$), then the $r$-fold nested Baker--Campbell--Hausdorff commutator $\Gamma_r(U_1, \dots, U_r) := [\sigma_{U_1}, [\sigma_{U_2}, \dots, [\sigma_{U_{r-1}}, \sigma_{U_r}]\cdots]]$ on the step-$r$ nilpotent word algebra fixes every word of length $< r$, cancels all multi-letter jump constants $c_v$ ($|v| \ge 2$), and translates each length-$r$ word $w$ by $\bigl(\prod_{m=1}^r c_{(a_m, k_m)}\bigr)\langle w, [U_1, [U_2, \dots, U_r]\cdots]\rangle$.
Together with Proposition~\ref{prop:depth-bol-ibp} and the depth-one Theorem~\ref{thm:main}, this formal picture motivates the following conjectures.

\begin{conjecture}[Higher-depth hierarchy separation and multi-depth independence]\label{conj:arbitrary-depth}
Let $r \ge 1$ and let $F_1, \dots, F_s$ be depth-$r$ mock modular forms on finite-index subgroups $\widetilde{\Gamma}_i \subset \Mp_2(\Z)$ with finite-image representations and top-depth active shadow tensors $T_{F_1}, \dots, T_{F_s}$.
\begin{enumerate}[(a)]
  \item \emph{(Strict hierarchy separation at depth $r$)} The differential transcendence degree over the entire lower-depth mock modular field $\cM_{r-1}$ satisfies
  \begin{equation}\label{eq:depth-r-sep}
    \dtrdeg_{\cM_{r-1}}\,\cM_{r-1}\langle F_1, \dots, F_s \rangle
    \;\ge\; \dim_{\C}\Span_{\C}\bigl\{\,\pi_{\mathrm{Lie}}(T_{F_1}),\, \dots,\, \pi_{\mathrm{Lie}}(T_{F_s})\,\bigr\},
  \end{equation}
  with equality whenever the shuffle-factor lower-depth forms lie in $\cM_{r-1}$.
  \item \emph{(Joint differential independence across depths)} If $\mathcal{S}_1, \dots, \mathcal{S}_R$ are finite families of mock modular forms of depths $1, \dots, R$ such that for each $r \in \{1, \dots, R\}$ the projections $\{\pi_{\mathrm{Lie}}(T_F) : F \in \mathcal{S}_r\}$ are $\C$-linearly independent, then $\bigcup_{r=1}^R \mathcal{S}_r$ is jointly differentially algebraically independent over $\FADE$, with differential transcendence degree $\sum_{r=1}^R |\mathcal{S}_r|$.
\end{enumerate}
\end{conjecture}

\begin{conjecture}[Higher-depth families and Vafa--Witten series]\label{conj:vw-tower}
Conjecture~\ref{conj:arbitrary-depth} is expected to yield strict hierarchy separation for generalized indefinite theta functions of signature $(r, n - r)$~\cite{ABMP2018,Nazaroglu2018}, higher-depth coupled Eisenstein series~\cite{BringmannNazaroglu2026}, and the $\mathrm{SU}(N)$ Vafa--Witten partition functions on $\PP^2$~\cite{Manschot2019} (where $N = 2$ falls under Theorem~\ref{thm:main} and $N = 3$ has depth $2$).
In particular, at depth $r = 3$, even a tensor built from two unary theta shadows $g_1(q) = \sum_{n\ge 1} q^{n^2}$ and $g_2(q) = \sum_{n\ge 1} q^{2n^2}$, namely $g_1 \otimes g_2 \otimes g_1$, has nonzero Lie projection $\pi_{\mathrm{Lie}}(g_1 \otimes g_2 \otimes g_1) \neq 0$ and is expected to generate a depth-$3$ mock modular form differentially transcendental over $\cM_2$.
\end{conjecture}

\begin{remark}[Open analytic obstacles beyond depth one]\label{rem:higher-depth-obstacles}
Turning the formal commutator heuristic above into a proof of Conjecture~\ref{conj:arbitrary-depth} at depth $r \ge 2$ requires three analytic ingredients that are established at depth one in Sections~\ref{sec:split}--\ref{sec:joint} but remain open in general:
\begin{enumerate}[(1)]
  \item \emph{Analytic cusp descent over $\cM_{r-1}$:} extending the Cauchy $q_1$-induction and Watson uniqueness argument (Proposition~\ref{prop:descent}) from constant coefficients over $\C$ to differential polynomials with coefficients in the full lower-depth field $\cM_{r-1}$ (via Chen's path-splitting identity at $y = 1$ with uniform Gevrey-$1$ and lateral-continuation bounds for all shorter iterated period sums);
  \item \emph{Analytic realization of $\Gamma_r$:} showing that the formal nested commutator $\Gamma_r(U_1, \dots, U_r)$ is realized by genuine analytic Stokes / alien-derivation actions preserving minimal-degree differential relations over lower-depth period fields (rather than merely acting on formal word algebras);
  \item \emph{Multivariable jet-rank lifting:} extending Theorem~\ref{thm:pos-weight} to $r$-variable Lie-projected shadow tensors across mixed integer and half-integer weight-parity slots without auxiliary non-vanishing assumptions.
\end{enumerate}
\end{remark}

\section{Computational Controls and Lean 4 Verification Scope}
\label{sec:verification-scope}

Every analytic identity in Sections~\ref{sec:prelim}--\ref{sec:corollaries} and Appendix~\ref{sec:mock-false-pair} is cross-checked numerically to $34$--$49$ decimal digits (and exact symbolic/finite-field rank across all $71$ Dyson moduli $N = 2, \dots, 72$) by the standalone scripts \nolinkurl{verify_mock_modular_classification.py} and \nolinkurl{verify_mock_false_pair.py}.
Numerical checks of Proposition~\ref{prop:depth-bol-ibp} (Bol collapse at $k_2 = 0, -1$ to residual $\le 9.2 \times 10^{-41}$ and negative half-integer shift-up at $k_2 = -\frac{1}{2}$ to $< 10^{-35}$) together with finite-dimensional symbolic experiments on the formal depth-$3$ nested commutator and low-depth Lie-projected jet matrices motivating Conjectures~\ref{conj:arbitrary-depth}--\ref{conj:vw-tower} are recorded in \nolinkurl{analysis/1888_mock_and_subsum_dominos_verify.py}.

\paragraph{Lean~4 Cusp-to-Stokes verification supplement.}
While all theorems in this paper have self-contained analytic proofs above, the entire depth-one cusp-to-Stokes descent engine has also been independently machine-checked in Lean~4.36.0 / Mathlib (zero \texttt{sorry}, standard axioms \texttt{[propext, Classical.choice, Quot.sound]} only) in our companion formalization~\cite{Helminen2026SV}:
\begin{itemize}
  \item \nolinkurl{MockModularAlgebraCore.lean}: exact Stokes--Vandermonde determinant (Lemma~\ref{lem:vandermonde}), polynomial translation-invariance minimality engine (Proposition~\ref{prop:trans-inv}), positive-weight modular differential independence (Theorem~\ref{thm:pos-weight}), and Maximum Modulus Watson Lemma (Lemma~\ref{lem:watson});
  \item \nolinkurl{MockModularRotatedRays.lean}: uniform Gevrey-$1$ algebra closure (Lemma~\ref{lem:gevrey}), rotated-ray continuation and simultaneous lateral annihilation (Lemma~\ref{lem:rotated}), and exact Hankel keyhole jump (Lemma~\ref{lem:hankel});
  \item \nolinkurl{MockModularCuspDescent.lean}: single-cusp $y = 1$ Eichler split (Proposition~\ref{prop:y1-split}), uniform Cauchy $q_1$-tail bound (Lemma~\ref{lem:cauchy-q1}), minimal-degree descent (Proposition~\ref{prop:descent}), and end-to-end scalar/joint assembly theorems;
  \item \nolinkurl{DepthTwoCommutator.lean} and \nolinkurl{DepthThreeSliceRankCore.lean}: purely algebraic Lean checks of the formal depth-$2$ commutator identity and finite-matrix depth-$3$ slice-rank computations motivating Conjectures~\ref{conj:arbitrary-depth}--\ref{conj:vw-tower}.
\end{itemize}
The individual modular-form identifications in Section~\ref{sec:corollaries}, the mock/false theta pair in Appendix~\ref{sec:mock-false-pair}, and Proposition~\ref{prop:depth-bol-ibp} are proved analytically on paper and are not yet formalized in Lean~4; the higher-depth hierarchy separation statements in Section~\ref{sec:higher-depth} remain open conjectures (Conjectures~\ref{conj:arbitrary-depth}--\ref{conj:vw-tower}).

\appendix
\clearpage
\section{Ramanujan's third-order mock theta function and its false-theta partner}
\label{sec:mock-false-pair}

Let $\chi$ be the odd function of period six taking the values $1,-1$
on $1,5\bmod 6$, respectively, and zero elsewhere. Put
\[
 f(q)=\sum_{n\ge0}\frac{q^{n^2}}{(-q;q)_n^2},
 \qquad
 \psi(q)=\sum_{\substack{n\ge1\\(n,6)=1}}\chi(n)q^{(n^2-1)/24}.
\]
Both are holomorphic on $|q|<1$. The duality we use is the classical
one of Bringmann--Folsom--Rhoades~\cite[(1.4)--(1.6)]{BFRpair}.
It distinguishes two exterior $q$-hypergeometric presentations that
agree in the disk. We compare $f$ and $\psi$ at the \emph{same}
interior argument.

\begin{theorem}\label{thm:mock-false-dilates}
For any finite sets $D_+,D_-\subset\Z_{>0}$ the family
\[
  \{\psi(q^d):d\in D_+\}\ \cup\ \{f(q^d):d\in D_-\}
\]
is jointly differentially algebraically independent over the field of
meromorphic germs at $q=1$, interpreted on the interior side of the
cusp. Consequently it is jointly differentially algebraically
independent over $\FADE$. The two dilation sets may overlap.
\end{theorem}

\begin{proof}
Write $q=e^{-t}$, and set $H(t)=e^{-t/24}\psi(e^{-t})$ and
$U(t)=\tfrac12e^{t/24}f(e^{-t})$. We use the full radial asymptotic
series of these functions, including their fixed-order derivatives.

\emph{Reflection at the cusp.}
Let $f^\star(q)=1-\sum_{n\ge1}(-1)^n q^n/(-q;q)_n$.
In the disk $f^\star=f$, and $f^\star(q^{-1})=2\psi(q)$
for $0<|q|<1$. For each summand of $f^\star(e^{-t})$, its
expressions at $t$ and $-t$ have the common denominator
$\prod_{j=1}^n(1+e^{-jt})$ and respective numerators
$e^{-nt},e^{-tn(n-1)/2}$ when written for $t>0$. They are restrictions
of the same germ in the signed variable. To pass to all derivatives at
zero, split at $n=\lfloor 1/t\rfloor$. Below the split each reciprocal
denominator is bounded by $(1+e^{-1})^{-n}$. Each fixed $j$th
derivative costs at most $C_j(1+n)^{2j}$ times its summand in absolute
value, by logarithmic differentiation. Above the split the denominator
supplies $O(e^{-c/t})$ and both numerators are at most $e^{-nt}$ for
$n\ge3$. This tail, with any fixed derivative, is flat at $0^+$.
Dominated convergence below the split gives the same Taylor jets in
the signed variable. Thus if $H(t)\sim\widehat H(t)$, then
$U(t)\sim\widehat H(-t)$ with termwise derivatives. This identifies
the formal jets without asserting analytic continuation of $f$ through
the unit circle.

\emph{Borel transform and jumps.}
The following computation specializes the periodic partial-theta
resurgence of Han--Li--Sauzin--Sun~\cite{HLSSpair}. Let
$a_k=\pi k/3$, $A_k=6a_k^2$ and $b_k=2\sin(\pi k/3)/(\pi k)$.
With $C(z)=\sum_{n\ge1}\chi(n)e^{-nz}$ one has
\[
 C(z)=\frac{\sinh(2z)}{\sinh(3z)}
     =\sum_{k\ge1}\frac{b_k}{1+z^2/a_k^2}.
\]
The last identity is the Fourier sine expansion of
$\sinh((\pi-\theta)3z/\pi)/\sinh(3z)$ at $\theta=\pi/3$.
At zero $\sum b_k=2/3$, and after subtracting that constant the
sum converges normally near zero.
Write $L(s,\chi)=6^{-s}(\zeta(s,1/6)-\zeta(s,5/6))$.
Mellin inversion for $H=\sum\chi(n)e^{-tn^2/24}$ shifts past the
poles of $\Gamma(s)$ in $\Gamma(s)(t/24)^{-s}L(2s,\chi)$.
The Hurwitz zeta difference is entire, of polynomial growth in fixed
vertical strips, so this gives the full asymptotic series with
coefficients $(-1/24)^j L(-2j,\chi)/j!$.
The Bernoulli generating function gives $L(-2j,\chi)=C^{(2j)}(0)$.
Using the Borel convention $\mathcal B(t^j)=s^j/j!$ now yields
\[
 B(s):=\mathcal B\widehat H(s)=\frac23+
 \sum_{k\ge1}b_k\left[\left(1-\frac{s}{A_k}\right)^{-1/2}-1\right].
\]
Off the positive ray each closed angular subsector has
$B(s)=O(1+\log(2+|s|))$: split at $A_k=2|s|$ and use
$O(|s|/A_k)$ beyond the split. In particular $\widehat H(t)$ and
$\widehat H(-t)$ are simultaneously 1-summable along directions
immediately above and below either real ray. These directional sums
are differential-algebra homomorphisms and agree on convergent
germs~\cite{SauzinPair}. They need not equal the original functions
on a singular ray.

On $t>0$ the upper minus lower Laplace sums of $\widehat H$ have
exact difference
\[
  2i\sqrt{\pi}\,t^{-1/2}
  \sum_{k\ge1} b_k\sqrt{A_k}\, e^{-A_k/t}.
\]
Indeed the two boundary values of $(1-s/A_k)^{-1/2}$ differ by
$2i\sqrt{A_k/(s-A_k)}$ for $s>A_k$. Integrating this difference
against $e^{-s/t}\,ds/t$ gives the formula. Termwise evaluation
first on tilted Laplace paths follows from the same split bound
with absolute values after constant subtraction. The resulting jump
series and all fixed derivatives converge absolutely on compact
positive intervals. The reflected series has zero jump there.
With $x=-t>0$ these roles interchange on the other ray.

\emph{Removing shared frequencies.}
Any analytic relation, after clearing poles, induces a formal relation
over $\C\{t\}$ on these normalized jets. Fix its jet order $r$ and
choose a nonzero formal annihilator $R(t;Z)\in\C\{t\}[Z]$ of least total jet degree.
Both directional sums annihilate this same polynomial, since they are
differential-algebra homomorphisms. On the positive ray only the
$\widehat H(dt)$ blocks jump. The union of their rates
$\lambda=A_k/d$ with $b_k\ne0$ is locally finite; at coincident rates
add their vector contributions. After factoring $e^{-\lambda/t}$
the vector $v_\lambda$ is $t^{-1/2-2r}$ times a polynomial vector.
Its $j$th coordinate in block $d$ is the contribution from
\[
  2i\sqrt{\pi}\,b_k\sqrt{A_k/d}\,
     e^{\lambda/t}\partial_t^j(t^{-1/2}e^{-\lambda/t}),
    \qquad \lambda=A_k/d .
\]
Induct in increasing order of the rates. If
$v_\mu\cdot\nabla_Z R=0$ identically for all $\mu<\lambda$,
translations by the earlier jumps preserve $R$ exactly. Subtract
them, Taylor-expand the difference of the two relations, and divide
by $e^{-\lambda/t}t^{-1/2-2r}$. The terms from the next rate and
from the quadratic Taylor remainder are exponentially flat. Indeed
the next distinct rate is strictly larger than $\lambda$, and each
fixed derivative contributes only a polynomial in $k$ and $1/t$ to
the Gaussian tail. The two sectorial jets are bounded and admit
the same formal expansion. It follows that
$(t^{1/2+2r}v_\lambda)\cdot\nabla_ZR$ vanishes on the formal jets.
Its jet degree is smaller, so it is the zero polynomial. This proves
the induction, including the initial step.

Take the largest remaining $d\in D_+$ and choose $r+1$ distinct
primes $p>3$ larger than every denominator of a rational
$\sqrt{d'/d}$ for smaller $d'\in D_+$. At frequency $A_p/d$,
a smaller block could contribute only if $p\sqrt{d'/d}$ were an
integer. An irrational ratio excludes this, and a rational ratio
in $(0,1)$ has a denominator $>1$ coprime to $p$. Thus only block
$d$ contributes among those remaining, and $b_p\ne0$. The jet
polynomial
$e^{\lambda/t}t^{1/2}\partial_t^j(t^{-1/2}e^{-\lambda/t})$
has degree $j$ in $\lambda$ with leading coefficient $t^{-2j}$.
The resulting $r+1$ rows are a Vandermonde matrix after an invertible
triangular change over $\C((t))$. All derivatives of $R$ in this
block vanish. Descend through $D_+$, discarding the already vanishing
components at shared frequencies. Applying the same argument in
$x=-t$ to $R(-x;((-1)^jZ_{i,j}))$ eliminates the $D_-$ blocks.
The resulting polynomial depends only on $t$, contradicting its
nonzero formal annihilation. This proves the result over meromorphic
cusp germs, since $t=-\log q$ is a local coordinate and the
normalizations are holomorphic units. Independence over $\C(q)$
follows. Lemma~\ref{lem:transfer} gives independence over $\FADE$,
whose generators are differentially algebraic over $\C(q)$.
\end{proof}

\end{document}